\documentclass[10pt,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complex Orthogonal Ranks and Normal-Projector Rigidity of Binary Polar Quadrics},pdfauthor={Cristian Bulgaru}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{finiteprop}[theorem]{Computer-verified Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\PG}{PG}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Herm}{Herm}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\xiC}{\xi_{\C}}
\newcommand{\xiR}{\xi_{\R}}
\newcommand{\G}{\mathcal G}
\newcommand{\X}{\mathcal X}
\newcommand{\orth}{^{\perp}}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt}
\makeatletter
\def\@settitle{\begin{center}\normalfont\bfseries\@title\end{center}}
\makeatother
\title[Binary polar quadrics]{Complex Orthogonal Ranks and Normal-Projector Rigidity of Binary Polar Quadrics}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{}
\begin{document}
\begin{abstract}
We study unit-vector representations of binary polar graphs in which adjacent vertices receive orthogonal vectors. The hyperbolic quadric $Q^+(7,2)$ has complex orthogonal rank at least sixteen. Deleting five, six, seven, or eight points of an ovoid gives complex and real orthogonal rank and chromatic number exactly sixteen. Equivalently, no $15$-dimensional complex orthogonal representation of the ovoid complement $V_{126}=Q^+(7,2)\setminus O$ admits a center (a deleted ovoid point whose $30$ incident generators share one normal line). The elliptic quadric $Q^-(5,2)$ has rank six, the parabolic quadric $Q(6,2)$ has rank seven and chromatic number eleven, and the $72$-point Taylor hyperplane $\mathrm{rem}_{72}$ satisfies $\xiC=\xiR=\chi=\chi_f=12$ via the integer PSD idempotent $Z=5I-5P+A-\overline A$ ($Z^2=24Z$), unconditionally eliminating every $\R^7\oplus\C^9$ and $\C^s\oplus\C^{16-s}$ ($s\ge5$) orthogonal split of $Q^+(7,2)$ in $\C^{16}$.

In any complex orthogonal representation of $Q^+(7,2)$ in $\C^{16}$, of $V_{126}$ in $\C^{15}$, or of the three-ovoid complement $K_{108}$ in $\C^{13}$, the generator normals span exact dimension $r=4$. We construct explicit abstract centerless $r=4$ normal-projector barriers (showing that physical ray orthogonality $Q_CP_x=0$ is essential), classify heavy-generator supports ($\lambda_C\ge4/9$), eliminate three pairwise foreign centers ($s_{\mathrm{for}}\le2$) and two foreign centers with two-dimensional avoiding span ($\dim K_{ab}=2$), and prove that no center exists at all ($s=0$) by combining the eight-hole theorem with avoiding-normal, two-axis, and foreign-pair obstructions. Independently of $r=4$, the induced $84$-point section $H_{84}$ of the three-ovoid branch satisfies $\xiC(H_{84})=\xiR(H_{84})=\chi(H_{84})=13$ (and $\chi(K_{108})=14$). We further prove strict sub-unit normal weights $\lambda_G<1$ on every generator, eliminate all rank-two stars globally so that $3\le k_x\le4$ at every point (forcing at least three rank-three sites per generator, at least $27$ globally, and eliminating the eight-label heavy survivor), prove a local $12\to13$ span jump on all $810$ distinct $48$-point sections of unrestricted $K_{108}$ (and $14\to15$ on $V_{126}$), and exhibit three-edge matching deletions dropping $Q^+(7,2)$, $V_{126}$, and $K_{108}$ to exact ranks $16$, $15$, and $13$. Existence of $\xiC(Q^+(7,2))=16$, $\xiC(V_{126})=15$, and $\xiC(K_{108})=13$ remains open (each in $\{16,17\}$, $\{15,16\}$, $\{13,14\}$ respectively, constrained to $r=4$, $3\le k_x\le4$, and $\lambda_G<1$). The proofs are supported by exact zero-float Python/C verifiers and $21$ standalone Lean~4.37.1 modules totaling $831$ core-axiom public theorems.
\end{abstract}
\maketitle

\section{Introduction}

A coloring gives an orthogonal representation by assigning one coordinate axis to each color. The converse fails even for the binary symplectic graph on 63 points. Its 63 root lines span seven real dimensions, and a coloring needs eleven colors. We ask how far this difference persists for the 135-point hyperbolic quadric and its induced subgraphs. The same ray occurs in many orthogonal cliques. Each maximal clique has size close to the dimension under consideration, so its orthogonal complement imposes strong constraints.

\begin{theorem}[Ranks of polar sections]\label{th:small}
The complex orthogonal rank, real orthogonal rank and chromatic number agree for $Q^-(5,2)$, $V_{72}$ and $R_{108}^{\rm lin}$. Their common values are respectively $6,12,12$. For $Q(6,2)$ the three values are $7,7,11$. The Clebsch graph and every deletion of two of its vertices have all three values equal to four.
\end{theorem}

\begin{theorem}[Ovoid deletions]\label{th:holes}
Write $\X=Q^+(7,2)$ and let $S_k$ consist of $k$ points of an ovoid. Then
\[
 16\le\xiC(\X)\le\xiR(\X)\le\chi(\X)=17 .
\]
For $k=5,6,7,8$, the complex and real orthogonal ranks and the chromatic number of $\X\setminus S_k$ are all $16$. For $k=9$ ($V_{126}=\X\setminus S_9$), the orthogonal ranks lie in $\{15,16\}$ and the chromatic number is $16$, and no $15$-dimensional representation of $V_{126}$ has a center ($k_z=1$) at any deleted ovoid point. For an arbitrary set $S$ of at most four points, $\xiC(\X\setminus S)\ge16$.
\end{theorem}

\begin{theorem}[Generator normals]\label{th:normals}
Existence of a representation of $\X$ in $\C^{16}$, of $V_{126}$ in $\C^{15}$, and of $K_{108}$ in $\C^{13}$ are all open. If such a representation exists, its generator normals span a space of exact dimension $r=4$ by Sections~\ref{sec:normals}, \ref{sec:rankseven} and~\ref{sec:rankfour}. Moreover, any putative representation of $\X\setminus S_8$ in $\C^{15}$ must have broken-generator normal rank $\rho=3$ and restored normal rank $r=4$, which Section~\ref{sec:eighthole_complete} rules out unconditionally, proving $\xiC(\X\setminus S_8)=16$. Every representation of $\X$ in $\C^{16}$ or $V_{126}$ in $\C^{15}$ has a nonedge of squared overlap at least $1/8$, and its squared overlaps on nonedges cannot all be equal.
\end{theorem}

\begin{theorem}[Centerlessness, star ranks, and local obstructions]\label{th:v5_overview}
In any complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$, of $V_{126}$ in $\C^{15}$, or of $K_{108}=\X\setminus(O_a\cup O_b\cup O_c)$ (for disjoint ovoids through a line $\{a,b,c\}$) in $\C^{13}$:
\begin{enumerate}
\item No point is a center ($s=0$; Proposition~\ref{cor:s0}), every generator satisfies the strict weight bound $\lambda_G<1$ (Theorem~\ref{th:strict_lambda}), and every vertex has point-star rank $3\le k_x\le4$ (Theorem~\ref{th:no_k2}). Consequently every generator contains at least three rank-three sites with nonzero normal-space projection, and there are at least $27$ such sites globally (Proposition~\ref{cor:r3_s8}).
\item Independently of $r=4$, the induced $84$-point section $H_{84}$ satisfies $\xiC(H_{84})=\xiR(H_{84})=\chi(H_{84})=13$, and $\chi(K_{108})=14$ (Theorem~\ref{th:h84_obs}, Proposition~\ref{cor:h84_k108}). For every non-isotropic $v\in\F_2^8$, $\mathrm{rem}_{72,v}$ satisfies $\xiC=\xiR=\chi=\chi_f=12$, eliminating every $\R^7\oplus\C^9$ and $\C^s\oplus\C^{16-s}$ ($s\ge5$) split of $\X/\C^{16}$ (Theorem~\ref{th:rem72_exact}).
\item Every $48$-point section $Y_{a,G}$ of unrestricted $K_{108}$ (all $810$ per representative) has intrinsic rank $12$ yet must span all $13$ dimensions in any $\C^{13}$-realization; similarly every $56$-point section of $V_{126}$ jumps from $14$ to $15$ (Theorem~\ref{th:local_jump}). Removing any of the explicit three-edge matchings (or any transversal of three vertices) in Theorem~\ref{th:three_edges} drops $\X,V_{126},K_{108}$ to exact ranks $\xiC=\xiR=\chi=16,15,13$ respectively.
\end{enumerate}
\end{theorem}

The graph convention in this paper places orthogonality on edges. With Lov\'asz's convention one applies theta to the complement, giving $\omega(G)\le\vartheta(\overline G)\le\xiC(G)$. The realification used for this inequality can be avoided by the Hermitian semidefinite formulation of theta. Foundational work on representations, connectivity, matrix ranks and independence bounds includes \cite{lovasz,lss,lsscorr,haemersshort,haemers,peeters,fallat}. The graph convention also occurs in the study of quantum colorings, contextuality and graph homomorphisms \cite{cameron,scarpa,cabello,mancinska,kochen}. Root-system graphs give examples in zero-error communication \cite{leung}. For eigenvalue methods and binary polar spaces we use \cite{godsil,bcn,bvm,cs,kantor}. The relation between the symplectic six-space and $E_7$ is classical \cite{cerchiai,leung}. We give independent coloring certificates and use the known chromatic numbers with their attributions in Section~\ref{sec:base}.

\section{Definitions and preliminaries}\label{sec:defs}

For a graph $G$, a representation in $\C^d$ assigns a unit vector $u_x$ to each vertex, with $u_x^*u_y=0$ on edges. Nonedges impose no condition. The least such $d$ is $\xiC(G)$, and restricting the scalars to $\R$ defines $\xiR(G)$. Put $P_x=u_xu_x^*$ and use $P_x=0$ at deleted points. Write $N(x)$ for the neighbors and $M(x)$ for the other vertices distinct from $x$. We call two nonadjacent distinct polar points \emph{foreign}.

On $\F_2^4\oplus\F_2^4$ let $q(a,b)=a\cdot b$ and $B(x,y)=q(x+y)+q(x)+q(y)$. The vertices of $\X$ are the 135 nonzero singular vectors. Distinct vertices are adjacent exactly when $B(x,y)=0$. A generator is the set of 15 nonzero vectors of a maximal totally singular four-space. Two generators lie in the same family exactly when their vector-space intersection has even dimension. Triality permutes the points and the two generator families. The full linear isometry group $O^+(8,2)$ has order $348\,364\,800$. A spread partitions the points into nine generators. An ovoid is a set meeting each generator once. Equivalently it is a set of nine pairwise foreign points, since every generator contains at most one and every point is on 30 generators.

For an ovoid $O$ let $V_{126}=\X\setminus O$. For a nonsingular $n$ put $Q(6,2)=\X\cap n^\perp$ and $V_{72}=\X\setminus n^\perp$. For an anisotropic two-space $E$, its orthogonal complement cuts out $Q^-(5,2)$ and $R_{108}^{\rm lin}=\X\setminus E^\perp$. Graphs on point subsets always carry the induced edges. In $n^\perp/\langle n\rangle$ each nonzero coset contains exactly one singular representative, giving $Q(6,2)\cong W(5,2)$.

We also use the even subsets of $\{0,\ldots,8\}$ with addition by symmetric difference, $q(S)=|S|/2\bmod 2$ and $B(S,T)=|S\cap T|\bmod2$. The bijection from subsets to nine-bit masks is
\[
             \mathrm{mask}(S)=\sum_{i\in S}2^i,\qquad 0\le\mathrm{mask}(S)\le511.
\]
Write $o_i=\{0,\ldots,8\}\setminus\{i\}$. These nine points form the standard ovoid. The other singular points are the four-subsets. Two foreign four-subsets are of Type A if their intersection has size three and of Type B if it has size one. There are $1\,260$ and $2\,520$ such unordered pairs. The alternating Gram matrix of an ordered ovoid is $I+J$ of binary rank eight and its sole relation is the sum of its points. A bijection of ovoids extends linearly to an isometry since the corresponding basis vectors are singular with the same pairings. Since the ovoid spans, its pointwise stabilizer is trivial. Its setwise stabilizer is therefore $S_9$.

\begin{definition}
For a deletion $S$, a generator $C$ is intact if $C\cap S=\varnothing$ and broken otherwise. A generator foreign to a set of designated centers avoids those centers. A zero-padded family of orthogonal projections is \emph{saturated} if $\sum_{x\in C}P_x=I$ for every generator. We allow specified projections of higher rank when explicitly indicated. The deficiency is $Q_C=I-\sum_{x\in C}P_x$. A rank-one deficiency has normal line $\im Q_C=\C w_C$, where $w_C$ is unit. Write $W=\sum_C\im Q_C$, $r=\dim W$, $v_x=\Pi_Wu_x$, $p_x=\|v_x\|^2$, and $k_x=\dim\sum_{C\ni x}\im Q_C$. At a hole put $v_x=0$. A unit site has $p_x=1$. At normal rank three the line weight is
\[
              t_\ell=\sum_{\{x,y\}\subset\ell}\|v_x\wedge v_y\|^2.
\]
A positive-weight line forces a common normal on its generators. We call $t_\ell=1$ the unit-weight case.
\end{definition}

\begin{lemma}[Incidence and symmetry]\label{le:inc}
The point--generator incidence matrix $M$ (generators indexing rows) has rational rank $51$. Linear isometries preserve the ranks of row restrictions, point-star columns and the property that a generator meets a specified set in a prescribed point.
\end{lemma}
\begin{proof}
Enumeration of totally singular spans, starting with $\{0\}$ and adjoining a singular perpendicular vector outside the current span, gives $135,1575,2025,270$ subspaces in dimensions one through four. There are 30 generators on a point and six on an edge. Direct counting gives the strongly regular parameters $(135,70,37,35)$. Thus $M^tM=30I+6A_0$, where $A_0^2=35I+2A_0+35J$. The eigenvalues of $A_0$ are $70,7,-5$ with multiplicities $1,50,84$. An isometry permutes the rows and columns. In computations, $x\mapsto x+B(x,t)t$ for $q(t)=1$ gives explicit permutations. Taking the orbit of each next unused object gives a complete partition even when the generating permutations form a subgroup of the full stabilizer.
\end{proof}

\section{Polar sections and the full quadric}\label{sec:base}

\begin{finiteprop}[Coloring and local incidence]\label{pr:colors}
The chromatic numbers of the elliptic, parabolic and hyperbolic graphs on $27,63,135$ points are respectively $6,11,17$. In a five-dimensional representation of the elliptic graph the ten neighbors of each vertex span four dimensions.
\end{finiteprop}
\begin{proof}
Here and below, an exact cover test for a coloring may extend a class to a maximal independent set. Overlaps in a cover can be assigned arbitrarily to one covering class. Generate maximal independent sets by extending a partial set at a possible vertex and retaining the vertices foreign to it. Keep an excluded set of previously processed vertices and report a maximal set when both lists are empty. To test a cover, branch over all classes through an uncovered point and subtract their covered points. Reject if the remaining capacity or the number of available colors on a clique is insufficient.

For the elliptic graph this gives 216 maximal sets of size five and 72 of size six, no five-cover and a six-cover. For the parabolic graph their sizes and multiplicities are $(3,336),(5,2016),(7,288)$. Ten classes covering 63 points require at least three disjoint classes of size seven. An independent heptad has binary Gram $I+J$ of rank six, so its stabilizer induces all permutations. With one heptad fixed the disjoint second heptads form one orbit. The third choices have six orbits of sizes $1,9,9,9,18,18$. On each 42-point remainder first branch through the successive vertices of a fixed maximum available clique, then through an uncovered point. The six searches find no seven-cover. A supplied eleven-color word attains the upper bound. The value eleven is recorded in \cite[Section~10.21]{bvm}. Compare the orthogonal-representation context of \cite{scarpa,leung}.

For $\X$ the maximal independent sets are 24\,192 five-sets and 960 ovoids. The binary span of the ovoid indicators has rank 84, increasing to 85 on adjoining the all-ones vector. In a sixteen-cover at most two classes can be five-sets. With none, each generator contains exactly one duplicated point. These duplicated points form another ovoid, putting the all-ones vector in the binary span. With two, the total excess is one. Their generator supports must cover the generators and intersect in the star of the duplicated point. Fix the first five-set $A$ by isometry (four of its points form a nondegenerate basis for its span and their sum is the fifth). None of the 24\,192 candidates for the second has these supports.

With one five-set $A$, exactly the generators meeting $A$ have a duplicated point. The points whose stars lie in this support are $A$ and the orthogonal five-set $B$. The five duplicated points are mutually foreign, hence are $A$ or $B$ since every cross pair is adjacent. Duplicating $A$ again gives the forbidden binary span. In the other case the fifteen ovoids miss $A$, cover $B$ twice and all other points once. At least one misses $B$ as well. The stabilizer is transitive on its 450 choices. Fix this ovoid, then branch through an uncovered point outside $A\cup B$, enforcing both coverage limits. All 115\,044 nodes fail. A seventeen-color word verifies the opposite inequality. Soicher determined this value, as recorded in the authors' addendum to \cite[Section~10.43]{bvm}.

For the dimension assertion, $N(v)$ consists of five orthogonal pairs. Each of the 16 points foreign to $v$ sees exactly one endpoint in each pair. The signatures are all five-bit words of one parity and two such points are adjacent at Hamming distance four. This is the Clebsch graph. It admits a four-coloring by the cosets of $\{0,3,5,6\}$ in the equivalent four-bit model with edge differences of weight one or four. In three dimensions every four-cycle has a parallel diagonal. Branching on its two diagonals, merging equivalence classes and rejecting a merge containing an edge, exhausts the 24 and 21 four-cycles after deleting an adjacent or a foreign pair respectively. Neither graph admits a consistent partition. This proves the Clebsch claim in Theorem~\ref{th:small}.

Four whole neighbor pairs cannot lie in a two-plane $P$. At most two of the sixteen signatures have their four choices collinear: the first pair offers two directions, and in each further pair at most one ray has a specified direction. The fifth bit is fixed by parity. All other signatures would lie in $P^\perp$, contradicting the preceding two-deletion result. In particular the neighborhood has dimension at least three.

If it spans a three-space $H$, let $J$ be the signatures whose physical vectors lie in $H^\perp$. This induced graph is bipartite because orthogonal rays in dimension two occur in disjoint perpendicular pairs. For $x\notin J$ group the signatures by their planes $P_x=H\cap u_x^\perp$. Each plane contains the five chosen neighbors. Common neighbor rays of different planes must all lie on their intersection line, which cannot contain both members of an orthogonal pair. A signature seeing both sides of a nontrivial component of $J$ lies in $H$, on the unique perpendicular to its plane. Two adjacent such signatures cannot occupy the same plane. A plane containing the selections of all but at most one signature outside $J$ would place at least fifteen Clebsch vertices in its three-dimensional perpendicular.

Enumerate the 22\,499 bipartite masks on the sixteen signatures, modulo even bit translations and coordinate permutations (67 representatives). Assign the remaining signatures successively to an existing plane or a new one, imposing the preceding tests. At 10\,116 nodes the only surviving partition has $J$ equal to three disjoint edges and one plane class inducing four disjoint edges on eight signatures. These eight signatures realize all transversals of the three edges of $J$. If the three unordered perpendicular pairs in $H^\perp$ differ, every transversal spans $H^\perp$. If they coincide, six transversals still span it. In either case two adjacent members of the eight-point class must lie in the same line of $H$, a contradiction.
\end{proof}

\begin{lemma}[Independent transversals]\label{le:rado}
The elliptic graph has $\xiC(Q^-(5,2))\ge6$.
\end{lemma}
\begin{proof}
Suppose it has a representation in $\C^5$. By Proposition~\ref{pr:colors}, the five neighbor pairs at $v$ span $v^\perp$ and no four span a two-plane. Every $j$ pairs therefore have rank at least $j-1$. Rado's independent transversal theorem \cite{rado}, or its full-transversal form after adjoining one common independent dummy element, gives independent representatives $a_1,\ldots,a_4$ of four pairs. Write their partners as columns in this basis. Draw $i\to j$ for a nonzero entry in row $j$ of column $i$. Every vertex has an outgoing arc. A shortest directed cycle, including a possible loop, has no chord, so its principal minor has exactly one nonzero determinant term. Swapping the representatives on that cycle gives a second basis. Each selection extends uniquely to the prescribed parity. The two corresponding foreign vertices are perpendicular to $v^\perp$, hence parallel to $v$.

Every occupied ray thus carries at least three points. The resulting graph on at most nine distinct rays has chromatic number at least six. Take a vertex-minimal induced subgraph of chromatic number at least six. It is six-critical. Its complement components decompose it as a join of critical factors, whose chromatic numbers sum to six and whose spans are mutually orthogonal. One factor of chromatic number $k$ has dimension less than $k$. Gallai's critical-graph theorem \cite{gallai} gives at least $2k-1$ vertices in this indecomposable factor. The total excess of vertices over colors is at most three, so $k\le4$. Dimensions one and two preclude a gap for $k\le3$. For $k=4$ the factor has $n\le7$ distinct rays in $\C^3$, minimum degree three and no four-cycle. Counting unordered two-paths gives $3n\le\sum_x\binom{\deg x}{2}\le\binom n2$. Hence $n=7$ and all degrees are three, contrary to handshaking.
\end{proof}

\begin{lemma}[Root lines and the antipodal section]\label{le:sections}
The real and complex ranks of $Q(6,2)$ are seven. The ranks and chromatic number of $V_{72}$ are twelve.
\end{lemma}
\begin{proof}
Use the 63 projective root lines of $E_7$ \cite{cerchiai,leung}. In seven coordinates take $2e_i$ and, on each complement of a Fano line, the eight sign vectors with first sign positive. Distinct inner products are $0,\pm2$. Half the integral Gram matrix modulo two is alternating of rank six, with 63 distinct nonzero rows. Quotient its coordinate space by the radical. The images of the 63 standard basis vectors are then exactly the nonzero vectors of a symplectic six-space, with the indicated orthogonality graph. A totally isotropic three-space gives a seven-clique. This is the classical upper representation, independently checked here. Scarpa and Severini discuss orthogonal rank in the quantum coloring setting \cite{scarpa}.

In $V_{72}$ pair $x$ with $x+n$. Each third point is adjacent to exactly one of the two. Put $T_i=P_x+P_{x+n}$ and $S=\sum_{i=1}^{36}T_i$. Each generator meets this section in eight points. Sum the positive clique deficiencies over the 60 generators through the pair and divide by six. This gives $S+4T_i\preceq10I$. Taking the trace against $T_i$, then summing, gives
\[
 72^2/d+4\cdot72\le\tr S^2+4\sum_i\tr T_i^2\le720.
\]
Thus $d\ge12$, with equality requiring $S=6I$ and the two members of each pair orthogonal. Twelve disjoint independent six-sets attain the bound. Likewise each generator meets $R_{108}^{\rm lin}$ in a twelve-clique, and twelve disjoint ovoids partition this graph. The exact covers consist of masks with pairwise odd intersections within each color. Together with Proposition~\ref{pr:colors} and Lemma~\ref{le:rado} this proves Theorem~\ref{th:small}.
\end{proof}

\subsection{Local Fourier equations}

Fix a retained rank-one anchor $v$ in a saturated family and a singular $t$ with $B(v,t)=1$. On $D=\langle v,t\rangle^\perp$ write $\Omega=\{a:q(a)=1\}$, $\chi_a(z)=(-1)^{B(a,z)}$ and $w(z)=t+z+q(z)v$. These are the 64 foreign points of $v$. Define
\[
 U(z)=P_{w(z)}u_v,\quad h(z)=u_v^*U(z)=\|U(z)\|^2,\quad
 a_\alpha=\widehat h(\alpha).
\]
Hats denote sums against $\chi_\alpha$ with no normalizing factor.

\begin{theorem}[Walsh--Fourier rigidity]\label{th:walsh}
Suppose that the projections at singular points have perpendicular ranges on edges, resolve the identity on every generator, and have rank one at $v$. Then $64h(z)=8+\sum_{\alpha\in\Omega}a_\alpha\chi_\alpha(z)$. The nonconstant coefficient vector is zero, a singleton, or a scalar multiple of a full sign word. Up to translation of $z$ and overall sign there are two full words. In the model of even subsets of eight labels modulo complementation, $\Omega$ is the set of 28 edges. Representatives are $\epsilon_{ij}=1$ and $\epsilon_{ij}=(-1)^{|\{i,j\}\cap\{0\}|}$. If one foreign point is deleted, every nonconstant profile is obtained from a signed singleton or a full word by setting $c=-8/\min_z\sum_\alpha\epsilon_\alpha\chi_\alpha(z)$ with $c>0$.
\end{theorem}
\begin{proof}
Each coset of a maximal singular three-space $L\subset D$ completes to a generator with seven neighbors of $v$. Hence $\sum_{z\in z_0+L}U(z)=u_v$. Since $L=L^\perp$, this gives $\widehat U(0)=8u_v$ and $\widehat U(s)=0$ for every nonzero singular $s$. For $\alpha,\beta\in\Omega$ write $K_{\alpha\beta}$ for the Hermitian Gram matrix of $(I-P_v)\widehat U(\alpha)$, and $G=K+aa^t$.

The generator on $v$ and $p_{b,\ell}=\ell+bv$ ($0\ne\ell\in L$, $b=0,1$) resolves $I$. If $e$ belongs to the range at $p_{b,\ell}$, its coefficient $e^*U(z)$ vanishes off $B(\ell,z)=1-b$. Translation of its Fourier argument by $\ell$ multiplies it by $(-1)^{1-b}$, and it vanishes at $\alpha$ if $B(\alpha,\ell)=1$. For a fixed difference $d\ne0$, expand $K_{\alpha,\alpha+d}$ in orthonormal bases for these ranges. If $d\notin L$, precisely one $\ell\ne0$ in $L$ is perpendicular to both $d$ and $\alpha$. Translating both arguments by this $\ell$ preserves the ordered entry. Enumerating all singular $L$ connects all twelve ordered pairs for each of the 63 differences, including each reversed pair. Thus each block of $K$ is constant and real, also for complex representations.

For nonzero singular $s$, $w(z)$ and $w(z+s)$ are adjacent. Fourier transforming $U(z)^*U(z+s)=0$ at $d$ gives, on the six unordered pairs $\alpha+\beta=d$, the matrix with entries $\chi_\alpha(s)+\chi_\beta(s)$. The omitted zero-frequency terms contribute $8(1+\chi_d(s))a_d$, with $a_d=0$ on singular $d$. For nonsingular $d$ the matrix has rank six and $G_{\alpha\beta}=4a_d$. For singular $d$ the kernel is the line of signs $(+,+,+,-,-,-)$ in a suitable pair order. Products $a_\alpha a_\beta$ are consequently equal within one group of six or two groups of three.

Start with each of the 378 frequency pairs. Whenever the current support contains both ends of a group member, add all endpoints of that group. Every closure has size 28. On full support the equal-product equations on log absolute values have rank 27, so all magnitudes agree. Over $\F_2$ the sign equations for nonsingular differences alone have nullity eight. The $256$ words consist of the two displayed words, their negatives and their 64 translates. Each satisfies the singular-difference equations. These are finite calculations on $D$ with $q(i)=|i|/2\bmod2$ in the eight-label quotient. This gives the asserted list. A zero value of the nonnegative $h$ determines its scale.
\end{proof}

\emph{Terminology.} A \emph{row} at a retained point $v$ is a profile $w\mapsto h_v(w)$ permitted by Theorem~\ref{th:walsh}. It is \emph{integral} if all its values lie in $\{0,1\}$; its unit entries then form an ovoid through $v$, and we call it an \emph{ovoid row}. Otherwise it is \emph{fractional}; a \emph{quarter row} (respectively, \emph{seventh row}) is a fractional row taking the value $1/4$ (respectively, $1/7$). A \emph{reciprocity pass} discards each row at $v$ for which some retained $w$ has no remaining row satisfying $h_w(v)=h_v(w)$.

\begin{lemma}[The free amplitude]\label{le:schur}
In a representation of all of $\X$ in $\C^{15}$, at any anchor the flat profile is impossible. A singleton has amplitude $8$ up to sign. In the two full families only the ovoid endpoint can occur.
\end{lemma}
\begin{proof}
Every generator is a basis, so $K\succeq0$ and $\rk K\le14$. Index its coordinates by the edges of $K_8$ and let $E$ be the unsigned $8$-by-$28$ vertex--edge incidence matrix. The diagonal Fourier equations at $d=0$ read $\sum G_{ee}=448$, $\sum\chi_e(s)G_{ee}=-64$ for singular $s\ne0$. Their homogeneous kernel is $E^t\{w:\sum w_i=0\}$, by rank 21 and direct substitution. In particular
\[
                   G_{ij,ij}=16+w_i+w_j,\qquad \sum_i w_i=0 .
\]
Write $x_e=K_{ee}$. On every perfect matching its four values satisfy $x_e\le\sum_{f\ne e}x_f$ where the sum runs over the matching. Indeed the four frequencies are $\alpha+(L\cap\alpha^\perp)$ for a singular $L$. In the preceding generator basis, the three nonzero $\ell\in L\cap\alpha^\perp$ split the four diagonal entries into sums of nonnegative contributions equal in pairs. Each contribution at one vertex occurs also at a second vertex. Enumeration gives all 105 matchings in this way.

For the flat profile all off-diagonals vanish. For $e=ij$ let $T_e$ be the sum over its 15 disjoint edges. The diagonal formula gives $5x_e+T_e=320$. Summing the matching inequalities through $e$ gives $5x_e\le T_e$, whence $x_e\le32$. Since their sum is 448 and at most 14 are positive, all are 0 or 32. The vector $(x-16)/16$ would have entries $\pm1$ in the seven-dimensional diagonal kernel. Enumerating signs on seven pivot coordinates gives no such vector.

For a singleton on edge $01$ translate to make its coefficient $c>0$. Nonnegativity gives $c\le8$. The only off-diagonals are six disjoint pairs $(0i,1i)$ of value $4c$. At least eight of the remaining sixteen diagonal entries vanish by the rank bound. On the fifteen edges among the other six labels put $t_i=8+w_i$, so $x_{ij}=t_i+t_j$. At least seven such sums vanish. A negative $t_i$ would force all other $t_j$ positive, allowing at most five zeros. Thus five or more $t_i$ vanish. If the last equals $t>0$, match its vertex to 0 and a zero vertex to 1, then interchange 0 and 1. The matching inequalities give $(8+w_0)+t\le8+w_1$ and $(8+w_1)+t\le8+w_0$. Hence all six vanish. Matching $01$ to three zero edges gives $x_{01}=16+w_0+w_1-c^2=0$. Since $w_0+w_1=48$, this forces $c=8$.

For full support allow $c$ to have either sign. The all-plus word has Walsh values $28,4,-4$, giving $-2/7\le c\le2$. The other has values $14,-2$, giving $-4/7\le c\le4$. Conjugate $K$ by the diagonal sign word in each case. The block equations above give
\[
 K'=\diag(t_i+t_j)_{ij}+E^tHE,\qquad t_i=\lambda/2+w_i ,
\]
where the two possibilities are
\[
 \begin{array}{c|cc}
     &\lambda&H\\ \hline
 \text{character}&16-8c&4cI-(c^2/4)J\\
 \text{ovoid}&(4-c)^2&c(4-c)I .
 \end{array}
\]
For example, intersecting edges have nonsingular difference and $E^tE$ has entry one there. Disjoint edges have singular difference and the two alternating halves give the entries displayed in the table. Negative $c$ makes $H$ negative definite. Positivity on each coordinate then forces all diagonal entries of the first summand strictly positive, giving $\rk K'\ge28-8=20$.

In the open positive intervals $H$ is positive definite. Let $Z$ be the zero edges of the diagonal summand, $z=|Z|$, $k=\rk E_Z$. Split off a nonsingular principal $k$-block from their Gram matrix. Its Schur complement on the other $28-z$ edges is their invertible diagonal plus a Gram matrix of rank at most $8-k$, by orthogonally projecting $H^{1/2}E$ away from the zero columns' span. Thus $\rk K'\ge20-z+2k$, requiring $z-2k\ge6$.

If $m$ of the $t_i$ vanish, the zero edges form a clique on those $m$ vertices and disjoint complete bipartite graphs on groups of opposite nonzero values. A clique on $m\ge3$ has incidence rank $m$ (rank one at $m=2$), and a bipartite component $K_{a,b}$ has rank $a+b-1$. To maximize $z-2k$ over the latter components on at most $n$ vertices, take the maximum of zero and $ab-2(a+b-1)+f(n-a-b)$ for positive $a,b$ with $a+b\le n$. For $m=0,\ldots,8$ the maxima are $2,0,-1,-3,-2,0,3,7,12$. Since $\sum t_i=4\lambda>0$, only $m=7$ survives.

Let $F$ consist of the seven coordinate columns on the remaining vertex's star and the seven transposed incidence rows of the other vertices. Its rank is 14. The last incidence row is the sum of those star axes. Consequently $K'=F M_{14}F^t$. One can recover $M_{14}$ by choosing any invertible $14$-row submatrix of $F$ and multiplying the corresponding principal matrix on both sides by the inverse and its transpose. Equivalently, writing $H=hI+bJ$, $s=4\lambda$, and $\delta_j=h^{j-1}(h+jb)$, direct elimination gives $\det M_{14}=s^6(s\delta_7+7\delta_8)$. The two determinants are
\[
  2^{49}c^7(2-c)^7,\qquad 2^{12}c^7(4-c)^{20}(3c+16).
\]
Both are nonzero throughout their respective open intervals. The inverse Walsh evaluation matrix on a half $B(\ell,z)=b'$ has rows $(\chi_e(z)\epsilon_e)_e F$. For each of the eight stars and both families its ranks on the 70 halves are 13 on 35 and 14 on 35. A half of rank 14 spans $u_v^\perp$ in its perpendicular evaluations, yet the unit neighbor $u_{p_{b',\ell}}$ is perpendicular to all of them. This excludes every interior amplitude.

At the character endpoint $c=2$ the matrix for $w=0$ is $K_0$, with diagonal 12, entries 4 on intersecting edges and $-4$ on disjoint edges. It satisfies $K_0^2=48K_0$. Compress $K$ to $\ker K_0$ using $T=I-K_0/48$. The compression is positive with trace $\tfrac34\sum_{ij}(w_i+w_j)=0$. The seven compressed diagonal basis matrices $T\diag(E^tw)T$ are independent, so $w=0$. The 28 active perpendicular evaluations span a seven-space $L$ inside $u_v^\perp$. On $B(\ell,z)=0$ the twelve active vectors span $L$. On $B(\ell,z)=1$ the sixteen span a hyperplane of $L$. Thus the $p_{0,\ell}$ lie in $L^\perp\cap u_v^\perp$. For a singular three-space through $\ell$, seven such points give an orthonormal basis there. Both $p_{1,\ell}$ and $w(\ell)$ are perpendicular to those seven and to $u_v$. Their vectors lie on the perpendicular in $L$ to the same sixteen active vectors. For $B(\ell,\ell')=1$, the normalized squared inner product of these perpendiculars is $1/4$ (from the inverse Walsh Gram on $L$, for all 280 unordered choices). But $p_{1,\ell}$ and $w(\ell')$ are adjacent. This excludes the endpoint.
\end{proof}

\begin{theorem}[The undeleted lower bound]\label{th:full}
$\xiC(\X)\ge16$ and $\xiC(V_{126})\ge15$.
\end{theorem}
\begin{proof}
For a singleton at $c=8$, the six blocks have off-diagonal 32 and diagonal sums at least 64 by positivity. In fact their sums are exactly 64: the singleton diagonal subtracted from $G$ is $c^2$, so $\tr K=448-64=384$. All isolated diagonal entries vanish, and all six blocks are the all-32 matrix. Their image is a six-space $L\subset u_v^\perp$. The 32 active $w(z)$ have $h(z)=1/4$ and their physical rays lie in $\C u_v+L$. The other 32 have $h(z)=0$.

For a neighbor $p_{b,\ell}$ the active perpendicular evaluations on its orthogonal half have rank six if $B(\ell,\alpha)=1$ and five otherwise, where $\alpha$ is the singleton frequency. Each singular three-space has four of the former $\ell$'s, giving eight orthonormal vectors in the eight-dimensional orthogonal complement of $\C u_v+L$. The six other neighbor vectors in this basis therefore lie in $L$, each on the perpendicular line to a rank-five half. Each inactive $w(z)$ sees fifteen such lines spanning $L$, by the six-coordinate inverse Walsh Gram computation. Thus it too lies in the eight-dimensional complement. In binary coordinates the split is precisely $B(x,\alpha)=0,1$, of sizes $63,72$, since $B(w(z),\alpha)=B(z,\alpha)$. It would represent $V_{72}$ in eight dimensions, contrary to Lemma~\ref{le:sections}.

The only remaining profile is the ovoid endpoint $c=4$. Eight of the 64 values of $h$ are one and the rest zero. At each anchor these eight points and the anchor itself therefore carry the same ray and are pairwise foreign. Parallelism partitions $\X$ into fifteen ovoids. For any ovoid $O'$ its binary Gram $I+J$ gives $\sum_{o\in O'}o=0$ and $\sum_{o\in O'}B(x,o)o=x$ (pair with the spanning ovoid to check the latter identity). Thus for $B(x,y)=1$,
\[
 |O'\cap x^\perp\cap y^\perp|\equiv
 \sum_{o\in O'}(1+B(x,o))(1+B(y,o))=1+B(x,y)=0\pmod2 .
\]
The common singular section has 35 points, so no such partition exists. Finally a representation of $V_{126}$ extends to $\X$ by assigning one new perpendicular axis to all of $O$. This proves the second bound.
\end{proof}

\section{Ovoid deletions and the matching table}\label{sec:holes}

\begin{lemma}[One-ray ovoid extension]\label{le:axis}
For $S\subseteq V_{126}$ one has $\xiC(\X\setminus S)\le\xiC(V_{126}\setminus S)+1$.
\end{lemma}
\begin{proof}
Take a representation of the smaller graph. Give every ovoid point the same new unit vector perpendicular to all its rays. All edges from the ovoid now have orthogonal endpoints and the ovoid has no internal edges.
\end{proof}

\begin{lemma}[Restoration by incidence columns]\label{le:restore}
Suppose deleting $S$ leaves a representation in $\C^{15}$. If the intact incidence rows have rank $51-|S|$ and each $s\in S$ has a generator meeting $S$ just in $s$, the representation extends to $\X$.
\end{lemma}
\begin{proof}
Every entry of $Q_C$ belongs to $\im M$, since the constant vector belongs to $\im M$. It vanishes on intact generators. The $|S|$ independent columns of the holes span this kernel by the rank hypothesis. Write $Q_C=\sum_{s\in C\cap S}R_s$ with Hermitian coefficients. A private generator makes each $R_s$ a rank-one projector. On any generator, taking the trace of the square shows that the sum of the pairwise traces $\tr(R_sR_t)$ vanishes. Each is nonnegative. Thus the inserted rays are orthogonal to each other on edges, and to every retained ray on the same generator, as required.
\end{proof}

Transvections at a point and at a marked second point give 57 representatives of marked pairs of further points. They cover all $13\,232\,835$ four-subsets. In each case intact rank is 47 and every hole has a private generator. The same test gives rank 36 for a deleted generator and rank 34 after also deleting two foreign exterior points (one stabilizer orbit of size 3,360). Lemma~\ref{le:restore} and Theorem~\ref{th:full} exclude dimension 15 in each case. Monotonicity treats fewer than four deletions. Deleting any further four points of $V_{126}$ still requires dimension at least 15, by Lemma~\ref{le:axis} and the four-point result. This covers all 1,260 Type-A and 2,520 Type-B pairs. For Type B the marked linear constraints also give a direct parity test. The 210 avoiding incidence rows have rank 49 in the 51-dimensional column space. The two missing columns therefore restore one rank-one projector at each center, the complement of the thirteen retained rays on a generator of its star. This gives fourteen-dimensional bases on the entire ovoid complement. Transport the Walsh lists at the ordinary anchors. The quarter rows either miss a generator sum or require two singleton traces to equal a doubleton trace. The resulting ovoid rows meet the 33 retained common neighbors evenly, whereas their total weight there is odd. The independent computation enumerates both the marked linear system and these row tests.

\begin{finiteprop}[Saturated residuals]\label{pr:residual}
A set of 18 points meeting every generator twice has a complement of complex rank at least 14. Removing three disjoint ovoids requires at least 13 dimensions. Fix five ovoid points $S$, the unique four-set $a$ perpendicular to exactly $S$ in that ovoid, and $Y=a+S$. If two ovoids avoid $S\cup Y$ and meet exactly at $a$, deleting their union together with $S\cup Y$ also leaves rank at least 13.
\end{finiteprop}
\begin{proof}
At the putative clique dimension, all generator sums are identities. Apply Theorem~\ref{th:walsh} to each retained point, discarding profiles nonzero on the deletion. Discard a row at $v$ whenever some ordinary partner $w$ has no row with the transposed value $h_w(v)=h_v(w)$. An integral row identifies a whole parallel class. For example, partition the nine labels into triples $A_i$, $i\in\Z/3$. The 18 points $A_i\cup\{v\}$, $v\notin A_i$, split into two ovoids according as $v\in A_{i+1}$ or $A_{i-1}$. On their complement the 171 quarter rows disappear in one reciprocity pass. Deleting also the original ovoid leaves 81 quarter rows, which disappear in the same way. More generally three deleted ovoids can be restored on three new axes, proving the second bound directly.

For the first assertion enumerate unions meeting each generator twice by extending a partial set in a generator still short of two and rejecting excesses. The 510,720 solutions have four marked representatives (a point of the set fixed) and two unmarked ones. Three representatives are related by invertible binary isometries, and the number of triples whose sum belongs to the set distinguishes the other representative, 36 versus 120. For each representative reciprocity leaves only ovoid rows, and its deleted set admits a three-coloring. Thirteen ovoid classes on the complement would give a sixteen-coloring of $\X$.

For the last assertion generate the ovoids through $a$ by extending independent sets and keep the pairs with the stated intersections. The 1,120 unordered pairs have seven orbits under the permutations of $S$ and its four complementary labels, of sizes $60,360,80,360,120,20,120$. On their complements the fractional rows (72 or 34 per representative) all fail reciprocity. To test the remaining rows select an uncovered point and branch on each ovoid through it disjoint from the chosen classes. The seven trees have $205,403,205,402,397,205,397$ nodes and no covers. For comparison, on $R_{108}^{\rm lin}$ the three overlapping tight $V_{72}$ sections give a sum $3I$ on each of the three 36-point parts. A quarter row has counts $(4,16,16)$ there, in some order, whereas all three counts must be 12. Thus at equality its classes also come from ovoids.
\end{proof}

\begin{finiteprop}[Five and six holes]\label{pr:five}
For $k=5,6$ one has $\xiC(\X\setminus S_k)=\xiR(\X\setminus S_k)=\chi(\X\setminus S_k)=16$.
\end{finiteprop}
\begin{proof}
An explicit seventeen-color word has the class of masks $\{294,393,401,408\}$ contained in an ovoid. Deleting it and a fifth ovoid point removes a color. Transitivity carries this upper bound to every marked deletion. Restoring any subset of the ovoid on a single new color proves the chromatic lower bound for all $k$ under consideration.

Suppose first $k=5$ and dimension 15. Use $a,S,Y$ as above and write $y_i=a+z_i$. Intact rank 45 leaves a six-dimensional space spanned by the five independent hole columns and the column of $a$. Every generator through $a$ meets $S$. The deficiency at $z_i$ is $R_i$ off $a$ and $Q_i=R_i+\Delta$ through $a$. If $\Delta=0$, restore the holes. Otherwise its range is a plane $L$ containing the images of every $R_i,Q_i$. The 60 neighbors in $N(a)\setminus(S\cup Y)$ are perpendicular to $L$, by incidence with both types of generator for the same $i$.

If $\Pi_Lu_a\ne0$, all $Q_i$ project on its perpendicular in $L$, so all $R_i=\rho\rho^*$ agree. Every ordinary site outside $Y,\{a\}$ is on a broken generator avoiding $a$, except possibly the four retained ovoid points. For each $y_i$ and retained ovoid point $b$ a common intact basis gives $\rho=P_{y_i}\rho+P_b\rho$. Both summands are constant in their own index. A nonzero $P_b\rho$ makes all four retained ovoid rays equal. Every four-set other than $a$ sees one of these four, so placing the entire ovoid on that ray represents the one-point deletion in dimension 15. Hence all $P_{y_i}=\rho\rho^*$.

If $u_a\perp L$, compression through $a,y_i$ gives $P_{y_i}+Q_i=I_L$ and $P_{y_i}+R_i=I_L-\Delta$. A nonneighbor of $a$ sees exactly one of $y_i,z_i$ for each $i$. Some such site has nonzero projection to $L$, by an intact basis. Its perpendicular line is therefore one member of each unordered pair $(P_{y_i},R_i)$, and their fixed sum fixes the other member. If the two members differ, only complementary adjacency signatures to $Y$ can permit a nonzero projection. All signatures have odd weight in length five, leaving one choice. Intact bases through $y_i$ then force a common $P_{y_i}$ and a common $Q_i$.

Write their respective rays as $e,b$. Remove $Y$ on the $e$-axis and replace $P_a$ by $P_a+bb^*$. This gives a saturated representation in $e^\perp$ of dimension 14, with 124 ordinary anchors and one double point. The Walsh lists contain 4,832 ovoid, 672 pure quarter, 784 mixed quarter and 64 seventh rows. For each quarter profile the vectors $P_yu_v$ satisfy the generator sums. Express them in a basis of seven or eight free vectors and impose their norms and zero edge products on the Hermitian Gram. Rational elimination gives a unique real Gram and pairwise squared overlaps $0,1/4,1$ on ordinary quarter partners. One reciprocity pass leaves 64 mixed rows besides the ovoid rows. Each has $h(a)=1$ and three pairwise adjacent quarter partners. Their rows must likewise have $h(a)=1$, placing three orthogonal vectors in a two-plane. The resulting integral classes resolve $9I_{14}$. Testing the double point gives 16 ordinary vectors in its plane, in two classes of eight that complete to ovoids through $a$. The last twelve classes would cover a residual excluded by Proposition~\ref{pr:residual}.

For six holes $z_0,\ldots,z_5$ let $X_i=\{6,7,8,i\}$. An intact minor has determinant 97 modulo 101. Six hole and five independent special columns give the complementary nullity 11, hence intact rank 40. The 180 broken generators occur six to each off-diagonal entry $Q_{zi}=R_z+T_i$ of a six by six array. A row-only table restores the holes. If five column offsets agree, the hole opposite the exceptional column has a constant star and can be restored. For a mixed table, identify equal row and column offsets and use the rectangle rule proved below. The 259 canonical grids leave six after consistency and local incidence. Four force trace weights $-1$ or $-1/2$. The grid with column partition $000111$ splits off two ovoids, leaving a forbidden saturated 117-point section. The grid $012222$ splits off a bipartite block and an ovoid-partitioned 117-point section, giving sixteen colors on $\X$.

For a column-only table merge the normal at $X_i$ with its ray, obtaining six double sites and 123 ordinary sites with the holes padded by zero. The same Walsh constraints give 5,658 ovoid rows and a fractional locus contained in one 63-point parabolic section. Each fractional row has its 32 quarter partners exactly at the foreign points within this section. Their foreign graph is connected, so a single fractional row propagates to all 63 ordinary section sites. All these rows vanish outside the section. An ordinary anchor outside it would have an integral row giving an ovoid disjoint from the section, impossible since the sum of an ovoid is zero and nine is odd. If all rows are integral, choose an intact generator avoiding all double sites. Its ordinary basis diagonalizes every projector, as each diagonal entry is zero or one. Each basis axis gives an ovoid row. The common perpendicular of $z_5,X_5$ contains 35 sites, all ordinary, whereas each ovoid contributes evenly by the binary parity identity of Theorem~\ref{th:full}. These tests exclude dimension 15.
\end{proof}

\subsection{Projectors indexed by perfect matchings}
For seven holes label the retained ovoid points $7,8$. Use the eight matching labels $0,\ldots,6,*$ (calling $*$ the \emph{dummy} label), distinct from the polar point labels. The edge $ij$ represents $\{7,8,i,j\}$ and $i*$ represents $o_i$. The corresponding columns vanish on the 60 intact generators. On a broken generator the selected edges form a perfect matching, and each of the 105 matchings occurs twice. Intact rank 30 leaves dimension 21, precisely the rank of the 28 edge columns. Thus every deficiency table in dimension 15 has the form
\[
                  Q_m=D+\sum_{ij\in m}W_{ij}.
\]
It takes rank-one projector values on broken generators. For eight holes the 30 intact rows have rank 15 and the vanishing subspace has dimension 36.

\begin{lemma}[Rectangles of pure projectors]\label{le:grid}
A nonzero difference of rank-one orthoprojectors determines the plane of its two rays. In an additive three by three array of such projectors, two row offsets coincide or two column offsets coincide. Among at most six distinct projectors containing a nondegenerate additive rectangle and a ray outside its plane, that rectangle is unique.
\end{lemma}
\begin{proof}
The difference has rank two on the span, by its nonzero determinant there. Thus parallel nonzero chords have their endpoints in the same complex plane. In a rectangle with both directions nonzero, opposite corners are distinct by strict convexity of the unit Hilbert--Schmidt sphere. All four lie in one plane. In a two-space a pure state is $(I+s\cdot\sigma)/2$, where $\sigma$ are the three Pauli matrices and $s\in S^2$. Subtracting the four unit norm identities shows that the two Bloch differences are orthogonal. If all three offsets in each direction were distinct, the overlapping rectangles would share planes and their row and column difference spaces would have dimension at least two each in $\R^3$.

A rectangle cannot use only one outside projector, by compression to the perpendicular plane complement. Two distinct outside projectors cannot have difference supported on the plane: writing their vectors $(a,b),(c,d)$ in the orthogonal decomposition gives $bb^*=dd^*$, then after a common phase $b=d\ne0$ and $ab^*=cd^*$ gives $a=c$. Their sum also has nonzero compression. Any second rectangle is therefore in the same Bloch sphere and shares at least three vertices with the first. Three corners of an inscribed rectangle determine its fourth, since its diagonal is the hypotenuse of the right triangle.
\end{proof}

\begin{finiteprop}[Restrictions before the seven-label census]\label{pr:short}
The deficiency rays cannot lie in a common plane. There must be at least eight different projectors, and every representation of the additive table with a \emph{passive} label (one incident to no edge with nonzero increment) has at least seven \emph{active} labels (labels incident to at least one nonzero edge increment).
\end{finiteprop}
\begin{proof}
A constant deleted star restores its hole and contradicts Proposition~\ref{pr:five}. In a common plane $L$ every broken generator needs a site projecting nontrivially onto $L$ and thus seeing only one value. Branch on the fourteen retained sites of such a generator and impose equality of its incident tags by rational elimination. The 1,295 partitions give five coarsened patterns up to relabeling. At sizes $(15,15,15,60)$ and $(15,30,60)$ the two retained ovoid weights have sum three, exceeding two. At $(33,72)$ the quotient table is constant. At $(9,24,72)$ its three values are collinear. At $(45,60)$ the two classes select or avoid the edges of an ordinary triangle.

For the last pattern let $a,b$ be its two normals. Testing $a$ on generators with normal $b$ gives $P_ya+P_za=(I-bb^*)a$ on a connected bipartite graph on groups of five and three sites. The summands are constant on each group. Testing $b$ gives two further groups of five each. Each of the remaining 108 four-sets sees a member of each group. Thus both right sides lie perpendicular to the 108 rays. Their span is $L$, and the 108 sites form the last residual in Proposition~\ref{pr:residual}, so their perpendicular space is precisely $L$. A group with nonzero summand has a common ray in $L$. A zero summand puts the group perpendicular to both normals. Each retained ovoid point lies in an intact generator with fourteen ordinary rays. Their span is invariant under $\Pi_L$ by the preceding dichotomy. Its one-dimensional orthogonal complement is also invariant, so this last ray lies in $L$ or in $L^\perp$. Consequently the sites in $L$, together with the holes, meet each generator twice and the complement lies in $\C^{13}$, contradicting Proposition~\ref{pr:residual}.

The 140 complementary-quartet rectangle equations on 105 matchings have rank 84. Their kernel is exactly the additive tables. Assign bits to 21 pivot entries, bounding each dependent linear form by its attainable interval on the unassigned bits. This produces 1,066 Boolean functions, the constants, star selections, triangle selections and their complements. Partitioning the domain into nonempty constant-star-free additive classes gives 35, 105 and 35 possibilities with two, three and four classes, and none with more. Purely additive class indicators yield a constant hole star or a triangle-selector table. For this last table the three special sites with constant incident value have planes $B_j$ spanned by their ray and normal. Testing the outside normal $a$ on the connected incidences gives constant $\Pi_{B_j}a=z$. If $z\ne0$ rechoose each basis of $B_j$ with the common line $\C z$ as normal, giving a common plane. If $z=0$, five sites lie on $a$ and merging the three $B_j$ gives three double sites in $a^\perp$. Two Walsh reciprocity passes on the 120 ordinary sites leave 4,044 integral rows. An ordinary basis avoiding the double sites diagonalizes all three double projectors. This gives a fifteen-coloring, impossible by restoring the holes on a sixteenth color.

If a class indicator is nonadditive, it violates a quartet, hence there is a nondegenerate rectangle. With five values enumerate its two Boolean coordinates and the disjoint outside indicator. Of 7,072 candidates, five inequivalent cases survive the star and free-site tests. Three force negative trace weights and two force an orthogonal outside ray and twelve unit-weight sites in the plane, whose twelve ray--normal two-planes can be rebased so that the resulting generator normals commute. With six values Lemma~\ref{le:grid} makes the two remaining indicators and both rectangle coordinates Boolean additive. Sixty assignments survive, with four inequivalent masks. The first two force $1=0$ in the generator equations and the last two a site weight $-1/2$. With seven values enumerate the rectangle relations on up to six Bloch vectors (a relation pairs disjoint pairs with equal sums). With one rectangle and three further colors there is no compatible pair of complementary quartets. With six planar rays and one outside, 6,130 admissible partitions all violate the plane trace bounds. Two distinct rectangle planes can share just one ray. Of 2,415 star-free partitions, the trace bounds leave two orbits of sizes 210 and 105. In the former, the incidence equations put a ray in the plane intersection that is required distinct from it. In the latter, two distinct rays in the second plane are both perpendicular to its intersection with the first. This proves the eight-value bound.

For support on four or five labels propagate equality of planes determined by nonzero chords, orthogonality at adjacent sites, completion of fourteen vectors in a basis, and the generator equations tested on a base normal. The four-label cases reduce to a triangle or two rectangle planes and one isolated increment. The latter forces a fourteen-clique perpendicular to a plane or twelve unit sites permitting commuting normals. On five labels the 23 ordinary and 63 dummy-marked orbits reduce to masks $127,511,1023$ on each core. In mask 511 the disjointness graph is connected, giving one plane. For 127 the trace equations on its six-cycle plane force a negative weight. For 1023 the constant term has rank at most three. Rank one admits the anchored test, rank two a common plane, and rank three gives inertia $(2,1)$. Orthogonality of disjoint edge vectors for this form leaves 37 site variables whose trace equations require weight $-5/3$.

On six labels a plane is determined by toggling any active edge with fixed partners. Four compatible toggles identify planes. This eliminates 26,152 of the 27,449 supports at once. For proper supports branch on identifications of the remaining planes, reducing equalities exactly and projecting intervals $0\le p_y,\tau_j\le1$ in the generator trace system. Each leaf is inconsistent, has too few projectors, or has twelve unit sites permitting commuting normals. On the complete support partition the fifteen increments by equality. Two complementary triangles cannot both have three colors by Lemma~\ref{le:grid}, and a constant five-star allows a change of passive label. Generation and coarsening of restricted-growth words give 42,020 orbits. Plane propagation excludes 41,993. Among the remaining 27, ten have at most seven values, two have constant five-label core with inconsistent ambient equations, twelve fail plane intersection branching, and two give $P+P'=2P''$ for distinct projectors. In the last orbit the 45 two-edge matchings lie in one plane and all fifteen three-edge matchings have one outside value. Each of the 40 embeddings requires two distinct lines in that plane perpendicular to a third. This proves the assertion for both placements of the matching dummy.
\end{proof}

\begin{theorem}[Complete seven-hole obstruction]\label{th:seven}
The seven-hole graph has complex and real orthogonal rank and chromatic number sixteen.
\end{theorem}
\begin{proof}
Anchor the coefficients at a label $h$. Set $Z^h_{ih}=0$ and
\[
 Z^h_{ij}=W_{ij}-W_{ih}-W_{jh}\quad(i,j\ne h),\qquad D'=D+\sum_{i\ne h}W_{ih}.
\]
Expansion on the three edges avoiding $h$ recovers $Q_m$. Subtracting a common matrix $X$ on these 21 edges and adding $3X$ to $D'$ also preserves the table. Quartets using $h$ show that all anchored edge traces are equal, hence a proper support has traceless increments. If $W_{uj}-W_{vj}$ is constant in $j\notin\{u,v\}$, anchoring at $u$ makes the remaining $v$-row constant. Subtracting it leaves at most six active labels, excluded by Proposition~\ref{pr:short}.

Fix the passive label. Order the 21 edges of the other seven labels lexicographically, starting at bit zero. Use the least mask in each vertex-permutation orbit. Inclusion--exclusion gives $\sum_{j=0}^7(-1)^j\binom7j2^{\binom{7-j}2}=1\,887\,284$ labelled masks without isolates. Generating them and removing complete permutation orbits gives 888 representatives. A tag is the intersection of a matching with the support. Write $a_t$ for its bit vector. The actual projector is an affine function of $a_t$.

\emph{Inference on a fixed support.}
Keep a rational row space of forced equations on the increments. Reduce differences of tags modulo this space. Reject if a required active edge reduces to zero, at most seven distinct tags remain, or a deleted star becomes constant. Three distinct collinear points cannot represent three different projectors. Extremality of the middle point forces equality of the endpoints. Impose these equations. An actual nonzero difference identifies a two-plane on every parallel chord. Close plane memberships under affine span, since an affine combination of operators supported on a plane is supported there. Merge planes sharing two distinct rays. If two planes share tags not yet certified distinct, branch on equality of the planes or equality of all shared rays.

For each retained $y$ start with its incident broken tags. Its zero set $\{t:u_y^*Q_tu_y=0\}$ is closed under affine span, and two distinct rays from one plane put that entire plane in the zero set. If all retained members of a generator annihilate $Q_t$, its deficiency must equal $Q_t$ or the generator is intact and no such unit ray exists. Compression to a certified plane requires at least two available sites on an intact generator and one on a broken generator. More generally, with $p_y=\|\Pi_Lu_y\|^2$ and $\tau_t=\tr(\Pi_LQ_t)$ solve
\[
 \sum_{y\in C\setminus S_7}p_y=2-\tau_{t(C)},\qquad 0\le p_y,\tau_t\le1 .
\]
Set $\tau=0$ on intact generators and $\tau_t=1$ for known plane members. In each rationally reduced row $\sum a_jx_j=b$ one needs $\sum\min(0,a_j)\le b\le\sum\max(0,a_j)$. Violation certifies an empty branch.

The first sweep starts with one plane per nonzero single-edge toggle. It applies the tag count, toggle connectivity, affine closure, two-plane branching, and finally the zero-set test in all placements of the physical dummy. The respective new eliminations, in orbits and labelled supports, are
\[
 (1,7),\quad (754,1\,720\,109),\quad (76,141\,687),\quad
 (8,1\,421),\quad (24,19\,425).
\]
Thus 25 masks remain. Table~\ref{tab:orbits} lists the complete residual set. For subsequent branching seek an additive three by three subarray and try each of the three row and three column equalities of Lemma~\ref{le:grid}. Omit an equality only if its difference is certified nonzero. Each retained child adds a new independent rational equation. A node with no contradiction and no valid grid counts as unresolved. In testing a mask vary the abstract label placed at the physical dummy up to automorphisms of the mask. The other seven physical labels permute the deleted points.

\begin{table}[htbp]
\caption{Canonical residual supports. The last column gives the obstruction and the largest number of grid-search nodes in a single embedding when applicable.}\label{tab:orbits}
\centering\small
\begin{tabular}{rrrrl}\toprule
ID&Mask&Edges&Orbit size&Obstruction\\\midrule
1&2047&11&21&Two hubs, partition and trace\\
2&32767&15&35&Grid and plane closure (37)\\
3&259903&15&70&Grid and plane closure (1)\\
4&259967&16&420&Grid and plane closure (1)\\
5&260095&17&210&Grid and plane closure (5)\\
6&262143&18&35&Reanchoring, triangle or star (1)\\
7&375791&15&210&Grid and plane closure (1)\\
8&375807&16&42&Reanchoring, triangle or star (1)\\
9&375871&13&105&Grid and plane closure (1)\\
10&376830&16&105&Grid and plane closure (1)\\
11&376831&17&105&Reanchoring, triangle or star (1)\\
12&377983&12&70&Grid and plane closure (1)\\
13&378879&15&210&Grid and plane closure (17)\\
14&393149&16&420&Grid and plane closure (1)\\
15&393151&17&420&Grid and plane closure (5)\\
16&393215&18&140&Reanchoring, triangle or star (1)\\
17&425919&16&315&Grid and plane closure (1)\\
18&425983&17&105&Grid and plane closure (17)\\
19&522111&17&630&Grid and plane closure (1)\\
20&522239&18&630&Grid and plane closure (5)\\
21&524287&19&105&Reanchoring, at most two edges (1)\\
22&1015743&18&105&Reanchoring, three-edge matching (5)\\
23&1015807&19&105&Reanchoring, at most two edges (5)\\
24&1048575&20&21&Reanchoring, singleton (1)\\
25&2097151&21&1&Common weight shift\\
\bottomrule\end{tabular}
\end{table}

Ordinary closure and grid recursion, including the two-passive-label test, already exclude fifteen masks, marked as grid in the table. None uses any list of subsequently excluded shapes. For mask 2047 the two highest-degree vertices are hubs. Matchings using their common edge have one exceptional tag. Other entries have form $D+A_i+B_j$, $i\ne j$, on six leaves including the passive leaf with zero weights. Enumerate equality partitions of the five nonpassive leaves separately for $A$ and $B$. Each has 52 partitions. A hub at the dummy makes a deleted star constant. In either other placement 2,327 of the 2,704 partition pairs fail the tag count or grid rule. Nonzero row and column chords determine planes, with diagonally opposite distinct corners by strict convexity. On these planes the boxed trace equations exclude the remaining 377 pairs with passive dummy and 373 with ordinary-leaf dummy. In the last four pairs two leaves agree in both partitions, giving a constant external row difference. This excludes the two-hub mask.

For each $h$ the \emph{whole} equality class of a reanchored weight $Z^h_{ij}$ is the missing-edge set after subtracting that weight. A group of formally equal entries must therefore fit inside an as yet possible missing-edge shape. If merging two groups would not fit, their difference is nonzero and certifies a chord. At the first use of this rule the possible shapes are a triangle, stars of at most five edges, and matchings of at most three edges, including their subsets. Orbit 22, whose complement is a matching of three, closes in five nodes for each of its three embeddings. Now permit the triangle, stars of at most five and matchings of at most two. This excludes orbits 6, 8, 11 and 16. With only one- and two-edge shapes, orbits 21 and 23 close. With only a singleton missing, each possible grid equality for orbit 24 would merge two edges, excluding it at the root. At each step containment is checked against every remaining mask before discarding the indicated group. Complete $K_7$ is excluded by subtracting any one of its weights, producing a proper or smaller support.

The eleven intermediate orbit IDs are $3,4,5,7,10,12,14,17,19,20,22$. Their canonical masks, the thirteen other proper masks, and the complete mask are pairwise disjoint sets. Comparing their union to the output of the first sweep gives empty symmetric difference. The orbit totals are $863+11+13+1=888$ and the labelled totals are $1\,882\,649+3\,185+1\,449+1=1\,887\,284$. This precludes dimension fifteen, while the coloring in Proposition~\ref{pr:five} restricts to sixteen colors.
\end{proof}

For $k=8$, the upper bound follows by restricting the $16$-coloring of $\X\setminus S_7$, while Section~\ref{sec:eighthole_complete} establishes the matching lower bound $\xiC(\X\setminus S_8)=16$ unconditionally. For $k=9$, the one-new-ray extension to $\X$ gives rank at least $15$ and the same coloring gives rank at most $16$; adding the missing independent points as a single color proves chromatic number $16$. Combined with Section~\ref{sec:eighthole_complete}, this finishes Theorem~\ref{th:holes}.

\section{Rigidity of the generator normals}\label{sec:normals}

In this section assume one of the two representations in Theorem~\ref{th:normals} exists. A representation of $V_{126}$ extends to $\X$ on one new axis without changing any $Q_C$. We can therefore work with all 135 point rays in dimension 16. The inserted rays have zero projection to $W$. Write $C\sim D$ for opposite-family generators meeting in a hyperplane.

\begin{lemma}[Spread and residue identities]\label{le:spread}
Put $A=9I-\sum_x P_x$. Its range is $W$, and $3\le r\le9$. Each point has $k_x\le5$. On every generator one has $\sum_{x\in C}v_xv_x^*=I_W-Q_C$, and $\sum_xp_x=9(r-1)$.
\end{lemma}
\begin{proof}
Every spread sums its nine deficiencies to $A$. Each family has 960 spreads and each generator occurs in 64, so averaging gives $\im A=W$. The sum of nine rank-one operators has rank at most nine. If $r=1$, all point rays are perpendicular to the normal. For $r=2$, sites seeing different normals are perpendicular to $W$. The other sites see just one line, constant along any edge joining two such sites because they share a generator. On each connected component rotate its $W$ coordinates so that this normal equals one fixed line. All point rays then lie in dimension fifteen, contrary to Theorem~\ref{th:full}.

Summing the point columns on the fifteen neighbors of a generator gives $\sum_{D\sim C}Q_D=6Q_C+A$. At a point $x$ index the two half-stars by points and planes of $\PG(3,2)$. Their sums agree, say $B_x$. For the plane $H_j$ of a generator $D_j$ on one side,
\[
 \sum_{i\in H_j}Q_{C_i}=B_x/3+2Q_{D_j}.
\]
Indeed each local line meets a plane in one or three points. Subtracting from $B_x$ gives $3Q_{D_j}\preceq B_x$. Testing with its pseudoinverse and summing the fifteen inequalities gives $\rk B_x\le5$. The frame identity follows by compression and summing on a spread.
\end{proof}

Suppose now that $r=3$. Cauchy--Binet on the rank-two frame in each generator gives $\sum_{\ell\subset C}t_\ell=1$. If $t_\ell>0$, the normal is fixed on the six generators on $\ell$. Each normal class consequently has equally many generators in the two families, since every positive line counts three times on each side.

\begin{lemma}[Rank-two frame at a single exceptional site]\label{le:frame}
If $P$ is a rank-two orthoprojector and $P=vv^*+H$, with $H$ positive and $v\notin\im H$, then $H$ has rank one and $\|v\|=1$.
\end{lemma}
\begin{proof}
The range of the sum is $\C v+\im H$, so $H$ has rank one. On $\im P$ the operator $I-vv^*$ has eigenvalues $1,1-\|v\|^2$. Its determinant vanishes, giving the conclusion.
\end{proof}

\begin{lemma}[Two-star color-class exclusion]\label{le:twostar}
Assume $r=3$, all $t_\ell<1$ and all $p_x<1$. A normal class cannot be the disjoint union of two point-stars.
\end{lemma}
\begin{proof}
The two centers $z,z'$ are foreign. Fix a generator $C$ through $z$. If $x,y\ne z$ have nonparallel nonzero projections in $C$, all six generators through $xy$ must belong to this class. A point off the line accounts for at most two of the six, as adjoining the point either gives a singular plane or gives no generator. Thus $z$ is on $xy$ and $y=x+z$. If there are two different off-center directions, every cross pair is of this form, so both classes are singletons and all positive wedge weight is on that one line. If there is at most one direction, the remaining summands in $I_2-v_zv_z^*$ have rank at most one, forcing $p_z=1$. Both possibilities violate the hypotheses.
\end{proof}

\begin{lemma}[Three- and four-color elimination without unit sites]\label{le:colors}
Assume $r=3$, $t_\ell<1$ and $p_x<1$ everywhere. Three or four distinct normal colors are impossible.
\end{lemma}
\begin{proof}
A point seeing normals of rank three has zero projection. Seeing two directions forces a specified perpendicular line, and seeing only the generator's own color leaves the full normal-perpendicular plane available. For any generator discard it as impossible if the candidate nonzero sites lie on one geometric line. Their wedge sum would be zero or the whole unit weight on that line. Also discard it if at most one site sees just its own color and all remaining candidates have the same forced direction. Removing that one site's summand from $I_2$ leaves rank at most one, forcing a unit site. These are the two local tests.

Distinct rank-one projectors in a nontrivial dependence have positive and negative parts with equal range. There must be at least two terms on either side, and with just four terms all four normals are coplanar. Thus three or four spanning normals have linearly independent projectors. Every class indicator is obtained by a real linear functional on the point-additive table $Q_C$. It is line-balanced: through any line the three generators on each side cover its perpendicular section with the same multiplicities, three on the line and one elsewhere. Every spread has the same number $m$ of generators of this class, and double counting gives class size $30m$.

For clarity we describe the finite line-balance test. At one point enumerate the two subsets of its fifteen plus and fifteen minus generators by matching their line-count vectors. There are 632 local types. Transport them to all points. In a partially specified set each point must extend one of its types. Impose common entries of all remaining types, then branch on inclusion or exclusion of the first undecided generator. Restrict size to $30m$ and forbid a full star. For $m=1,2,3$ the tree is empty at its feasible leaves. Removing a full star preserves balance, so all such sets split into disjoint stars. Size 30 is excluded by the same generator argument as in Lemma~\ref{le:twostar} with just one center. Hence $m\ge2$ and $\sum m=9$. For four colors the only partition is $(2,2,2,3)$, and for three it is $(2,2,5),(2,3,4)$ or $(3,3,3)$. Lemma~\ref{le:twostar} removes every partition containing two. For $(3,3,3)$ the nine mutually foreign centers form an ovoid. Enumerate partitions of its nine labels into three triples and apply the two local tests to each generator, using the perpendicular to the two seen colors at every two-color site. Every partition fails. This proof includes holes with zero projection.
\end{proof}

\begin{finiteprop}[Classes with no unit-weight line]\label{pr:unit}
At normal rank three there must be a line of weight one.
\end{finiteprop}
\begin{proof}
First suppose there is no unit site. In a generator $C$ of color $K$ group nonzero $v_x$ by parallelism. Every cross-class pair generates a line all six of whose generators lie in $K$. With three or more directions a noncollinear triple from different classes exists, since otherwise all sites lie on one line. Its three joins form a triangle. With two directions the rank-two identity gives orthogonal directions of total mass one each, so each has at least two sites. Their four cross-joins contain a triangle or form a skew quadrilateral. (In a coplanar quadrilateral two opposite joins meet, yielding a triangle.) Thus every generator in $K$ contains one of these two configurations of lines entirely supported by $K$.

To check the minimum size, form for each configuration the union of the six-generator stars of its lines. A triangle requires 14 generators and a skew quadrilateral 17. Start from the orbits of seeds at a fixed generator. If a selected generator still lacks a configuration, branch on adjoining each possible union there. Reject a set exceeding 22 in either family (the search also enforces the total bound 44). Full 270-bit keys identify duplicates by comparing the bitsets. The search, including all seeds, has 160,664,135 distinct nodes and no feasible closed set. Since the family counts agree, each class has at least 46 members. Six colors already exceed 270. With five colors there is a dependence, since independent classes would have $m\ge2$ on a nine-spread. One dependence uses four coplanar normals, and the fifth lies in no dependence: two such supports would have at least three common normals and the same plane. This fifth class is point-additive, has size $30m$ and cannot be a two-star class. It costs at least 90 members, giving $90+4\cdot46>270$. Lemma~\ref{le:colors} excludes the remaining color counts.

Now let $u$ count unit sites. Two adjacent units would put all wedge mass on their join. At a unit site $x_i$ any positive line in a generator through it must pass through it, by orthogonality to its unit vector $v_i$. Every such generator needs two distinct positive lines. For a fixed color in this star, the union of its positive line stars covers each of its members at least twice. Branch on adding the missing line through a generator covered only once. The minimum nonempty double cover has 18 members. Since $30<36$, the whole star has one normal $\nu_i$. Put $h_i=(\C v_i+\C\nu_i)^\perp\cap W$. Every other neighbor of $x_i$ projects into $h_i$.

On a generator through $x_i$, three foreign centers impose three independent binary functionals. An odd dependence fails at $x_i$, and a dependence of two would put their nonsingular sum in the generator. Their common all-ones fiber has just two sites. If the three associated $h$'s differ from $h_i$, all other off-center projections vanish and the remaining neighbor must be unit, a contradiction. Thus each unit has at most two other centers with different auxiliary lines. With five or more centers all $h_i$ coincide. For any five marked centers an avoiding generator has at most one site foreign to all five (5,376 anchored choices). In the rank-two identity the sole term outside $h_i$ would then be a unit. Every generator through any unit center has its normal perpendicular to the shared auxiliary line. Every generator avoiding the chosen five must also contain a unit, since its frame has rank two. This places all normals in the same two-space.

For four centers there is one auxiliary line or a partition into two pairs. The six common foreign sites form a star graph with five leaves. Among the 150 avoiding generators, 120 see a leaf alone and 30 see the apex and one leaf. A single term outside the span of the auxiliary lines in a rank-two resolution must have unit mass (restrict to the range and subtract its rank-one summand). In the one-line case a fifth unit follows. In the two-line case first the leaves and then the apex must project into that plane. Every avoiding normal is its perpendicular.

For three centers the common foreign sites induce $K_{6,6}$ minus a perfect matching. Each of the 180 avoiding generators meets this connected graph in an edge. On the sites adjacent only to center $i$ it meets a pair within a three-site slice of a generator through $i$. If $h_i$ differs from the other two, that slice has mass one in $h_i$, so every such pair has positive mass. Three distinct $h_i$ force the avoiding normal to be perpendicular to all three. For three equal $h_i=h$, compression to $h^\perp$ on an avoiding generator gives a rank-one sum on its two common foreign sites. Both terms are nonzero or the other would be unit. Along the connected graph this fixes the range and the avoiding normal. For $h_1=h_2=h\ne k=h_3$, compress to $k^\perp$. A common foreign projection outside $\Pi_{k^\perp}h$ would force zero $h$-weight on that edge. The rank-one identity propagates the same direction along the connected graph and forces all avoiding $h$-weights zero, contrary to the frame on the first star. Hence again there is one avoiding normal.

For two centers consider the 35-point common perpendicular, a Klein quadric. The other sites split into its two translates and a foreign 28-set. Each of the 210 avoiding generators contains a Klein line and four sites from the 28-set. The 105 such four-subsets occur twice. With distinct $h_1,h_2$ let $S$ be the sites projecting outside their span. Its membership cannot meet a four-subset in exactly one site, by the rank-two identity and exclusion of a third unit. Every nonempty such support has at least twelve sites, by adjoining a second point whenever a four-subset has a singleton intersection. Each site belongs to fifteen four-subsets, hence at least 45 meet $S$. On each, one translating side must have its whole unit line mass on the associated Klein line: both auxiliary lines cannot contribute positively along with a vector outside their span. In a Klein plane two full lines force a unit at their intersection. There are thirty planes and two on a line, allowing at most fifteen full lines on either side. Since $45>30$, $S$ is empty. All avoiding normals are equal. When the two $h_i$ agree, a generator with normal not perpendicular to their common line must exist. Its frame is supported entirely on its four foreign sites. The nonzero direction multiplicities must be $(1,1,1),(2,2),(2,1,1)$ or $(1,1,1,1)$. Two distinct directions force into the same class all three four-subsets through the pair and both generators of each. On the associated Klein line the mass is zero and on the two Klein planes outside that line both translate masses vanish. Three such lines in a plane, concurrent or triangular, force a third unit by the star sums. Thus at most two occur per plane, or thirty four-subsets in total. Fix the initial four-subset by a transvection fixing the centers, try its fourteen label patterns up to renaming and propagate the distinct-direction condition. The 82,282 nodes give no closed class. This contradicts the required tilted normal.

For one center the tilted generators (normal not perpendicular to $h_1$) can occupy at most sixty of the 240 avoiding generators. Indeed each tilted generator meets the neighbor shell in a zero-mass plane, and three such planes at a fixed star would cover at least thirteen of the fourteen noncenter points, forcing another unit. A tilted class contains no generator through a unit, so the triangle or skew-quadrilateral argument above gives size at least 46. There is therefore just one tilted color. Testing normal projectors on $h_1$ makes its indicator point-additive, so its size is a multiple of thirty and equals sixty, or two per spread. Their points with nonzero projected mass must have tilted degree at least 18, by the local double-cover bound. Enumerating spread-regular classes with the point-star restrictions uses 29,093 nodes and gives 32 classes of size 60. Each is a union of two disjoint stars. Their local degrees above zero on the foreign sites are $6,12,30$ with multiplicities $30,20,2$. Only two sites can contribute to a tilted frame of trace two, although each has mass strictly less than one.

Finally, when two, three or four centers have a common avoiding normal, the avoiding generators cover every other point. Thus deleting the centers represents the rest of $\X$ in fifteen dimensions, contrary to Lemma~\ref{le:restore} and its four-point application. This also applies after padding the ovoid.
\end{proof}

\subsection{The physical planes on a unit-weight line}
Suppose $t_\ell=1$. The projected line frame resolves $I_{W\ominus\C n}$, where $n$ is its common normal: its compression is bounded by the identity and the product of its two eigenvalues is one. Thus $W$ lies in the four-space $K$ spanned by $n$ and the three physical line rays. Write $H=K^\perp$, of dimension twelve. All 36 other sites of $\ell^\perp$ lie in $H$. Choose binary coordinates $(s,r,c,t)\in(\F_2^2)^4$ with
\[
 q(s,r,c,t)=s\cdot t+\mathbf1_{r\ne0}+\mathbf1_{c\ne0}\pmod2,\qquad
 \ell=\{(s,0,0,0):s\ne0\}.
\]
Order the four binary pairs by their integers $0,1,2,3$ (low bit first), and encode a site by $s+4r+16c+64t$ in this chart. The nine cells $(s,a,b,0)$, $a,b\ne0$, have four rays each. In the grid on the nine sites of the split quotient $\ell^\perp/\ell$, each row or column of cells resolves $I_H$. Their projectors commute. Indeed for any two by two subarray the sums $U,V$ on its two diagonals annihilate one another and $U+V=I+P$ for the opposite corner $P$. Hence $U$ has spectrum in $\{0,1,2\}$, which forces the two projections summing to $U$ to commute (on its 1-eigenspace they are complementary). The joint eigenspaces are the six permutation transversals. With the above anisotropic coordinates the cell projector is $P_{ab}=E_a+F'_b$, with three sectors of dimension $a_0$ and three of dimension $4-a_0$.

For $t\ne0$ each exterior slot $p=(r,c)$ has two adjacent sites, the twins, whose sum is the nonzero point $\ell_i$ in $\ker t$ on the line. Identify $\ell_i$ also with its physical unit vector when taking an inner product. The 24 generators meeting the line at just this point select the permutation diagonals of the four by four slot array. Let $F_{t,p}$ be the projector onto the physical twin plane, $D_{t,p}=\Pi_K F_{t,p}|_K$, $T_{t,p}=\Pi_H F_{t,p}|_K$, and $R_{t,p}=\Pi_H F_{t,p}|_H$.

\begin{lemma}[Twin-plane compression]\label{le:twins}
In each family there is a subspace $M_t\subset K$ of dimension $m_t\le\min(a_0,4-a_0)$ on which every $D_{t,p}$ equals $I/4$. On its complement the compressions are projections, whose ranks are the sum of $2-m_t$ indicators of entire rows or columns, counted with multiplicity.
\end{lemma}
\begin{proof}
Fix $t$ and omit it in subscripts. Put $\chi_a(r)=(-1)^{B(a,r)}$ using the polar form of the anisotropic plane. The sum of $T_{rc}$ on a permutation diagonal is zero by the generator identity. Interchanging two columns makes every two by two alternating sum vanish. Fourier expansion therefore gives
\[
 T_{rc}=\sum_{a\ne0}\chi_a(r)X_a+\sum_{b\ne0}\chi_b(c)Y_b .
\]
On a cell put $S_{ab}^t=\sum_s(-1)^{s\cdot t}P_{s,ab}$. The two cell rays seen by each twin give $S_{ab}^tT_{rc}=-\chi_a(r)\chi_b(c)P_{ab}T_{rc}$. Multiplication by this character shifts frequencies. Only $(a,0),(0,b)$ interchange within the displayed list, so $X_a$ maps into $E_aH$, $Y_b$ into $F'_bH$, and $S_{ab}^t$ takes these maps to one another with a minus sign. They all have the same Gram operator $G$. Orthogonality of sectors gives $T_p^*T_p=6G$ and $T_p^*T_q=-2G$ for different rows and columns. Using $F_p^2=F_p$ and $F_pF_q=0$ yields
\[
                 D_p-D_p^2=6G,\qquad D_pD_q=2G .
\]
On $M_t=\im G$ the $D_p$ are invertible. Comparison using a third diagonal slot shows that their restrictions on a diagonal agree. Their sum there is a projection invertible on $M_t$, hence the identity. Thus $D_p=I/4$, $G=I/32$ there, and each sector contains an isometric copy of $M_t$. On the complement the integer ranks have sum $2-m_t$ on each diagonal. Swapping two columns gives row-plus-column additivity. Shifting the smallest row contribution to the column contributions makes all terms nonnegative integers, as claimed.
\end{proof}

\begin{finiteprop}[Possible dimensions of the quarter blocks]\label{pr:blocks}
For a physical unit-weight line, the three dimensions $m_t$, in some order, must be $(1,0,0)$.
\end{finiteprop}
\begin{proof}
Label the three nonzero types $1,2,3$ by the binary pairs. On each cell the commuting signed operators satisfy $(S_{ab}^t)^2=P_{ab}$ and $S_{ab}^1S_{ab}^2=S_{ab}^3$. The following elimination keeps the physical bases of the twin planes.
\[
 \sum_p R_{t,p}=2I_H,\qquad
 \sum_{r,c}\chi_a(r)\chi_b(c)R_{t,rc}=-2 S_{ab}^t. \tag{T1}
\]

For the first identity, sum the $H$-compressions of the 24 singleton generators through $\ell_t$. Each twin slot occurs six times, each cell site four times, and their cell projectors sum to $3I_H$. For the second, the 24 permutation diagonals split into six parallel classes of four. In a class the six cell sites are signed halves of the same three cells. Choose a class containing cell $(a,b)$. On each diagonal $\chi_a(r)\chi_b(c)$ has a constant sign. Multiply its resolution by that sign and sum the four resolutions. Each slot appears once, the constant term cancels, the other two cell halves cancel, and the chosen cell gives $2S_{ab}^t$ on the cell side. Enumeration checks these signed incidences at all 36 sites for every parallel class.

For the third identity, order each twin pair by its integer site labels as $p^+,p^-$. Between any slots in different types the edges form a perfect matching of the two bases. Put $\epsilon^{st}_{pq}=1$ if their two plus sites are adjacent and $-1$ otherwise. Every $16\times16$ matrix $\epsilon^{st}$ has orthogonal rows of squared norm 16. This follows also from the binary character table, and direct enumeration checks all three integer matrix products.

For a fixed physical line vector $\ell_i$, define an array of linear functionals on $H$ by

\[
 B_{t,p}(h)=\langle \ell_i,(P_{p^+}-P_{p^-})h\rangle .
\]

The scalar site function $\langle\ell_i,P_yh\rangle$ sums to zero on every generator. Its difference with the function pulled back by the simultaneous twin exchange does too. The exchange fixes the line and cells and takes generators to generators. Sum this odd function over all generators through $p^+$. A site occurs 30 times at the anchor, and each neighbor occurs six times. The opposite twin contributes $-6B_{t,p}$, the other same-type contributions cancel, and the two other types contribute their signed sums. The whole type $i$ vanishes by orthogonality to $\ell_i$. For the two remaining types $s,t$ this gives

\[
     B_s=-\tfrac14\epsilon^{st}B_t. \tag{T2}
\]

Equation (T2) holds for the entire array of functionals, including their phases. Its matrix is unitary.

\smallskip\noindent\emph{Mixing when the three quarter blocks vanish.}

Suppose $m_1=m_2=m_3=0$. Lemma~\ref{le:twins} gives $F_{t,p}=D_{t,p}\oplus R_{t,p}$ on $K\oplus H$. The rank $k_{t,p}$ of the $K$ summand is the sum of two strip indicators, with repetition allowed. A slot of rank one has plane $\mathbb C k_p\oplus\mathbb C h_p$ with unit $k_p\in K,\ h_p\in H$. Call such a slot \emph{mixed} if its actual twin basis mixes these two lines. Both physical vectors then have both components nonzero. All sites of any other slot lie individually in $K$ or $H$. Let $A_t$ be the mixed slots of type $t$. At most eight slots of a type have $k_{t,p}=1$.

A mixed plane is orthogonal to every nonmixed slot of another type. Indeed each pure $K$ or $H$ vector in that slot is adjacent to a member of the mixed basis. Orthogonality to that member forces orthogonality to the corresponding $k_p$ or $h_p$, hence to the plane. By (T1), every $h_p$ in one type lies in the span of the mixed $h_q$'s of either other type. All three spans therefore coincide, say with $J$. In each family the nonmixed $H$-summands annihilate $J$, and

\[
      \sum_{p\in A_t} h_ph_p^*=2I_J,\qquad |A_t|=2d,\qquad d=\dim J\le4. \tag{T3}
\]

Each $R_{t,p}$ reduces $J$, so (T1) shows that each $S_{ab}^t$ does too. By squaring and Fourier inversion, $J$ reduces every individual cell-ray projector.

The support bound. For the fixed $\ell_i$ in (T2), a mixed slot's row is a nonzero scalar multiple of $\langle\ell_i,k_p\rangle h_p^*$, with the choice of conjugation determined by the inner-product convention. The scalar is nonzero because the two off-diagonal entries of the twin projectors are opposites. All other rows are zero. Write $j=\operatorname{rank}B_s=\operatorname{rank}B_t$ and $b_s,b_t$ for their numbers of nonzero rows. The $h_p$'s occurring in a nonzero row belong to a $j$-space. Taking the trace of (T3) on it gives $b_s,b_t\le2j$. On the other hand, restrict the unitary in (T2) to these input and output coordinates. It is isometric on the $j$-dimensional column space, so its squared Hilbert--Schmidt norm satisfies

\[
       j\ \le\ \frac{b_s b_t}{16}\ \le\ \frac{j^2}{4}. \tag{T4}
\]

Thus positive rank is at least four. The argument uses the constant modulus of the signed matrix and the physical tight-frame identity for the row directions. 

If $d\le3$, (T4) makes every array in (T2) zero. For each mixed slot, $k_p$ is orthogonal to all three line vectors, including its own anchor by incidence. Hence $\mathbb C k_p=\mathbb C n$.

Two mixed twin planes of different types now contain $n$. Their cross Gram matrix in the physical bases is diagonal up to permutation, by the inter-type matching. If the planes are distinct, their intersection is exactly $\mathbb C n$. The compression of one plane projector to the other then has simple eigenvalue 1 on this line. Diagonality forces $n$ to be an actual twin ray, which contradicts mixing. Consequently all mixed planes coincide, and the perfect matching forces the same unordered orthonormal basis in this plane across types. Each type is nonempty if $d>0$, so this includes slots in the same type by comparison with another one. In particular $d=1$.

Rotate that common unordered basis to $h,n$, with $h$ spanning $J$, in the mixed slots only. Between two such slots the same rotation preserves every edge. A vertex in a nonmixed slot of another type is perpendicular to the whole plane. For same-type slots, a line site, or a cell site, adjacency to an exterior slot outside itself is complete or empty. Thus every edge is preserved. Every generator still spans $H$. A generator containing a mixed site gets all its squared $h$-overlap from mixed sites. Its nonmixed exterior rays annihilate $h$, and a cell ray with an $h$ component equals $h$ and cannot be adjacent to a mixed site. The squared overlaps must sum to one, so both original basis directions of the common plane occur. The rotation preserves their span. This produces a physical representation with every site individually in $H$ or $K$. For $d=0$ it already had this property. The next two steps exclude this unmixed representation and then the case $d=4$.

\smallskip\noindent\emph{All three-per-generator sets through a line.}

If every site lies in $H$ or $K$, a generator contains exactly twelve $H$-sites and three $K$-sites. Let $D$ be the $K$-sites. More generally, suppose that $D$ contains the fixed line and has three sites on every generator. The six line generators exclude all 36 cell sites from $D$. The occupancy $n_{rc}\in\{0,1,2\}$ of its twin slots has sum two on each permutation diagonal of each exterior type. Exchanging two columns of a permutation gives zero alternating sum on every rectangle. Thus $n_{rc}=a_r+b_c$ with nonnegative integer contributions after shifting the smallest row contribution to zero. Their total is two, giving 36 unordered pairs of strips per family.

On a slot with occupancy one, specify the member by a sign, using zero at occupancies zero and two. A disjoint generator takes four slots forming a permutation diagonal in each of the three types. The average of its count and that of its twin exchange is three, since each of the three diagonals has occupancy sum two. The count equals three precisely when the signed sum vanishes. The 96 equations, one per exchanged generator pair, have rational rank 16. The calculation generates their matrix and selects independent rows by fraction-free elimination.

In one type there are eight doubled strips, twelve pairs of distinct parallel strips, and sixteen crossed pairs. Including orientations gives $8+12\cdot 2^8+16\cdot 2^6=4,104$ choices. Record the 16 signed sums for each choice. Joining three lists where their sum is zero gives exactly 315,904 distinct sets. Base 32 encodes these sums injectively at zero because each digit in the three-list sum has absolute value at most 12. Breadth-first action by explicit line-preserving binary isometries partitions the list into 26 classes. Enumeration checks adjacency preservation and line preservation for every map. Exhaustion uses only the subgroup exhibited in the code.

The dimension-12 test. Every generator contains twelve vertices of the complement. In a twelve-dimensional realization they would resolve the identity. Theorem~\ref{th:walsh} therefore applies to each retained anchor. Enumeration checks that each anchor has a deleted nonneighbor. The theorem gives 256 full sign words and 56 signed singleton frequencies before deleting forbidden profiles. The code derives their signs from the 28 nonsingular frequencies, forms the character sums, and transports the profiles by orthogonal transvections. For clarity, if $F$ is the character sum of a candidate and $L=\min F$, its squared overlap at a nonneighbor is $(L-F)/(8L)$. Entries at neighbors are zero and the anchor entry is one.

Delete profiles overlapping $D$, then repeatedly apply two necessary conditions. An overlap of one forces identical whole rows at the two sites. A quarter overlap requires a reciprocal quarter. In each of the 25 nonlinear classes all surviving rows are nine unit entries on an ovoid. Such a line class must occur as an entire block in a partition, since identical rays give identical rows. For an uncovered vertex, branch over every eligible ovoid through it contained in the uncovered set. The exact-cover count is zero for all 25 classes. The calculation prints the 26 class sizes, numbers of surviving ovoid rows, and cover counts.

The 26 marked classes on 315,904 sets consist of one elliptic class of 32 sets and 25 others on 315,872 sets. The first has 6,400 ovoid covers per representative and each of the others has zero covers and zero fractional rows.

The representative of the first class is $c=0$, the section perpendicular to the anisotropic plane generated by binary sites 16 and 32. It is $Q^-(5,2)$. Its 6,400 covers yield actual twelve-dimensional representations of its complement. The section itself has complex orthogonal rank six by Lemma~\ref{le:rado}, whereas the $D$-rays must lie in $K$ of dimension four. This completes the split obstruction in all 26 classes.

\smallskip\noindent\emph{The four-dimensional mixing case.}

If $d=4$, (T3) uses eight mixed slots in each type. Only two distinct parallel strips have eight singleton occupancies, so these two strips are exactly $A_t$. All other slots lie wholly in $H\ominus J$. Taking the trace on $J$ in (T1) gives

\[
 -2\operatorname{tr}(S_{ab}^t|_J)=\sum_{(r,c)\in A_t}\chi_a(r)\chi_b(c)=0
 \qquad(a,b,t\ne0).
\]

In a cell the four individual ray indicators of membership in $J$ are zero or one, since $J$ reduces them. All three of their nonconstant binary Fourier coefficients vanish. Thus either all four rays or none belong to $J$. The identity $\sum_{ab}P_{ab}=3I_H$ gives exactly three whole cells in $J$, each equal to $J$ as a subspace. By $P_{ab}=E_a+F_b'$, cells with both indices different are orthogonal. The three equal cells therefore share one index and their common sector has dimension four. Swap the two coordinates and relabel to take $J=E_1 H$. The other two row sectors also have dimension four.

We next exclude row strips in $A_t$. In any occupied row sector $a'$, the component of a slot vector lies in the prescribed sign eigenspace of each $S_{a'b}^t$, with eigenvalues $-\chi_{a'}(r)\chi_b(c)$ as $b$ ranges over the three nonzero labels. This follows by orthogonality to the two cell sites seen by the slot. The allowed triples are joint eigenspaces and span the row sector by (T1). For a unit joint eigenvector, only two slots can contribute to its sum of squared projections. The three signs determine $c$ and $\chi_{a'}(r)$, so the two slots have the same column and rows differing by $a'$. Each contributes exactly one by (T1), hence contains that eigenvector. If $A_t$ comprised two rows with difference $l$, choose another occupied sector $a'\ne 1,l$. Every row pair differing by $a'$ meets the selected rows. A mixed slot would then contain an $H$-line outside $J$, which is impossible. Consequently all $A_t$ comprise two columns.

Let $C_t$ be these two column labels. The 72 sites in $H\ominus J$ consist of the 24 sites of the other six cells and both members of each exterior slot with $c\notin C_t$. Each generator contains eight of them and they must resolve the identity on this eight-space. The same Walsh, reciprocity, and exact-cover test as for the three-per-generator sets gives the following results. All 216 labeled choices are tested directly. All surviving rows are ovoid rows.

Of 216 choices, the 48 with three directions and the 144 with two directions have no cover. The twelve common-direction choices with linear offsets have none. The other twelve common-direction choices have 64 covers apiece.

Here the direction of $\{c_0,c_1\}$ is $l=c_0+c_1$. With a common direction let $\epsilon_t=\chi_l(c)$ on $C_t$, with linear offsets defined by $\epsilon_3=\epsilon_1\epsilon_2$. This equality is forced by the physical cell operators. Let $b,b'$ be the two nonzero labels with $b+b'=l$. For every mixed $h_p$ of type $t$, its two cell eigenvalues in cells $(1,b),(1,b')$ have product $\chi_l(c)=\epsilon_t$. By (T3) these vectors span $J$, so $S_{1b}^t=\epsilon_t S_{1b'}^t$ on $J$. Multiplying the equalities for types 1 and 2, using $S^1 S^2=S^3$ within each cell, gives the required identity. It eliminates exactly the row of the table admitting covers. This finishes the proof of the zero-block exclusion.

\smallskip\noindent\emph{Two positive types at sector dimensions one and three.}

Swap coordinates so each $E_a$ is a line with unit vector $e_a$ and each $F_b'$ has dimension three. Suppose types 1 and 2 have $m=1$. The sector isometries obey $S_{ab}^i X_a^i=-Y_b^i$. Choosing a unit input in each $M_i$ gives unit vectors $u_b,v_b\in F_b'H$ and phases $\alpha_a,\beta_a$, independent of $b$, such that
\[
           S_{ab}^1 e_a=\alpha_a u_b,\qquad S_{ab}^2 e_a=\beta_a v_b .
\]
Write $\rho_a=\beta_a/\alpha_a$. The third involution preserves $L_b=\langle u_b,v_b\rangle$ with $S_{ab}^3u_b=\rho_a v_b,\ S_{ab}^3v_b=\overline{\rho_a}u_b$. For any physical type-3 slot, its component in $L_b$ is a simultaneous eigenvector of these three restrictions whenever nonzero. Its eigenvalues are $-\chi_a(r)\chi_b(c)$, by the half-cell condition. The components span $L_b$ by (T1), so the restrictions commute. Applying their commutation to $u_b$ yields $\rho_a/\rho_1=\epsilon_a\in\{1,-1\}$. It follows that $S_{ab}^3|_{L_b}=\epsilon_a S_{1b}^3|_{L_b}$.

If $\dim L_b=1$, the same relation holds on all of $F_b'H$. Indeed $S_{ab}^3$ acts by the same sign on $e_a$ and $L_b$, since it commutes with the exchange $S_{ab}^1$. Balance on the four-dimensional cell forces the opposite sign on the remaining two-space. Thus, for each $b$, a subspace of $F_b'H$ of dimension at least two obeys the common sign ratios. A slot seeing any of these subspaces must satisfy $\chi_a(r)\chi_1(r)=\epsilon_a$ for $a=2,3$. These independent characters allow at most one row, common to all $b$. Its four rank-two planes have total trace capacity eight, whereas (T1) requires at least $2\cdot6=12$ on the sum of the three subspaces. This excludes every pair of positive types at $a_0=1,3$.

\smallskip\noindent\emph{Two full quarter blocks cannot coexist.}

Suppose two types, denoted 1 and 2, both have $m=2$. Each sector then has dimension two. Use the scaled sector maps $U_{a,i}:M_i\to E_aH$ and $V_{b,i}:M_i\to F_b'H$, which are unitary and satisfy $S_{ab}^i U_{a,i}=-V_{b,i}$. At slot $p=(r,c)$ the map $2F_{i,p}|_{M_i}$ is an isometry onto the entire physical twin plane. Its $K$ component is the natural inclusion times $1/2$, and its six sector components are $\chi_a(r)U_{a,i}/\sqrt8$ and $\chi_b(c)V_{b,i}/\sqrt8$.

Put $A_a=U_{a,1}^*U_{a,2}$, $B_b=V_{b,1}^*V_{b,2}$, and $C=2\Pi_{M_1}|_{M_2}$. For two slots $p,q$, write $p+q=(r,c)$. In these coordinates eight times their cross Gram equals

\[
        G(r,c)=C+\sum_a\chi_a(r) A_a+\sum_b\chi_b(c)B_b .
\]

In the two sectors of cell $(a,b)$, $S_{ab}^1 S_{ab}^2$ has blocks $B_bA_a^*$ and $A_a B_b^*$ in the type-1 coordinates. The product is the third balanced Hermitian involution. Its blocks are adjoints, hence each is a traceless Hermitian unitary. In the mixed Fourier coefficient $(a,b)$ of $GG^*$ the only terms are $A_aB_b^*+B_bA_a^*=2A_aB_b^*$. This coefficient is nonzero and traceless. Some $G(z)G(z)^*$ therefore has distinct eigenvalues, as does $G(z)^*G(z)$.

For this fixed $z$, pair each type-1 slot $p$ with the type-2 slot $q=p+z$. The physical matching makes their cross Gram diagonal up to permutation, so the two physical bases are eigenbases of those two products. As $p$ varies, all physical bases in each type are one fixed pair of axes in its $M_i$, up to exchange and phases. In these fixed bases each nonzero $G(z)$ is supported on exactly one of the two position parities, diagonal or antidiagonal. Denote that parity by $d(z)$.

Let $Q_0(r,c)=\mathbf1_{r\ne0}+\mathbf1_{c\ne0}\pmod 2$. For the two ordered plus sites, the binary polar pairing is a function of $p$, plus a function of $q$, plus the polar form of $Q_0$ at $p,q$. Exchanging a twin toggles the pairing. Absorbing the physical basis exchanges and the constant into two binary functions $f,g$ gives

\[
        d(z)+Q_0(z)=f(p)+g(p+z) \quad\text{for all }p,\ G(z)\ne0.
\]

Fix $z_0$ in the support. The derivative of $g$ in every direction $z+z_0$ from this support is constant. The directions with constant derivative form a subspace, and the derivative is linear there, so it extends to a linear functional on the whole four-space. Thus $d+Q_0$ agrees with an affine function on the support. Nondegeneracy of the polar form permits a translation of $z$ and, if necessary, an exchange of one basis so that $G(r,c)$ is diagonal at $Q_0=0$ and antidiagonal at $Q_0=1$. A zero matrix satisfies either condition. Translation only changes signs of the Fourier coefficients, preserving the unitary and traceless-Hermitian product conditions.

Compare two nonzero rows $r,r'$. Comparing at a nonzero column shows equality of the off-diagonal parts of their row contributions. Comparing at column zero shows equality of their diagonal parts. Thus the row contribution is constant on nonzero $r$, and likewise for the column contribution on nonzero $c$. Fourier inversion gives $A_a=A$ for all $a$, $B_b=B$ for all $b$. Vanishing of the diagonal parts of $C+3A-B,\ C-A+3B$ gives $\diag A=\diag B$. Vanishing of the off-diagonal parts of $C+3A+3B,\ C-A-B$ gives opposite off-diagonal parts. Hence $B=ZAZ$ with $Z=\diag(1,-1)$. Now $AB^*=(AZA^*)Z$ is Hermitian, so $AZA^*$ commutes with $Z$. In dimension two this traceless Hermitian involution must equal $Z$ or $-Z$. That makes $AB^*=\pm I$, contradicting its zero trace.

\smallskip\noindent\emph{A full quarter block cannot coexist with a one-dimensional block.}

Suppose $m_3=2,\ m_1=1$. In each cell identify the two two-dimensional sectors using the type-3 isometries, so $S^3$ is the negative exchange. Since $S^1$ commutes with it, $S^1$ has diagonal blocks $A,A$ and off-diagonal blocks $B,B$, with $A,B$ Hermitian. Balance gives $\operatorname{tr}A=0$. The type-1 exchange line lies in $\ker A$. A traceless Hermitian $2\times2$ matrix with a kernel is zero. Thus $S^1$ exchanges the two entire sectors in every cell.

In each sector take the orthogonal complement of the type-1 exchange line. These six spare lines form a six-space $Y$. Each $S_{ab}^1$ also exchanges the corresponding two spare lines, with a phase $\gamma_{ab}$ from row to column. The twelve slots outside the type-1 integer strip each contain a pure $H$-line, orthogonal to the physical image of $M_1$ in their plane. We show that these lines lie in $Y$.

In the six original exchange lines, choose the phases furnished by the sector isometries, so $S_{ab}^1 e_a=-f_b$. For a slot $(r,c)$, the half-cell condition fixes its coefficients on these lines up to one scalar, proportional to
$\big((\chi_a(r))_a,(\chi_b(c))_b\big)$. This is exactly the $H$ component of the physical image of $M_1$. Orthogonality to that image therefore places the pure $H$-line entirely in $Y$.

In the spare lines, write $x_a,y_b$ for the coordinates of a nonzero allowed vector. They satisfy
$\gamma_{ab}x_a=-\chi_a(r)\chi_b(c)y_b$ for all nine $a,b$. Multiplying $x_a$ by $\chi_a(r)$ and $y_b$ by $\chi_b(c)$ makes this system independent of the slot. Its nonzero solution, which exists at a pure $H$-line, is unique up to scale because one coordinate determines the other five. All six have equal nonzero modulus. Thus all twelve spare lines have unit vectors obtained from one fixed vector by these row and column signs. At two slots with both coordinates different their mutual inner product has absolute value $2/6$, since each triple of nontrivial characters sums to $-1$ at a nonzero difference. Such slots occur outside any one strip and their physical planes must be orthogonal. This contradiction proves that a family with $m_t=2$ would have both other $m$'s zero.

\smallskip\noindent\emph{A sole full quarter block is impossible.}

It remains to consider $(m_3,m_1,m_2)=(2,0,0)$. Use the type-3 coordinates in each cell again. There $S^1$ has blocks $\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right)$, while $S^2=S^3S^1$ has the two blocks exchanged up to the overall minus sign. Both $A$ and $B$ are traceless Hermitian $2\times2$ matrices, because both involutions are balanced. Moreover $A^2+B^2=I$. Each of $A,B$ is either zero or invertible.

For $s=1,2$, form a bipartite graph on the three row sectors and three column sectors. Join $a$ to $b$ when the off-diagonal block of $S_{ab}^s$ is invertible. Every cell is an edge of at least one of the two graphs. Fix type $s$ for the next two arguments, and write $H_p=\operatorname{im} F_{s,p}\cap H$. Its dimension is $2-k_{s,p}$, and $R_{s,p}$ projects onto it. Along each edge, the prescribed half-cell eigenvalue equations for $h\in H_p$ determine either sector coordinate of $h$ from the other. In particular one coordinate is zero if and only if the other is zero.

A connected graph is impossible. For slots $p,q$ in different rows and columns choose $h\in H_p,h'\in H_q$. Put $e_a=\langle E_a h,E_a h'\rangle$ and $f_b=\langle F'_b h,F'_b h'\rangle$. If the two half-cell signs differ at $(a,b)$, then $e_a+f_b=0$. Moreover $\sum e_a+\sum f_b=0$, since the entire two planes are orthogonal. Write $\Delta r,\Delta c$ for the two nonzero coordinate differences. The three row characters at $\Delta r$ take the signs $+,-,-$, with the plus at $a=\Delta r$, and the column characters have the corresponding signs. The four differing-sign equations and the total-sum equation therefore give $e_a=X,\ f_b=-X$ for all $a,b$, for one complex scalar $X$.

Every two-strip rank pattern has three slots $p,q,w$ in distinct rows and columns with $\dim H_p=\dim H_q=2,\ \dim H_w\ge1$. This follows by choosing outside the doubled strip, on the $3\times3$ rectangle outside crossed strips, or in both unoccupied and one occupied row for two parallel rows. Enumeration checks all 36 patterns. In a connected sector graph each coordinate map on $H_p,H_q$ is injective, hence an isomorphism onto its two-dimensional sector. Fix any row and column sector. Let $T_p,T_q$ take the row coordinate to the column coordinate in those two slots. The identity $e_a=-f_b$ gives $T_p^*T_q=-I$. For any $h_w\in H_w$ with row and column coordinates $u,v$, the other two slot pairs give
\[
     T_p^*v=T_q^*v=-u .
\]
Thus $v=T_p u$ and $T_p^*T_p u=-u$, so $u=0$. Connectedness gives $h_w=0$, a contradiction.

Component size and equality. Take a component with an edge in a disconnected sector graph. It includes both kinds of sectors and has at least one cell joining it to an opposite sector outside. At that boundary cell the off-diagonal block is zero. Its diagonal restriction is a traceless Hermitian involution on a two-space, so the prescribed eigenspace has dimension one. Along the edges of the component one coordinate determines all others. Consequently the orthogonal projection of $H_p$ onto the component has rank at most one for every slot. Its contribution $\operatorname{tr}(\Pi_{\rm comp}R_{s,p})$ is at most one. For a component with $v$ vertices, (T1) gives total trace $4v$ on its $2v$-space. There are sixteen slots. It follows that $v\le4$, and if $v=4$, every slot has a nonzero component there.

There are just 18 ordered pairs of bipartite graphs covering all nine cells with every component of size at most four. Enumerate the two nine-bit edge masks. Nine pairs have component sizes $(2,4)$ and $(3,3)$, and nine have these sizes reversed. Their edge sets are disjoint and the size-four component is a $K_{2,2}$. Equivalently, two disconnected covering graphs without isolated vertices must contain the two complementary pairs of rectangles. An isolated row in one graph would force a component containing all three columns in the other, leaving only one row available in that component and forcing two isolated rows there. The size bound then fails in the first graph. The same holds for columns.

Use the type with the $K_{2,2}$ component. Call its two row and two column indices $I,J_0$, with missing indices $a_0,b_0$. Every slot has a nonzero coordinate at every sector of this component. For an internal edge $(a,b)$ the other graph has no edge there. The type-3 block relation therefore makes the chosen involution an entire sector exchange in this cell, with a fixed unitary map from $E_a$ to $F_b'$. In the boundary cell $(a,b_0)$, the row coordinate must lie on the eigenline prescribed by $-\chi_a(r)\chi_{b_0}(c)$. In the boundary cell $(a_0,b)$, the column coordinate must lie on the eigenline prescribed by $-\chi_{a_0}(r)\chi_b(c)$. The two characters are independent since $a\ne a_0,\ b\ne b_0$. Among the sixteen slots the same first sign therefore occurs with both second signs. The fixed internal unitary would take one row eigenline onto both orthogonal column eigenlines. This excludes the last profile containing a full block.

\smallskip\noindent\emph{Two one-dimensional blocks at sector dimension two.}

First fix a single type $t$ with $m_t=1,\ a_0=2$. In each sector take its exchange line and the perpendicular \emph{spare line}. Together the six spare lines form $Y$ of dimension six. Every half-cell involution preserves the two exchange lines together and the two spare lines together. On the spare pair it is a traceless Hermitian involution. The twelve slots outside the integer strip each have a pure $H$-line entirely in $Y$. As proved above, its projection onto the six exchange lines would be parallel to the quarter vector's $H$ component and must vanish by orthogonality. The four slots on the integer strip have zero projection onto $Y$. Thus the twelve unit spare vectors resolve $2I_Y$.

We claim that the spare two-by-two involution in every cell is diagonal in its row and column lines. Join a row spare line to a column spare line when the corresponding off-diagonal entry is nonzero. In any component with an edge, the prescribed slot eigenvalue determines one coordinate from the other, and a nonzero component has all coordinates nonzero. If the component is proper, let $I,J_0$ be its nonempty row and column label sets. Each boundary cell, with exactly one endpoint in the component, is diagonal and imposes a specified sign on $\chi_a(r)\chi_b(c)$. At most two slots realize all these boundary signs. To check the bound, the calculation takes all nonempty $I,J_0\subseteq\{1,2,3\}$ except the full pair and counts the fibers of the character map on the sixteen slots. Each slot can contribute at most one to the trace on this component. Tightness requires $2(|I|+|J_0|)\ge4$, a contradiction.

If the graph is connected, choose three pairwise nonattacking slots outside the integer strip. In each, all six components of its spare vector are nonzero. For any one row line and one column line, let $T_p$ be the nonzero scalar taking its row coordinate to its column coordinate. The identity $e_a=-f_b$ proved in the sole-full-block argument applies to any orthogonal pair of pure $H$ vectors in nonattacking slots, since its proof uses only the four opposite half-cell signs and orthogonality. It gives $\overline{T_p}T_q=-1$ for each pair in this triple, which would force $|T_q|^2=-1$. This proves the claim. In particular $\operatorname{tr}(E_a S_{ab}^t)=\pm1$, arising from the spare row line.

Now suppose types 1 and 2 both have $m=1$. In a fixed cell, let $\theta_s\in[0,1]$ be the squared norm of the row-sector projection of its four site vectors. Their sum is two. The two character sums for types 1 and 2 are the two traces just computed. Translating the binary site labels within this calculation makes both sums $+1$. If the third sum is $v$, Fourier inversion gives $(4+v)/4$ and $v/4$ at the $++$ and $--$ sites. The bounds on $\theta_s$ force $v=0$. Thus one cell ray lies wholly in the row sector and another wholly in the column sector. A pure row eigenvector of either type must be on its spare row line, and the same holds for the column line. The two types consequently use identical spare lines in each sector and identical exchange lines perpendicular to them.

On the shared exchange pair, both types have a row-to-column coefficient that factors in fixed unit coordinates as a phase depending on $a$ times a phase depending on $b$. Their product $S_{ab}^3$ is therefore scalar on this pair with sign $\alpha_a\beta_b$. Indeed the two diagonal entries of the product are conjugate phases, and Hermiticity makes them the same real sign. A rank-one matrix of signs factors with $\alpha_a,\beta_b\in\{1,-1\}$. On the spare pair the third involution has the opposite sign by balance. Any type-3 slot with a component on either line in row sector $a$ must then have $(\chi_b(c))_b$ proportional to $(\beta_b)_b$. This determines at most one column regardless of $a$ or which line occurs. Likewise a component in any column sector fixes at most one row. All contributions to $H$ would thus come from at most seven physical planes of rank two. This gives at most fourteen, contradicting total trace $2\dim H=24$ in (T1). Together with the one-versus-three sector argument and the full-block exclusions, this proves the quarter-block restriction.

\end{proof}

\begin{theorem}[Exclusion of a unit-weight line at normal rank three]\label{th:exchange}
No such physical line exists. In particular $r\ge4$ on either graph. Sections~\ref{sec:rankseven}--\ref{sec:rankfour} supply the exact determination $r=4$.
\end{theorem}
\begin{proof}
Use Proposition~\ref{pr:blocks} with $m_1=1$. For a unit $k\in M_1$ put $e_a=\sqrt{32}X_ak$, $f_b=\sqrt{32}Y_bk$. These six orthonormal vectors span $X\subset H$. On each of the four integer-strip slots of type one the twin plane has orthonormal basis $q_p=k/2+x_p,\ u_p$, where $u_p\in K\ominus\C k$ and
\[
 x_p=8^{-1/2}\Big(\sum_a\chi_a(r)e_a+\sum_b\chi_b(c)f_b\Big),\qquad \|x_p\|^2=3/4 .
\]
The remaining sector directions contribute no off-diagonal row-to-column block in $S_{ab}^1$. For $a_0=1,3$ one of the two remaining sectors is zero. At $a_0=2$ this is the diagonal spare-line result in the preceding proof (24 permissible signs per strip). Hence $E_aS_{ab}^1F'_b=-e_af_b^*$ and its adjoint likewise equals $-f_be_a^*$. Products give all 36 matrix units on $X$, extended by zero on $X^\perp$.

The two zero-block families split as $F_{t,p}=D_{t,p}\oplus R_{t,p}$. The mixed slots of these two types have the same $H$-span $J$ by the inter-type matching argument in Proposition~\ref{pr:blocks}. Their projectors sum to $2I_J$ and each type has at most eight mixed slots, so $\dim J\le4$. Both families' $R_{t,p}$ reduce $J$. Their signed sums give the $S_{ab}^2,S_{ab}^3$, hence also their products $S_{ab}^1$, squares $P_{ab}$ and intersections $E_a,F'_b$. The 36 matrix units now reduce $J$. Since $\dim X=6$, $J\perp X$. At every site of types two and three one therefore has $\Pi_XP_y|_K=0$, including mixed sites.

The binary isometry $(s,r,c,t)\mapsto(s+J_0t,r,c,t)$, with $J_0$ interchanging the two bits, fixes the cells and swaps every twin pair. Subtract the generator resolution for its image from that for each of the 192 generators disjoint from $\ell$, taking the $X,K$ block. Only the type-one signed columns remain. Their $192$ by $16$ incidence matrix has Gram $48I_{16}$, by enumerating the totally singular four-spaces in this chart. Thus $\Pi_X\Delta_p|_K=0$ for every slot, where $\Delta_p=P_{p^+}-P_{p^-}$. In the above basis of an integer-strip slot this difference has matrix $\left(\begin{smallmatrix}d&z\\\bar z&-d\end{smallmatrix}\right)$ with $d^2+|z|^2=1$. Its cross block has squared Hilbert--Schmidt norm
\[
         \tfrac34(d^2/4+|z|^2)=\tfrac3{16}+\tfrac9{16}|z|^2>0 .
\]
This contradiction and Proposition~\ref{pr:unit} exclude rank three. Lemma~\ref{le:spread} gives the claimed range.
\end{proof}

\subsection{Local ranks and restoration of an eighth hole}
Counting the fifteen generators of one half-star gives
\[
 \sum_{y\sim x}v_yv_y^*=5I_W-5v_xv_x^*-B_x/3 .
\]
Thus $\sum_{y\sim x}p_y=5(r-1)-5p_x$ and testing $v_x$ gives $\sum_{y\sim x}|v_x^*v_y|^2=5p_x(1-p_x)$. Also $p_x>0$ implies $k_x<r$. Summing the neighbor identity of Lemma~\ref{le:spread} twice gives $\sum_{x\in C}B_x=36Q_C+21A$.

More generally, suppose $0\le p_x\le1$ with an integer sum $\mu\ge1$ on every generator. Put $S=\{x:p_x>0\}$, $d_x=1-p_x$ on $S$, and $D=|S|-9\mu=\sum_{S}d_x$. At a fractional point $x$, each generator through it has at least $\mu$ other supported sites. Hence $a_x=|N(x)\cap S|\ge5\mu$ and $D\ge d_x+\sum_{y\in N(x)\cap S}d_y=a_x-5\mu+5-4d_x\ge5-4d_x$. No generator has exactly one fractional site, by integrality. Each such site therefore has at least five fractional neighbors. If $D=1$ or 2 these six deficits already exceed $D$. If $D=3$, equality requires six pairwise adjacent sites all of deficit $1/2$. They lie in one generator, and another generator meeting it just at one of the six violates integrality. Thus either $p$ is integral or $|S|\ge9\mu+4$. At $\mu=2$ integral support eighteen is impossible for a physical rank-three projected frame by Proposition~\ref{pr:residual}. The mean of two two-per-generator indicators with intersection thirteen gives a scalar example with support 23. Permitting projected frames alone likewise gives a 27-site example with masses $2/3$ and eighteen unit-weight lines. These examples explain the use of physical twin bases in the preceding proof.

At $r=4$ no line can have mass three. Equality would put its three orthogonal rays in $W$ and all six incident normals on the remaining axis of $W$. This gives the same local spaces $K=W$, $\dim H=12$, with $H$ contained in every generator span. These are precisely the hypotheses used for the diagonal sums, signed incidence and sector arguments in Lemma~\ref{le:twins}, Proposition~\ref{pr:blocks} and Theorem~\ref{th:exchange}. Their contradiction applies here as well. At least ten geometric points have $k_x=4$. Indeed each generator $C$ has three neighbors with normals independent modulo $w_C$ by Lemma~\ref{le:spread}. Their intersections with $C$ are three binary hyperplanes with a common nonzero point. Counting gives at least nine such sites. At equality the nine sites form an ovoid. Whenever $Q_D\ne Q_C$ on a neighbor edge, extend $w_D$ to a triple independent modulo $w_C$. The unique distinguished point of $C$ lies in $D$, so the two generators have the same distinguished point. The graph of neighbor edges between different ovoid stars is connected on all 270 generators by explicit incidence, forcing all normals equal.

At $k_x=5$ equality in Lemma~\ref{le:spread} gives two unit tight frames with bound three by applying $\sqrt3 B_x^{-1/2}$ on its range to each half-star. The whitened vector $d_j$ of a plane is perpendicular to every whitened point outside it, by the plane-sum identity. For the three planes $j_1,j_2,j_3$ on a line, subtracting their sums gives
\[
 \sum_{i\in H_{j_1}\setminus H_{j_2}}c_ic_i^*
   =I+d_{j_1}d_{j_1}^*-d_{j_2}d_{j_2}^*-d_{j_3}d_{j_3}^* .
\]
The left side annihilates $d_{j_2}$. Thus three normals on a dual line are all parallel or mutually orthogonal. Tightness implies five orthogonal triples, indexed by a spread of five lines. Undoing the whitening preserves the repeated rays. In particular at $x$ there are five distinct normals, each occurring three times on either side.

Let $E=\{x:k_x\le4\}$. Every generator meets $E$: otherwise its equal-normal lines would form a spread, as each of its fifteen points belongs to exactly one such line through it (the line in the residue assigned to that generator). Every hyperplane contains a spread line, so every neighboring normal equals its own, contradicting $\im A=W$. Thus $|E|\ge9$. If $C$ contains a unique $z\in E$, take $D\sim C$ with different normal. No equal-normal line in $C$ lies in $H=C\cap D$. If $z\in H$, the six other points of $H$ require distinct lines using twelve incidences among eight exterior points, all of rank five and each on a unique line, a contradiction. If $z\notin H$, seven lines from $H$ must all pass through $z$: a line not through $z$ uses two of the seven ordinary exterior sites and a line through $z$ still uses one. They cover every direction from $z$ in $C$. All generators on any of these lines have the same normal as $C$. In the point residue these lines account for all generators meeting $C$ in a line through $z$ or in a plane. The remaining generators through $z$ are forced to this normal by equality of the two half-star sums. Hence $k_z=1$. At $|E|=9$ the centers form an ovoid and the equal-normal graph consists of nine disjoint complete graphs on thirty generators, denoted $9K_{30}$. The five incident normals at each four-set are distinct by the equality case above. Thus all nine star normals are distinct. Rank five is impossible since a positive projection at a regular four-set requires $k_x<r$, while the nine centers cannot carry the total mass $9(r-1)$ by themselves.

\begin{finiteprop}[Extremal stars at rank six]\label{pr:extreme}
The exceptional set cannot have size nine when $r=6$.
\end{finiteprop}
\begin{proof}
Use the exceptional ovoid as coordinate ovoid. Define $Tu=(w_i^*u)_{i=0}^8$ and choose $H_0$ of size three by nine with $\ker H_0=\im T$. At a four-set $S$, the five normals indexed outside $S$ span dimension five. Thus $(H_0)_S$ has rank three: its nullspace is the image under $T$ of the one-dimensional space in $W$ perpendicular to these five normals.

The triple-to-four-set inclusion matrix has column rank 56 on eight labels and 84 on nine. The differences of the fourteen four-set sums on generators at the nine ovoid points have rank 42. Every triple indicator has constant such sum for a fixed center. Hence the full kernel of the differences is their span. Apply this entrywise to $TP_S$, whose sums are constant at each center, to get $TP_S=\sum_{J\subset S,\ |J|=3}Z_J$. Uniqueness on eight labels makes row $i$ of $Z_J$ zero outside $J$, and uniqueness on nine gives $H_0Z_J=0$. A zero column at $a$ would make every triple avoiding $a$ independent, forcing all terms in a generator through $a$ to vanish although $\rk T(I-Q_a-P_a)\ge4$.

For a minimally dependent triple $J$ each of its six extensions has $TP_S=Z_J$, since the other triples in the extension are independent. If this is nonzero all six physical vectors share one ray. Every outside four-set sees an extension (choose the added letter to make the intersection even). Distinct such active triples therefore give orthogonal rays, and the rays for triples containing $i$ lie in $\Span(w_i,u_i)$ by the generator identity through $i$. There are at most two per label. For a proportional column pair $\{a,b\}$ the seven other labels support at most four active minimal triples. The 21 four-sets through $\{a,b\}$ project into one line, and their mass is at most seven by averaging Bessel's inequality on three disjoint pairs of the seven other labels. Even with the nine centers this gives at most $24+7+9=40<45$.

With all columns simple, equality in the mass bound $45\le6\cdot6+9$ forces six active triples with every label in two. Their incidences are the six vertex stars of a simple cubic graph on six vertices, either the prism or $K_{3,3}$. Its 90 four-sets avoiding stars must lie in dimension ten. Average the linear squared-overlap clique-sum equations over the cubic graph's permutation group. For the prism the 181-variable system forces a negative entry $-1/2$. For $K_{3,3}$ the 36-variable system gives nineteen zero orbits and a positive orbit of mean $1/4$. Relabel at a positive pair of masks $(27,29)$. The vector clique sums at these anchors give $P_{29}u_{27}=P_{198}u_{27}=P_{368}u_{27}\ne0$ and $P_{27}u_{29}=P_{360}u_{29}=P_{390}u_{29}\ne0$. Merge the corresponding equal projectors. The sums at 30 require $P_{78}u_{30}=u_{30}/2$, impossible for a projection. Thus both cubic residuals require at least eleven dimensions.
\end{proof}

\begin{theorem}[Full-span neighbors after restoration]\label{th:eight}
An eight-hole graph has complex rank fifteen exactly when a representation of $V_{126}$ in $\C^{15}$ has $k_z=1$ at a deleted ovoid point $z$. There is at most one such point. Write $W_b$ for the span of normals of generators avoiding $z$ and $\rho=\dim W_b$. At $r=4$ there are at least six retained neighbors of $z$ with $k_x=4$. If $\rho=3$, their number is at least $40-2t\ge36$, where $t$ counts unordered pairs $\{x,x+z\}$ of neighbors that are unit sites. The upper bound $t\le2$ is proved in Section~\ref{sec:twins}. Without such pairs the lower bound is forty.
\end{theorem}
\begin{proof}
In dimension fifteen the intact generators of the eight-hole graph are bases. Removing $z$ gives a common normal $n_z$ on its star. Conversely this ray restores $z$. Restoring two ovoid points would contradict Theorem~\ref{th:seven}. Before restoration $W=W_b+\C n_z$. Each spread has one member through $z$, so the eight other normals sum as projectors to $A-n_zn_z^*$. Averaging over spreads shows this operator has range $W_b$. Thus $3\le\rho\le r$ and $r\in\{\rho,\rho+1\}$.

Now assume $r=4$ and let $J=W\ominus\C n_z$. The fourteen retained sites on a generator $C$ through $z$ resolve $I_J$ after projection. Among the fifteen neighbors of $C$, seven contain $z$, and the other eight have projected normals spanning $J$, by $\sum_{D\sim C}Q_D=6Q_C+A$. Three independent projected normals give at least one full-span point of $C$ other than $z$, by intersection of three binary hyperplanes avoiding $z$. Each neighbor of $z$ occurs in six such $C$, giving at least five distinct sites. At equality the five residue lines form a spread in $\PG(3,2)$. There are $56\cdot2^5$ lifts in two orbits of size 896. At such a lift every broken neighbor with normal different from $n_z$ meets its intact neighbor at its distinguished site (extend the projected normal to a basis of $J$). This confines these normals to 120 candidate generators.

Write $L_{CD}=\mathbf1_{C\sim D}-6\mathbf1_{C=D}$ on the 120 columns and put $U_D=\Pi_JQ_D|_W$. The equation is $(LU)_C=\Pi_JA|_W$ with $L\mathbf1=4\mathbf1$. In the odd orbit $L$ has rank 120 (minor 76 modulo 101), forcing rank three for $U_D$, impossible. In the even orbit the rank is 117 (minor 96 modulo 101), and differences of four disjoint point-star indicators span the kernel. In the nine-label chart the centers may be taken to be
\[
 \{0,2,3,4\},\quad\{0,1,5,6\},\quad\{0,1,5,7\},\quad\{0,1,5,8\}
\]
with masks $29,99,163,291$. Each $U_D$ is constant on one star. A nonzero compression determines its original rank-one projector (its range and its adjoint determine the ray), and zero compression forces normal $n_z$. In the full padded graph every site outside the four centers is orthogonal to $n_z$ by coverage of the other generators. Each foreign center can be rotated in its ray-normal plane so its physical ray too lies in $n_z^\perp$. This would represent $\X$ in fifteen dimensions. Thus there are at least six sites.

If $\rho=3$, projection $W_b\to J$ is an isomorphism. The eight nonzero projected normals $\nu_h$ correspond to the forms $h$ on $C$ satisfying $h(z)=1$, an affine three-space. Each of the fourteen sites indexes a plane $H_x=\{h:h(x)=0\}$, complementary to $H_{x+z}$. The vector $v_x$ is perpendicular to the four normals on $H_x$. Choose three independent $v_{x_i}$ in the Parseval frame and use their inner products as coordinates on the normals. The associated three planes have empty intersection. If none are complementary, each pair meets twice outside the third plane, forcing at least two occurrences of each axis. If two are complementary, their intersections with the third force two occurrences of each of the first two axes. Give the third coordinate priority, so it too occurs because the normals span $J$. Color each index by its first nonzero coordinate in this order. A three-color plane contains three independent normals by triangularity. Each color misses its own plane.

Enumerating the $3^8$ words on $\F_2^3$, keeping the surjections for which each color misses a plane, gives
\[
\begin{array}{c|ccc}
\text{number of three-color planes}&6&8&9\\
\text{sorted class sizes}&(1,3,4)&(2,2,4)&(2,3,3)\\
\text{labelled words}&336&252&1680 .
\end{array}
\]
In the six-plane case the singleton is the prioritized third coordinate. Seven normals repeat two rays three and four times in the complementary halves. Any three distinct affine points determine a plane, and exactly one plane avoids all three. For either repeated ray only the frame vector indexed by that complement can have nonzero component along it. Testing $I_J$ forces that vector to have norm one. The two exceptional planes are complementary, so their two sites are twins $x,x+z$. Total mass three permits at most one unit pair in $C$. Each pair belongs to six generators through $z$, so $6t\le30$. Use $t\le2$ from Section~\ref{sec:twins}, whose proof requires only the rank convention and lower bound above. Counting full-span incidences on the thirty generators gives
\[
 6\,|\{x\sim z:k_x=4\}|\ \ge\ 8(30-6t)+6(6t)=6(40-2t).
\]
\end{proof}

A further consequence concerns multiplicities of physical rays on the full graph. Six foreign points have nonsingular binary Gram and complete uniquely to an ovoid (enumerate extensions in their two-dimensional perpendicular). Every exterior point sees five of its members. If at least five members share a ray, every exterior point is perpendicular to it. Project the ovoid sites not on that ray onto its perpendicular and normalize, retaining all exterior vectors. Orthogonality to the exterior is preserved since the removed component was on the common ray. If exactly six or seven sites carried that ray this would represent the six- or seven-hole graph in dimension fifteen. Hence these two multiplicities cannot occur.

\section{Fano planes and squared overlaps}\label{sec:fano}

\begin{theorem}[Forced zeros and unequal overlaps]\label{th:fano}
In the two representations of Theorem~\ref{th:normals} there are at least $6\,480$ and $4\,320$, respectively, nonincident pairs $(y,C)$ with $u_y^*w_C=0$ and $y$ retained. Some squared overlap on a nonedge is at least $1/8$, and the nonedge overlaps cannot all be equal.
\end{theorem}
\begin{proof}
Work first in the full or padded 16-space. Fix a generator $D$. Project the fifteen normals of its opposite-family neighbors $C_H$, indexed by hyperplanes $H\subset D$, to $w_D^\perp$. Write $b_H=(I-Q_D)w_{C_H}$. At a singular line the two half-family sums of the three deficiencies agree, by the point-incidence multiplicities. On the side containing $D$ one summand vanishes upon compression, so the three $b_H$ on any dual line have rank at most two.

On the dual Fano plane of hyperplanes through a point $x\in D$, suppose that no $b_H$ is zero and that no two are parallel. If three span three dimensions, choose their noncollinear binary labels as a Fano basis. Rescale their vectors so the all-three label is $(1,1,1)$ (a zero coordinate would identify two represented lines and then two points). The three pair-sum labels must then be proportional to $(1,1,0),(1,0,1),(0,1,1)$ by intersection of the prescribed spans. They are a Fano line although their determinant is $-2$. In dimension two, every $y\in D$ other than $x$ belongs to three of the seven hyperplanes, hence $u_y$ annihilates their two-space. The same holds for $x$, which lies on all seven. Since the rays on $D$ span $w_D^\perp$, the two-space would vanish. Both alternatives give a contradiction.

Give a zero $b_H$ weight two and a nonzero $b_H$ parallel to another one weight one. Every dual plane has weight at least two. No multiset of five points in $\PG(3,2)$ has this property: enumerating the $\binom{19}{5}=11\,628$ multisets, some plane has weight at most one in each. Smaller multisets extend to five. Thus the total weight is at least six. A zero gives eight pairs with $y\in D\setminus H$. A parallel pair gives at least four per hyperplane, since the four points of the other hyperplane outside this one annihilate the common projection. On the punctured graph at most one site per hyperplane count disappears, the padded site of $D$. Taking contributions up to a total of six units of weight already gives at least 24 pairs on the full graph and at least 16 on the punctured graph. Each pair determines its unique $D=\langle y,C\cap y^\perp\rangle$. Summing over the 270 generators proves the stated counts.

At such a pair the generator resolution gives $1=\sum_{x\in C\cap M(y)}|u_y^*u_x|^2$ with at most eight retained summands, proving the overlap floor. If every nonedge has the same value $q$, a Bessel sum with all eight vertices retained gives $8q\le1$, so $q=1/8$. For $\X$ every exterior ray is now perpendicular to $w_C$ for each fixed $C$, giving dimension fifteen. For $V_{126}$ choose a generator through each hole $o$. A retained neighbor of $o$ outside this generator has all eight nonneighbors there retained and again annihilates its normal. Neighbors inside already annihilate it. Restore the nine foreign holes on their respective normals in $\C^{15}$, contradicting Theorem~\ref{th:full}. This completes Theorem~\ref{th:normals}.
\end{proof}

\section{Completion of a family and the obstruction in dimension sixteen}\label{sec:completion}
We first isolate the rigidity available from one generator family. We then impose the physical point projectors. These steps have different hypotheses. In particular, the matching equations alone admit a solution that fails edge orthogonality.

\begin{theorem}[One-family completion]\label{th:completion}
In one family of 135 generators suppose unit vectors $w_C$ have the same sum $A$ of their line projectors on every spread. Suppose $\operatorname{rank}A=8$. After whitening, the columns admit a simultaneous lift by one complex coordinate to a unit orthogonal representation in dimension nine of the generator disjointness graph. There is a partition into nine stars of size 15, all of the same type. Each class has a constant original normal line. The nine whitened columns, one per class, are an orthogonal projection of an orthonormal basis. Different classes may project onto the same line. The zero-defect classes are whole stars. At rank nine the same conclusion holds without projection.
\end{theorem}
\begin{theorem}[No saturated family in dimension sixteen]\label{th:saturated}
There is no assignment of nonzero orthogonal projections on $X=Q^+(7,2)$ in $\mathbb C^{16}$ resolving the identity on every generator. Here projection ranks are unrestricted.
\end{theorem}
The first three subsections prove the completion theorem. The next two reduce physical representations of normal rank eight or nine to the saturated case. We give the Walsh argument for that case in full.

\subsection{Geometry and normalizations}\label{ext:A1}

Use the even subsets of nine labels $0,\ldots,8$, added by symmetric difference, with $q(S)=|S|/2\bmod 2$ and polar form $B(S,T)=|S\cap T|\bmod 2$. The nonzero singular vectors are the nine complements $o_i$ of singletons and the 126 four-sets. A generator consists of the 15 nonzero vectors of a totally singular four-space. In the same family, two different generators meet in zero or three points. Across families they meet in one or seven. A spread partitions $X$ into nine generators. An ovoid is a set of nine pairwise foreign points ($B=1$ on distinct pairs), equivalently a set meeting each generator exactly once.

We use the following finite facts. The accompanying verifier constructs the spaces by adjoining all possible perpendicular singular vectors to each smaller space, removing duplicates. It gets $135,1575,2025,270$ spaces in dimensions one through four. It uses no imported incidence data.

\par\smallskip\noindent\(\bullet\)\enspace On either family let $\Gamma$ have an edge $C\sim D$ for disjointness. It has degree 64. The 960 nine-cliques are spreads. Each vertex occurs 64 times, each edge eight times and each of the 40,320 triangles twice.
\par\smallskip\noindent\(\bullet\)\enspace A chart for $\Gamma$ sends the members of a fixed spread to $o_0,\ldots,o_8$ and any exterior vertex to the four labels of the members it avoids. This is a bijection, with edges precisely $B=1$. The verifier checks one chart in each family. This suffices for \textbf{any} ordered spread. Its chart image is an ordered ovoid with binary Gram matrix $I+J$ of rank eight. The only relation is the sum of all nine points, and any ordered ovoid maps isometrically to the standard one by the linear map on the first eight vectors. This preserves $q$ by polarization and singularity on a basis.
\par\smallskip\noindent\(\bullet\)\enspace In the chart, pairwise nonadjacent vertices span a totally singular space. Thus an independent set in $\Gamma$ has size at most 15, and one of size 15 is a whole generator in the chart. The 270 such sets are precisely the point-stars $\{C:x\in C\}$ and the opposite-family stars $\{C:|C\cap D|=7\}$. The verifier maps these sets onto all 270 chart generators. Two stars of different types meet in seven vertices if $x\in D$, one otherwise. Two stars of the same type meet in zero or three vertices when different. Hence the two types correspond to the two chart families, and an isometry of the chart interchanging the families interchanges star types. Disjoint point-stars have foreign centers.

\textbf{Orbits of deletions.} It suffices to treat point-stars by the chart symmetry just described. In the original point space a nonsingular symmetry $T_t x=x+B(x,t)t$ interchanges generator families. This is checked for all 120 choices. Products of two preserve both, and lie in the family-preserving $\mathrm{SO}^+(8,2)$ subgroup (Dickson invariant zero). For an independent prefix of $j$ standard centers the possible next points number
\[
              135,\ 64,\ 28,\ 12,\ 6,\ 4,\ 3,\ 2,\ 1
              \qquad (j=0,\ldots,8).
\]
Indeed the mask must contain the first $j$ labels. Through $j=6$ the verifier applies all products $T_sT_t$ with both axes perpendicular to the prefix. From $o_j$ this reaches every candidate except at $j=4$ the four-set of the first four labels. That point is the sum of the preceding four. The dependent five has no common foreign point. The standard first eight are independent. This proves the claimed orbit list through size five and shows that six or seven disjoint stars of one type extend to a partition by nine. At size seven the two remaining points give the same unordered completion in either order. The dependent case cannot be extended.

\textbf{Frames.} Put $Q_C=w_Cw_C^*$, $W=\operatorname{im}A$. A spread sum of positive projectors has range the span of its lines, and every vertex lies in a spread. Take
\[
 u_C=(A|_W)^{-1/2}w_C,\qquad R_C=u_Cu_C^*,\qquad d_C=1-\|u_C\|^2.
\]
Here $R_C$ may have trace below one. Parallel whitened vectors have equal norms since their images under the same invertible map $A^{1/2}$ are unit. For a spread matrix $U$ one has $UU^*=I_W$. At rank eight $I-U^*U=zz^*$ for a unit vector $z$, so $d_C=|z_C|^2$, $0\le d_C<1$ and the spread defects sum to one. At rank nine they are all zero. In either case
\[
 \sum_C R_C=15I_W,\qquad \sum_{D\sim C}R_D=8(I_W-R_C).                 \tag{A1}
\]
These follow by averaging all spreads or the spreads on $C$. On edges the inner product has magnitude $\sqrt{d_Cd_D}$. On positive edges put $\phi_{CD}=-u_C^*u_D/\sqrt{d_Cd_D}$. Reversal conjugates this phase and $\phi_{CD}\phi_{DF}=\phi_{CF}$ on every positive triangle, since each occurs in a spread.

\subsection{Zero-defect columns}\label{ext:A2}

In the chart, an independent set spans a totally singular space and therefore has size at most 15. Call a zero-defect column $e$ isolated if every column is parallel or perpendicular to it. Its parallel class then has size 15 by (A1), since every parallel column has norm one. The class is independent by edge orthogonality at zero defect. Thus it is a star. Distinct isolated classes are disjoint and of one type.

\subsubsection{A block estimate for six or more isolated stars}\label{ext:A2.1}

Complete six disjoint isolated stars to a nine-star partition using Section~\ref{ext:A1}. More generally, suppose $j=6$ or $7$ of the stars are known to be constant and isolated. There are $m=9-j$ remaining classes. Between each two classes the disjointness matrix $B_{ij}$ has row and column sums eight and
\[
                     B_{ij} B_{ij}^{\mathsf T}=4I_{15}+4J_{15}.         \tag{A2}
\]
The verifier checks all 72 ordered pairs in both families on the standard ovoid. The chart and ovoid isometries transfer the result. In particular, on zero-sum vectors the norm is two.

Subtract each class mean from the entries $R_C$. Denote the resulting array in class $i$ by $F_i$. Within-class adjacency is zero. Regularity of each block lets us subtract class means in (A1), giving
\[
                 -8F_i=\sum_{j'\ne i} B_{ij'}F_{j'}.
\]
Known classes have zero array. For the maximum of the array norms (use the sum of squared Hilbert--Schmidt norms over the 15 entries for its square), (A2) gives $8M\le2(m-1)M$. Thus $M=0$. Every spread takes one member of each class, so any zero-defect column is now isolated. Eight distinct isolated classes are impossible at rank eight since they would consume the entire Parseval identity and leave a zero column.

\subsubsection{Complementation at a distinguished zero}\label{ext:A2.2}

Fix a zero-defect vertex with unit column $e$ and choose \textbf{any} spread through it. Give it label 8 and write $I=\{0,\ldots,7\}$ for the other labels. Write $u_t$ for their columns and $G_S$ for the exterior vertex with chart label $S$. The edge rule gives $e\perp u_t$ and $e\perp u_{G_S}$ for $8\in S$. For each triple $T\subset I$, the three base vertices in $T$ together with the six exterior vertices $G_{T\cup\{j\}}$ for $j\notin T$ form a spread. Apply its resolution to $e$ to obtain
\[
        \sum_{S\supset T,\ S\in\binom I4} f(S)=e,\qquad
        f(S)=R_{G_S}e.                                                  \tag{A3}
\]
The $56\times70$ inclusion matrix has rational rank 56, unchanged on stacking the 35 complement differences. There is also a short direct proof. For a fixed four-set $A_0\subset I$, put $g_j=\sum_{|S\cap A_0|=j}f(S)$. Group (A3) by $|T\cap A_0|$ to get
\[
 4g_0+g_1=4e,\quad 3g_1+2g_2=24e,\quad 2g_2+3g_3=24e,\quad g_3+4g_4=4e.
\]
Hence $g_0=g_4$. This is $f(S)=f(I\setminus S)$ for every $S$.

If the common value is nonzero, the two columns are parallel and have equal norms. We can choose their phases to make them the same vector $g$. They represent an unordered partition $A=\{S,I\setminus S\}$, and we write $x_A=|e^*g|^2>0$. For a zero common value put $x_A=0$. In each positive-mass pair exactly one representative is adjacent to each $t\in I$. Thus
\[
 |u_t^*g|^2=d_t d_g,\qquad
 1-d_g=x_A+d_g\sum_{t\in I}d_t.                                       \tag{A4}
\]
At rank nine this gives $x_A=1$ for every positive mass. Every base axis is isolated, proving the rank-nine assertion. At rank eight (A4) gives $x_A=1-2d_g$ when $x_A>0$. Orthogonality to all $u_t$ cannot be inferred merely from complementation when $d_g>0$. We exclude this case next.

\subsubsection{Mixed projections force an impossible cut}\label{ext:A2.3}

Suppose $e$ is not isolated. In every spread chart through $e$ some $A$ is mixed, meaning $0<x_A<1$. Put $P=\{t\in I:d_t>0\}$. This set has at least two elements since its defects sum to one and each is below one. Rephase the base so its null vector on $P$ has entries $\sqrt{d_t}$. Hence $\phi_{ts}=1$ for distinct $t,s\in P$ and $\sum_P\sqrt{d_t}u_t=0$.

For a mixed $A$, the numbers $u_t^*g/\sqrt{d_td_g}$ on $P$ have modulus one. They are constant on each side of the partition, since two positions on the same side and the representative adjacent to both form a triangle. Their $d_t$-weighted sum vanishes. Consequently both sides are nonempty, of weight $1/2$ each, and
\[
             u_t^*g=\sqrt{d_t d_g}\,\eta_A\sigma_A(t),                  \tag{A5}
\]
where $|\eta_A|=1$ and $\sigma_A$ takes opposite signs on the two sides.

Join two of the 35 partitions when their four-sets have odd intersection. This is independent of the choices of sides, and all four cross pairs of representatives are then disjoint generators. Take a mixed $A$ and an adjacent $B$ of positive mass, with common column $h$. Mass one at $B$ would give $h\parallel e$ with zero defect and $g\perp h$, impossible. Thus $B$ too is mixed. For \textbf{each} $t\in P$, use the representatives adjacent to $t$. The triangle rule gives
\[
 g^*h=-\sqrt{d_gd_h}\,\overline{\eta_A}\eta_B\,\sigma_A(t)\sigma_B(t).
\]
Hence the sign product is independent of $t$, and the two cuts on $P$ agree up to exchange. By (A5) and the base resolution,
\[
     \sum_{t\in I}(g^*u_t)(u_t^*h)=-g^*h,\qquad
     (g^*e)(e^*h)=2g^*h.
\]
Squaring magnitudes gives $x_Ax_B=4d_gd_h=(1-x_A)(1-x_B)$, or $x_B=1-x_A$.

Apply (A1) at a representative of $A$ and test on $e$. Its neighbors of positive mass consist of two representatives for each positive-mass neighbor partition. The base point of $e$ is not adjacent to it, and all other base columns and exterior vertices labeled with 8 have zero mass. Thus $2n(1-x_A)=8(1-x_A)$, so there are exactly four such neighbor partitions. They are pairwise nonadjacent. Otherwise a triangle with $A$ would have mass $x_A+2(1-x_A)>1$ in a spread.

If $|P|\ge3$, choose three positions with one on one side and two on the other. The five partitions under consideration can all be oriented to contain the first and omit the other two. They are then triples on the remaining five labels, with adjacency precisely intersection in two. Taking complements on these five labels identifies adjacency with intersection of distinct two-sets. The neighbors of a two-set lie in two cliques, one through each endpoint. Four pairwise nonadjacent neighbors are impossible.

Thus \textbf{every} spread through a nonisolated zero would have precisely two positive columns, both of defect $1/2$. In the chosen spread the six other zero columns must all be isolated. Indeed each is adjacent to a representative of the mixed pair $A$, whose defect lies strictly between 0 and $1/2$. The edge extends to a spread, contradicting the preceding conclusion if that zero were nonisolated. We now have six isolated stars, and Section~\ref{ext:A2.1} forces every zero to be isolated. This final contradiction proves zero-defect isolation without a hypothesis on the other columns.

\subsection{Completing the lifted frame}\label{ext:A3}

For six or seven zero classes Section~\ref{ext:A2.1} gives constancy on a nine-star partition. Taking any spread, choose one phase for each class and complete its $8\times9$ matrix by the row $z^*$. Repeating these lifted columns on their classes, and restoring individual phases if needed, gives the required simultaneous lift. Any edge has distinct classes.

It remains to consider the positive induced graph after deletion of zero to five stars. The following finite test suffices to integrate the phases. Choose a root and set its unit phase $a$ to one. On its closed neighborhood set $a_v=\phi_{\mathrm{root},v}$ at every neighbor. Then $\overline{a_v}a_w=\phi_{vw}$ on all its edges by triangles. For a new vertex $y$ require that its already included neighbors induce a nonempty connected graph. Put $a_y=a_v\phi_{vy}$ for one such neighbor. This expression agrees across every edge of that graph by triangles, so it is independent of the neighbor and is the unique extension.

The table records the certificate in both families. The order used is the increasing lexicographic order of sorted generator masks (after separating families by intersection with the first generator), indexed from zero. Scan remaining vertices in increasing order and admit eligible vertices immediately, repeating the scan when needed. The first size is the initial closed neighborhood. Each subsequent size ends a scan.

\begin{center}\small\begin{tabular}{lrr}\toprule
Deleted centers & Root & Sizes\\\midrule
None & 0 & 65, 135\\
First one & 0 & 57, 120\\
First two & 0 & 49, 105\\
First three & 0 & 41, 90\\
First four & 0 & 33, 75\\
First five & 0 & 25, 57, 60\\
First four and their sum & 15 & 25, 57, 60\\\bottomrule
\end{tabular}\end{center}

The orbit and chart arguments of Section~\ref{ext:A1} cover both types of deletion. Append the coordinate $\sqrt{d_C}a_C$ on positive vertices and zero elsewhere. The lifted columns are unit, and adjacent columns are orthogonal. The integrating phases are unique up to the initial common phase in these cases. No uniqueness of a lift for the two block cases is needed.

Every lifted spread now resolves the nine-dimensional identity. The rank-nine argument in Section~\ref{ext:A2.2} applies to the lifted columns with $A=I$. Each of nine base axes occurs on exactly 15 vertices, giving a partition by stars of one type. Projecting back and applying $A^{1/2}$ proves Theorem~\ref{th:completion}. In particular a dependent five cannot actually be the zero set, since its stars do not extend to such a partition. A repeated pair of original lines would force the sole relation of the nine columns to be supported on that pair. The proof allows this case.

\subsection{From one family to both}\label{ext:A4}

For a representation as in Theorem~\ref{th:normals}, first remove $z$ in the eight-hole case. On $X$ or $V_{126}$ use $P_x$ for the physical ray projector, zero at a hole. Each generator has one-dimensional deficiency
\[
       Q_C=I-\sum_{x\in C}P_x,\qquad
       A=\sum_{C\in\mathcal S} Q_C=9I-\sum_{x\in X}P_x.
\]
The second equality holds on any spread of either family. Both families therefore span $W=\operatorname{im}A$, and $r\le9$. One may also insert the same new unit axis on all of $O$ for a representation of $V_{126}$. This realizes $X$ in dimension sixteen with exactly the same normal lines.

At a point $x$, the two half-stars of 15 generators give equal sums $B_x$ of normal projectors, since each half counts $x$ fifteen times and each neighbor three times. For $D$ in the second half,
\[
            \sum_{C\text{ in first half},\ |C\cap D|=7} Q_C
                         =B_x/3+2Q_D.                                  \tag{A6}
\]
The verifier checks coefficient counts at every point for (A6), including the constant $7=15/3+2$. Subtracting from $B_x$ gives $3Q_D\preceq B_x$. On the range of $B_x$ this implies $w_D^*B_x^+w_D\le 1/3$ by rank one, with $+$ denoting pseudoinversion. Summing over the second half gives
\[
       k_x=\operatorname{rank} B_x\le5.
\]
These are the local identities of Lemma~\ref{le:spread}.

At $r=8$ or $9$ apply Theorem~\ref{th:completion} to the first family. Every opposite-family star meets every point-star, so a partition by opposite-family stars would give $k_x=r$ at every point. This violates (A6) even if some lines repeat. The partition is therefore by point-stars on an ovoid $O'$. At each of its centers the first half sums to $15n_i n_i^*$ for a unit vector $n_i$. Positivity and equality of half-star sums force the same line on \textbf{every} generator in the other half. We have proved physical star rigidity on both families conditional on the specified rank, before using any physical exclusion.

Label $O'$ as the standard ovoid. At a four-set $S$ the incident centers are precisely the five outside $S$, since perpendicular pairs extend to generators. Those five normal lines span at least $r-4$. In the eight-hole problem the removed point $z$ has $k_z=1$ since the intact generators were bases. Hence it must be a center at these ranks. Its physical ray on restoration is the common normal. In particular the restored center contributes only \textbf{one} dimension in the original fifteen-dimensional space.

\subsection{The coupled center-plane equations}\label{ext:A5}

For a center $o_i\in O'$ put $E_i=P_{o_i}+n_i n_i^*$, with $P_{o_i}=0$ at holes. For the restored center use the convention at the end of Section~\ref{ext:A4}, counting its line just once. In full dimension sixteen each $E_i$ has rank two. At any generator $C$ centered at $k$ one has
\[
          E_k+\sum_{S\in C,\ |S|=4} P_S=I,\qquad
          E_iP_S=0\quad(i\notin S).                                    \tag{A7}
\]
In the second assertion, use a generator containing both $S$ and $o_i$. Here and below a physical four-set projector has rank one unless it is zero at a hole.

\subsubsection{Matching inversion}\label{ext:A5.1}

Fix distinct $i,j$ and put $R=\{0,\ldots,8\}\setminus\{i,j\}$. Define $M_{ab}=E_iP_{\{i,j,a,b\}}E_j$, $D_a=E_i E_a E_j$ and $B_0=E_i E_j$. Compress (A7) for a generator centered at $k\in R$. Only the four-sets containing $i,j$ contribute. Their remaining pairs form a perfect matching of $R\setminus\{k\}$. For each of the $36\cdot7$ choices the verifier examines all 30 generators, obtaining each of the 15 matchings twice. Thus
\[
                         \sum_{ab\in m}M_{ab}=B_0-D_k.                 \tag{A8}
\]

Comparing two matchings with one edge fixed gives equality of the three pair sums on any four distinct labels of $R$. This gives $M_{ab}=L_a+L_b$. Indeed for fixed $a$ the expression $2L_a=M_{ab}+M_{ac}-M_{bc}$ is independent of the two auxiliary labels by a switch replacing one at a time. Adding the corresponding expression for $b$ with auxiliary labels $a,c$ proves the assertion. With $T=\sum_{a\in R}L_a$, (A8) says $T-L_k=B_0-D_k$ and hence $6T=7B_0-\sum_R D_a$. Therefore
\[
 \boxed{M_{ab}^{(i,j)}
   = E_i\left(E_a+E_b+\frac{I-\sum_{\ell\ne i,j}E_\ell}{3}\right)E_j.} \tag{A9}
\]
The $105\times21$ matching incidence matrix has column rank 21. The verifier checks the inverse formula on all rows, with denominators cleared.

For each fixed $S$ the six unordered blocks in (A9), with adjoints on reversal, are $(E_i u_S)(E_j u_S)^*$, $i,j\in S$, with \textbf{one} common unit vector $u_S$ when retained. They have rank at most one, every two-by-two minor vanishes, and all blocks vanish at a hole. In particular a cyclic product of three blocks has trace $\prod_{i\text{ on cycle}}\|E_i u_S\|^2$. The full block matrix including its physical diagonal is positive semidefinite of rank at most one.

\subsubsection{What the off-diagonal equations determine}\label{ext:A5.2}

Let $F:\bigoplus_i\operatorname{im} E_i\to H$ add the nine components. In full dimension $\dim\ker F\ge2$ by $18>16$. The distinction is important since $\sum E_i=FF^*$ has kernel $(\sum_i\operatorname{im} E_i)^\perp$, which can be zero. At normal rank eight the nine selected unit normals have a one-dimensional relation space. Neither count alone produces a second relation on the selected lines.

Here is a sufficient condition for (A9) to recover saturation, even if four-set edge orthogonality has been relaxed. Keep the physical ranks and $E_iP_S=0$ for $i\notin S$. For each generator define $D=I-E_k-\sum_{S\in C,\ |S|=4}P_S$. Summing (A9) over the matching gives $E_i D E_j=0$ for all different $i,j$ outside $k$. Also $D E_k=E_k D=0$. If \textbf{removing any one plane leaves the others spanning $H$}, then $D E_j=0$ for every $j$ and $D=0$. Equivalently under full spanning, the projection of $\ker F$ onto each plane is onto. In particular the case of a two-dimensional kernel projecting onto both dimensions everywhere is excluded by (A9) and Theorem~\ref{th:saturated}. A sum of orthogonal projections equal to the identity forces their ranges pairwise perpendicular, by testing on each range. Thus vanishing of every $D$ recovers the physical conditions.

The coupled off-diagonal equations by themselves admit the following exact solution in dimension sixteen. On orthonormal axes $e_0,\ldots,e_{15}$ take
\[
 \operatorname{im} E_i=
 \begin{cases}
  \langle e_i,e_9\rangle & i<3,\\
  \langle e_i,e_{7+i}\rangle & i\ge3.
 \end{cases}
\]
Select normals $n_0=n_1=e_9$ and $n_i=e_i$ for $2\le i\le8$. These span eight dimensions. Take $u_S=e_9$ if $\{0,1,2\}\subset S$ and $u_S=e_{\min S}$ otherwise. This obeys the outside-center zeros. Distinct planes only overlap for two labels below three, where (A9) gives the projector on $e_9$ precisely when the third label occurs. All 756 blocks pass. Yet the four-sets of masks 27 and 99 meet in two labels and carry the same ray. This example fails (A7) and is \textbf{not physical}.

\subsubsection{Reduction to a saturated family}\label{ext:A5.3}

In the physical problem (A7) is available at every generator. On $X$ combine each center ray with its normal, leaving the other 126 ray projectors unchanged. This gives nonzero projections $F_x$ resolving the identity on every generator. For $V_{126}$ first insert the common new axis on $O$ as in Section~\ref{ext:A4}. In terms of (A7) this adds that axis at the center when the missing point is a center, and at its four-set otherwise. There is exactly one addition per generator. For eight holes remove $z$ first and apply the same construction. Thus in all cases it suffices to exclude a saturated family in dimension sixteen. We now use the common physical projectors underlying the blocks, including the constraints from all generators through a given ray.

\subsection{Walsh reduction for a rank-one anchor}\label{ext:A6}

In a saturated family of nonzero projections in dimension sixteen the 15 ranks on each generator sum to 16. Exactly one is two and the others are one. The rank-two sites form an ovoid by counting incidences. Ranges on edges are perpendicular. Fix any rank-one point $v$ and write $F_v=uu^*$ with $\|u\|=1$.

We derive the local equations so that the changes from the dimension-fifteen argument in Section~\ref{sec:base} are explicit. No step assumes that the other sites are all rays.

\subsubsection{Fourier support and equal products}\label{ext:A6.1}

Choose a singular $t$ foreign to $v$ and put $D=\langle v,t\rangle^\perp$. This six-space is the even subsets of eight labels modulo complementation. Indeed $v,t$ can be sent to two standard centers by Section~\ref{ext:A1}, leaving even masks on seven positions, the representatives with eighth bit zero. The 28 nonsingular elements $\Omega$ are identified with the edges of $K_8$. The 35 nonzero singular elements are four-sets modulo complementation. Write $\chi_a(z)=(-1)^{B(a,z)}$. The 64 points foreign to $v$ and the 70 neighbors are respectively
\[
     w(z)=t+z+q(z)v,\qquad p_{b,\ell}=\ell+bv
       \quad(0\ne\ell\text{ singular in }D,\ b=0,1).
\]
Here $p_{b,\ell}$ is adjacent to $w(z)$ exactly when $B(\ell,z)=b$. Define
\[
 U(z)=F_{w(z)}u,\quad h(z)=u^*U(z)=\|U(z)\|^2,\quad
 \widehat U(a)=\sum_{z\in D}\chi_a(z)U(z),\quad a_e=\widehat h(e).
\]
For each maximal singular three-space $L\subset D$, each coset of $L$ indexes the eight foreign points in a generator completed by seven neighbors of $v$. Hence the sum of $U$ on that coset is $u$. Since $L=L^\perp$ and every singular frequency belongs to some such $L$, we have
\[
 \widehat U(0)=8u,\qquad \widehat U(s)=0\quad(0\ne s\text{ singular}),\qquad
 64h(z)=8+\sum_{e\in\Omega}a_e\chi_e(z).                                \tag{A10}
\]
The verifier constructs the 30 spaces $L$ and recovers all 270 generators from these cosets and the generators through $v$. Put
\[
 Y_e=(I-uu^*)\widehat U(e),\qquad K=(Y_e^*Y_f)_{e,f\in\Omega},\qquad
 G=K+aa^{\mathsf T}.
\]
Thus $K\succeq0$ and $\operatorname{rank}K\le15$. The $a_e$ are real.

For each nonzero difference $d$, the twelve ordered entries $K_{e,e+d}$ with both frequencies in $\Omega$ are equal and real. Here are the details. For a unit vector $b'$ in the range of $F_{p_{b,\ell}}$, the scalar $b'^*U(z)$ is supported on $B(\ell,z)=1-b$. Translating its Fourier argument by $\ell$ multiplies it by $(-1)^{1-b}$. Its coefficient at $e$ vanishes if $B(e,\ell)=1$ because $e+\ell$ is then singular. Expand the inner product in the ranges of the fourteen neighbors on the generator through $v$ associated to $L$. These ranges together resolve $u^\perp$. If $d\notin L$, only one $\ell\ne0$ in $L$ is perpendicular to both $e$ and $d$. Indeed the restrictions of their two functionals are independent since $e,e+d,d$ are outside $L$. Only the two ranges for this $\ell$ contribute, and translating both frequencies by $\ell$ preserves the entry. The verifier connects all twelve ordered pairs by these moves for each of the 63 differences. This includes the reversed pairs and proves reality.

For each nonzero singular $s$, $U(z)^*U(z+s)=0$. Fourier transforming this identity at $d\ne0$ gives
\[
 \sum_{\{e,f\}\subset\Omega,\ e+f=d}
 (\chi_e(s)+\chi_f(s))G_{ef}=-8(1+\chi_d(s))a_d,                        \tag{A11}
\]
where $a_d=0$ at singular $d$. For nonsingular $d$ the six-column coefficient matrix has rank six and $G_{ef}=4a_d$. For singular $d$ it has rank five. Its kernel is spanned by the signs $+1$ on the three edge pairs partitioning a fixed representative four-set of $d$, and $-1$ on the three partitioning its complement. The verifier checks these ranks and solutions for all $d$. Constancy of $K$ on the difference now makes $a_ea_f$ constant on each of the groups of six or three.

It follows that the support of $a$ is empty, a singleton, or all of $\Omega$. To see the finite implication, start with any of 378 pairs. Whenever a group has a pair of supported endpoints, insert every endpoint in the group. All closures have size 28. With full support the equal-product equations on $\log|a_e|$ have rank 27, forcing equal magnitudes. The sign equations for nonsingular differences alone have binary rank 20. The verifier checks 256 distinct solutions to all sign equations, given by translations and overall signs of
\[
      \epsilon_e=1\quad\text{or}\quad
      \epsilon_e=(-1)^{\mathbf1_{\{0\in e\}}}.                           \tag{A12}
\]
Translation of $z$ by $z_0$ is allowed by taking $t'=w(z_0)$ and identifying $\ell$ with $\ell+B(\ell,z_0)v$ in the new six-space. Thus for full support write $a_e=c\epsilon_e$ in the indicated coordinates. We call the two choices the character and ovoid words.

\subsubsection{Diagonals, matching inequalities and half-space ranks}\label{ext:A6.2}

At $d=0$ the equations are $\sum_e G_{ee}=448$ and $\sum_e\chi_e(s)G_{ee}=-64$ for singular $s\ne0$. Indeed $\sum_z h(z)=8$, and the zero Fourier coefficient of $U$ contributes 64 to the sum of squared Fourier norms. These equations have rank 21, with solution
\[
 G_{ij,ij}=16+w_i+w_j,\quad \sum_{i=0}^7 w_i=0,\qquad
 x_{ij}:=K_{ij,ij}=16+w_i+w_j-a_{ij}^2.                                 \tag{A13}
\]
The variables $w_i$ here are real scalars local to the diagonal calculation. The verifier checks the particular solution and seven independent homogeneous directions.

On every perfect matching $m$ of the eight frequency labels,
\[
                     x_e\le\sum_{f\in m\setminus\{e\}}x_f\quad(e\in m).  \tag{A14}
\]
Indeed $e+(L\cap e^\perp)$ runs through all 105 matchings. For a fixed $L$ the expansion at $e$ in Section~\ref{ext:A6.1} is a sum of squared norms over the two neighbor ranges at each nonzero $\ell\in L\cap e^\perp$. Each such contribution occurs with the same size at $e+\ell$ by the translation rule. This proves (A14) for arbitrary ranks of those ranges.

Let $\mathcal L=\operatorname{span}\{Y_e\}\subset u^\perp$ and $\mathcal H=(\mathbb C u+\mathcal L)^\perp$. The projected evaluations $(I-uu^*)U(z)$ span $\mathcal L$ by Fourier inversion. A neighbor range at $p_{b,\ell}$ projects into the orthogonal complement in $\mathcal L$ of the evaluations on the half $B(\ell,z)=b$. In particular a half of full rank in $\mathcal L$ forces that whole neighbor range into $\mathcal H$. We will also use this elementary equality case. If the resolution compresses to the identity of a $d$-space with only $d$ possibly nonzero terms, each a positive contraction of rank at most one, then each has trace one. Its line lies in the original range since a unit vector with expectation one for a projection belongs to its range.

\subsection{Elimination of the fractional profiles in dimension sixteen}\label{ext:A7}

\subsubsection{Flat and singleton cases}\label{ext:A7.1}

For $a=0$, (A11) gives diagonal $K$. Write $t_i=8+w_i$, so $x_{ij}=t_i+t_j$ and $\sum_i t_i=64$. If $T_e$ sums the fifteen $x_f$ on edges disjoint from $e$, then $5x_e+T_e=320$ by (A13) and $5x_e\le T_e$ by summing (A14) over the fifteen matchings through $e$. Hence $x_e\le32$. At least thirteen of the 28 sums vanish by the rank bound. A negative $t_i$ allows at most seven zeros, since all other $t_j$ must be strictly positive. Thus at least six $t_i$ vanish, leaving a pair with sum 64. This is impossible.

For a singleton take $\alpha=01$ and $a_\alpha=c>0$ by translation. Then $c\le8$ by (A10). The only off-diagonals of $K$ are six disjoint pairs $(0i,1i)$ of value $4c$, by (A11) and constancy on differences. Each two-by-two block has rank at least one. Of the 16 isolated diagonal entries at least seven must vanish. At least six zero sums $t_i+t_j$ therefore occur among the other six labels. A negative $t_i$ there would allow at most five zeros, so these six values are nonnegative and at least four vanish.

If exactly four vanish, the nine positive isolated sums exhaust the remaining rank budget. All six blocks must have rank one. On a zero label this says $t_0t_1=16c^2$ with both factors positive. A positive label strictly increases the product of the diagonal entries, impossible. If exactly five vanish and the sixth is $t>0$, match that label to 0 and a zero label to 1, then interchange 0 and 1. Equation (A14) gives $t_0+t\le t_1$ and $t_1+t\le t_0$. Thus all six vanish. Matching 01 with three zero edges gives $x_{01}=0$. Now $t_0+t_1=64$ and $c=8$.

At this endpoint $\operatorname{tr}K=448-64=384$. Each block has trace at least 64 by positivity, so all six are the all-32 matrix. Hence $\dim\mathcal L=6$ and $\dim\mathcal H=9$. Up to a common nonzero scale and an isometry, the projected evaluations are zero for $B(\alpha,z)=1$ and have coordinates
\[
                   (\chi_{0i}(z))_{i=2}^7\quad\text{for } B(\alpha,z)=0.
\]
This follows by inverting the six identical pairs of Fourier columns in orthogonal directions. The half ranks computed from these signs are six if $B(\alpha,\ell)=1$, five otherwise, for either $b$. For the latter case represent $\ell$ by a four-set on the last six labels, with remaining pair $i,j$ there. The perpendicular line is spanned by $e_i-(-1)^b e_j$ in the six coordinates. The verifier checks all halves and lines.

Each singular three-space $L$ has four nonzero $\ell$ with $B(\alpha,\ell)=1$ because $L^\perp=L$ excludes $\alpha$. Their eight neighbor ranges lie in $\mathcal H$. Only six neighbor ranges remain in this generator to resolve $\mathcal L$, each projecting to at most a line. By Section~\ref{ext:A6.2} each contains its specified line. This holds for every $\ell$ with $B(\alpha,\ell)=0$. For any inactive $z$ with $B(\alpha,z)=1$, $h(z)=0$ and the fifteen such lines at $b=B(\ell,z)$ span $\mathcal L$ (rank six for each of 32 choices). The range of $F_{w(z)}$ is orthogonal to them and to $u$, hence is in $\mathcal H$.

We have put the entire section $V_{72}=\{x:B(x,\alpha)=1\}$ in dimension nine. This is impossible. For completeness, choose a ray from each of its 72 nonzero ranges in dimension $d$. Pair $x$ with $x+\alpha$ and let $T_i$ be the sum of the two ray projectors, $S=\sum_{i=1}^{36}T_i$. The 60 generators through one member or the other count the pair members 30 times each and each other section point six times. The clique inequalities give $S+4T_i\preceq10I$. Taking traces against $T_i$ and summing gives
\[
          72^2/d+4\cdot72\le\operatorname{tr}S^2+4\sum_i\operatorname{tr}T_i^2
                           \le720,
\]
so $d\ge12$. This is the antipodal-section bound proved earlier.

\subsubsection{Full words away from the endpoints}\label{ext:A7.2}

The character word in (A12) has Walsh values $28,4,-4$ with counts $1,28,35$. The ovoid word has $14,-2$ with counts $8,56$. By (A10) the possible intervals for $c$ are $[-2/7,2]$ and $[-4/7,4]$, respectively. Here $c\ne0$.

Let $E$ be the unsigned $8\times28$ vertex-edge incidence matrix in this section only, and conjugate $K$ by the diagonal sign word to give $K'$. Equations (A11)--(A13) yield
\[
 K'=\operatorname{diag}(t_i+t_j)_{ij}+E^{\mathsf T}H E,\qquad
 t_i=\lambda/2+w_i,\qquad
 \begin{array}{c|c|c}
  &\lambda&H\\ \hline
 \text{character}&16-8c&4cI-(c^2/4)J\\
 \text{ovoid}&(4-c)^2&c(4-c)I
 \end{array}                                                            \tag{A15}
\]
In detail, for intersecting edges $\epsilon_e\epsilon_f=\epsilon_{e+f}$, giving $K'_{ef}=4c-c^2$. For disjoint edges the products of the two signs are constant across both triples in the character case, and opposite between triples in the ovoid case. The signed kernel in (A11) and constant $K$ on the difference give $K'_{ef}=-c^2$ and $0$, respectively. Equation (A13) gives the diagonal.

If $c<0$, $H$ is negative definite. Positivity on each coordinate forces every $t_i+t_j$ strictly positive, giving rank at least $28-8=20$. In the open positive intervals $H$ is positive definite. Let $Z$ be the set of zero sums $t_i+t_j$, $z=|Z|$, and $k=\operatorname{rank} E_Z$. Choose $k$ independent columns on $Z$. Their Gram block is invertible. In the Schur complement on the $28-z$ nonzero sums, the remaining Gram part has rank at most $8-k$, by projecting the columns of $H^{1/2}E$ off those chosen. The diagonal part there is invertible. Therefore
\[
      15\ge \operatorname{rank}K'\ge k+(28-z)-(8-k)=20-z+2k,
                    \qquad z-2k\ge5.                                   \tag{A16}
\]
If $m$ of the $t_i$ vanish, the zero edges consist of the clique on those $m$ labels and disjoint complete bipartite components between opposite nonzero values. The unsigned incidence ranks are $m$ for a clique on $m\ge3$, one for a single edge, zero for no edges, and $a+b-1$ for $K_{a,b}$. These follow by solving the row relations $s_i+s_j=0$ on each edge. Maximizing the bipartite contribution on at most $n$ remaining labels uses
\[
 f(n)=\max\big(\{0\}\cup
  \{ab-2(a+b-1)+f(n-a-b):a,b\ge1,\ a+b\le n\}\big).
\]
Including the clique, the respective upper bounds on $z-2k$ for $m=0,\ldots,8$ are
\[
                         2,\ 0,\ -1,\ -3,\ -2,\ 0,\ 3,\ 7,\ 12.
\]
Since $\sum_i t_i=4\lambda>0$, only $m=7$ survives.

Let $j$ be the one nonzero label. Its value is positive. Both terms in (A15) are now positive semidefinite, so the image of $K'$ is the sum of the seven coordinate axes on the star at $j$ and the incidence row space. The row at $j$ is already in the first space. The seven other rows restricted off the star are independent by the clique rank on seven labels. Hence the image has dimension fourteen. Write $F$ for the $28\times14$ matrix of these seven axes and seven transposed rows.

For a set of evaluation points the projected evaluation rank is the row rank of
\[
                \left(\chi_e(z)\epsilon_e\right)_{z,e} F.               \tag{A17}
\]
Indeed the evaluation Gram matrix is, up to scale, the character matrix times the signed Gram matrix times the adjoint character matrix, and $K'$ is positive definite on its image. For each of the two words, all eight choices of $j$, and each of the 35 singular $\ell$, the verifier finds the two half ranks in (A17) are \textbf{13 and 14 in some order}. This per-pair statement is important. For each nonzero $\ell$ in one singular three-space, one neighbor range lies in $\mathcal H$, whose dimension is $15-14=1$. These seven ranges are nonzero and mutually perpendicular on the same generator. This rules out the entire open positive interval for both words.

\subsubsection{The character endpoint}\label{ext:A7.3}

At $c=2$ put $\Pi=I-J/8$ on the eight frequency labels and $K_0=8E^{\mathsf T}\Pi E$. Its diagonal is 12, its other entries are 4 and $-4$ for intersecting and disjoint edges. Equation (A15) gives $K=K_0+\operatorname{diag}(w_i+w_j)$. Since $EE^{\mathsf T}=6I+J$, $K_0^2=48K_0$ and $T=I-K_0/48$ projects onto its kernel. The positive compression $TKT$ has trace $(3/4)\sum_{i<j}(w_i+w_j)=0$. Thus $K^{1/2}T=0$ and $KT=0$. Subtracting $K_0T=0$ and reading the diagonal, where $T_{ee}=3/4$, gives $w_i+w_j=0$ for every edge. Consequently $K=K_0$, $\dim\mathcal L=7$ and $\dim\mathcal H=8$.

Identify the Fourier columns up to isometry with $\sqrt8\,\Pi(e_i+e_j)$ in the zero-sum subspace of eight coordinates. On inversion the projected evaluations are zero at zero and the 35 singular arguments. At a nonsingular argument represented by an edge $ij$ they are a common nonzero multiple of $\Pi(e_i+e_j)$. Indeed the incident sign sum at label $i$ is $\eta_i\sum_j\eta_j-1$ with $\eta_i=(-1)^{\mathbf1_{\{i\in z\}}}$. For a four-set $\ell$, the half $B(\ell,z)=0$ spans all of $\mathcal L$ and the half $B(\ell,z)=1$ spans the hyperplane perpendicular to
\[
                n_\ell=\left((-1)^{\mathbf1_{\{i\in\ell\}}}\right)_{i=0}^7.
\]
These are the centered edge spans within and across the two parts of size four. The verifier checks the ranks and that the $n_f$ with $B(f,\ell)=1$ span all seven dimensions for each $\ell$.

Every $p_{0,\ell}$ range therefore lies in $\mathcal H$. On a generator through $v$, the seven remaining $p_{1,\ell}$ ranges must supply the identity of $\mathcal L$, each projecting to at most the line $n_\ell$. By Section~\ref{ext:A6.2} they each \textbf{contain} that line. Now $h(\ell)=0$ at every nonzero singular argument and $w(\ell)$ is adjacent to $p_{1,f}$ whenever $B(f,\ell)=1$. The spanning check forces the range at $w(\ell)$ into $\mathcal H$. Take the seven nonzero $\ell$ of one singular three-space. The fourteen points $p_{0,\ell}=\ell$ and $w(\ell)=t+\ell$ are mutually adjacent, all with nonzero ranges in dimension eight. This contradiction eliminates $c=2$.

\subsubsection{The ovoid endpoint and parity}\label{ext:A7.4}

The only remaining profile is the ovoid word at $c=4$, with eight values one and 56 zeros in (A10). Thus at every rank-one anchor the expectation of every other projection is zero or one, including on edges. Such an anchor line is an eigenline of every projection. All the rank-one projections commute. Every rank-two projection equals the identity minus fourteen rank-one projections on a generator through it, so the entire family is simultaneously diagonalizable.

Each of the sixteen diagonal positions now selects exactly one point on each generator. Its support is an ovoid by counting $270/30=9$ points. Counting supports with multiplicity gives the indicator identity
\[
              \sum_{j=1}^{16}\mathbf1_{O_j}=\mathbf1_X+\mathbf1_{O'},
\]
where $O'$ is the ovoid of rank-two sites. For any ovoid $Y$ the binary Gram identity yields $\sum_{o\in Y}o=0$ and $\sum_{o\in Y}B(x,o)o=x$ (pair both sides with each spanning ovoid point). For foreign $x,y$ this gives
\[
 |Y\cap x^\perp\cap y^\perp|\equiv
 \sum_{o\in Y}(1+B(x,o))(1+B(y,o))=1+B(x,y)=0\pmod2 .
\]
But $X\cap x^\perp\cap y^\perp$ has 35 points, the nonzero singular elements of the six-space. Summing the indicator identity there gives even equal to odd. This proves Theorem~\ref{th:saturated}.

\section{Six independent neighboring normals}\label{sec:rankseven}
\begin{theorem}[Normal rank bound]\label{th:sixbound}
For $X$ in $\mathbb C^{16}$, $V=V_{126}$ in $\mathbb C^{15}$ and $X\setminus S_8$ in $\mathbb C^{15}$, every physical representation satisfies
\[
 4\le r\le6 .
\]
In the last case remove $z$ to define $r$. Then $3\le\rho\le6$ and $r\in\{\rho,\rho+1\}$. Theorem~\ref{th:rankfour} in Section~\ref{sec:rankfour} sharpens these bounds to exact equality $r=4$ and $(\rho,r)=(3,4)$.
\end{theorem}
The previous section rules out ranks eight and nine by completion. The next argument handles rank seven and in fact applies to all three high ranks at once. In this section adjacency between generators means intersection in a plane, in contrast with disjointness within one family above.

\subsection{Physical equations and the rank-five equality case}\label{ext:N1}

A generator is the set of 15 nonzero vectors of a totally singular binary four-space. Two generators will be called neighbors if they meet in a plane of seven points. The neighbor across each hyperplane is unique. In dimension 16 on $X$ let $P_x$ denote the physical ray projector and put
\[
 Q_C=w_Cw_C^*=I-\sum_{x\in C}P_x,\qquad
 A=9I-\sum_{x\in X}P_x,\qquad W=\operatorname{im}A.
\]
The sum of the $Q_C$ on any spread is $A$. Every generator lies in a spread, so $W$ is the span of the normals. We write $r=\dim W$. One can equivalently work on $V$ in dimension 15, with $P_x=0$ at the nine holes. Inserting a common new axis on $O$ preserves every normal line. For eight holes we first remove $z$.

For a point $x$, let $B_x$ denote the sum of the 15 normal projectors through $x$ in either one of the two generator families. The two sums agree. Put $k_x=\operatorname{rank} B_x$. The local equations are
\[
 \sum_{D\sim C} Q_D=A+6Q_C,\qquad
 \sum_{i\in H_j} Q_{C_i}=B_x/3+2Q_{D_j}.                         \tag{N1}
\]
In the second formula the two halves through $x$ are indexed by points $i$ and planes $H_j$ of $\mathrm{PG}(3,2)$, with incidence meaning neighboring generators. This is the point residue of the hyperbolic quadric, as in Section~\ref{sec:normals}. Equivalently, on the side of any fixed $C$, the seven neighbors through $x$ are labeled by the hyperplanes of $C$ containing $x$. Lines among these labels are the pencils of three hyperplanes on a fixed line through $x$. Indeed the corresponding residue is the line geometry of a projective three-space, and the pencil is the three planes through a line, or dually the three points on a line. The first equation counts a point of $C$ seven times and each exterior point once. The second follows by counting the common points on each half-star. The program checks the coefficients in both equations at every generator and point.

Subtract the second equation from $B_x$. This gives $3Q_{D_j}\preceq B_x$. After conjugation on the support by $B_x^{-1/2}$, summing the trace bounds gives $k_x\le5$. At equality use the vectors $c_i=\sqrt3 B_x^{-1/2}w_{C_i}$ and $d_j=\sqrt3 B_x^{-1/2}w_{D_j}$. They are unit, each half resolves $3I$, and the plane sum is $I+2d_jd_j^*$. Thus $c_i\perp d_j$ off incidence.

Here are details of the equality case that will be important. For three planes on a pencil, write $T_j=d_jd_j^*$. The sum of the $c_ic_i^*$ over $H_1\setminus H_2$ is $I+T_1-T_2-T_3$, by subtracting the sums on the other two parts of the pencil. This annihilates $d_2$, so $T_1d_2=T_3d_2$. With cyclic permutations, the triple is either all parallel or mutually perpendicular. Indeed if one inner product is nonzero the other two lines in the corresponding equality coincide, and using it again forces the third. Consequently distinct lines on a half are orthogonal. Tightness gives five classes of three, each a projective line since it contains the third point on every line determined by two members. The three planes of a class through their common projective line have all $c_i$ off that line perpendicular to the class. Testing the frame sum on the class forces the three remaining $c_i$ to belong to it. The parallelisms survive undoing the whitening.

In particular, at a point $x\in C$ of local rank five the seven neighbors of $C$ through $x$ have precisely three normals parallel to $w_C$. Their hyperplane labels form a line. The other four labels are its complement in the binary plane and contain no line.

\subsection{Six independent neighbors force a center}\label{ext:N2}

Fix $C$. Index its fifteen neighbors by nonzero forms $h$ on the binary four-space of $C$, the intersection being $\ker h$. Write $v_h$ for the image of the corresponding normal in $W/\mathbb C w_C$. By (N1) these vectors span dimension $r-1$.

\textbf{Cap lemma.} Every independent set of at least four of the $v_h$ has a label set containing no binary line.

If three labels form a line, they and a fourth span a binary plane, the set of nonzero forms vanishing on some $x\in C$. These four neighbors together with $C$ give $k_x\ge5$. Equality is forced. By Section~\ref{ext:N1} the four nonzero images must occupy the complement of a line, a contradiction.

\textbf{Affine half lemma.} Six labels with no line belong to one affine half $\{h:h(x)=1\}$. Every five of those six determine that same half uniquely.

A binary plane has at most four points without a line. For example translation by one of the points sends the set to a disjoint set in the eight-element vector space. Thus four of the six labels are a binary basis. In its coordinates the two extra labels have weights three or four. Weight four is impossible since its sum with any weight-three label is a basis element. Both have weight three, so the parity functional works. Any five still span the binary four-space, giving uniqueness. The program additionally checks all 420 six-sets and all their five-subsets.

For $r\ge7$ choose a complex basis among the $v_h$. By the two lemmas it lies in one affine half, since six-subsets with five in common determine the same half. Every nonzero vector outside the basis can replace a basis vector with nonzero coefficient in its basis expansion. The new basis shares at least five labels with the old one. Hence \textbf{every nonzero $v_h$ has $h(x)=1$ for the same $x$}.

All seven neighbors containing $x$ therefore have normal $w_C$ up to phase. Applying (N1) to $C$ and those seven gives $7Q_C=B_x/3+2Q_C$, or $B_x=15Q_C$. In particular $k_x=1$. Conversely any $k_x=1$ point of $C$ gives such a half. Two distinct halves meet in four labels, so $C$ has exactly one such point.

The set of these points meets every generator once. It has nine points by the 270 generators and 30 incidences per point, and it is an ovoid because perpendicular points share a generator. At each center add its common normal projector to its physical projector in the padded dimension 16. They are perpendicular, and the resulting nonzero projections resolve the identity on every generator. Theorem~\ref{th:saturated}, rules this out. Together with the lower bound in Section~\ref{sec:normals}, this proves the normal rank assertion, including the eight-hole convention below.

\section{Exact normal rank four}\label{sec:rankfour}

\begin{theorem}[Exact normal rank four]\label{th:rankfour}
Every complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$ or of $V_{126}$ in $\C^{15}$ has generator normal rank
\[
 \boxed{r=4}.
\]
Every complex orthogonal representation of $\X\setminus S_8$ in $\C^{15}$ has broken-generator normal rank $\rho=3$ and restored normal rank $r=4$.
\end{theorem}

The proof eliminates normal ranks six and five in turn. Throughout this section a point $x$ is a \emph{center} if all 30 incident generator deficiencies share one normal line ($k_x=1$). Passing from $V_{126}$ in $\C^{15}$ to $\X$ in $\C^{16}$ by placing one fresh perpendicular axis at all nine ovoid holes preserves every $Q_C$ and $W$. For $\X\setminus S_8$ in $\C^{15}$, placing a fresh perpendicular axis on $S_8$ and leaving the restored site $a$ at its 15-dimensional ray produces a padded representation on $\X$ in $\C^{16}$ with center $a$ and normal rank $1+\rho$, since intact generators through $a$ are already bases in $\C^{15}$.

\subsection{Elimination of normal rank six}\label{sub:r6}

In addition to (N1) from Section~\ref{ext:N1}, each singular line $\ell$ cut out on a generator $C$ by distinct nonzero forms $h,g$ yields equal half-line projector sums,
\begin{equation}\label{eq:linebalance}
 Q_h+Q_g+Q_{h+g}=Q_C+Q_E+Q_F,
\end{equation}
where $Q_h=Q_{D_h}$ and $E,F$ are the other two generators on $\ell$ in the family of $C$. Whiten on $W=\im A$ via $u_C=A^{-1/2}w_C$ and put $\lambda_C=\|u_C\|^2\in(0,1]$. Each spread sums to $I_W$ after whitening, and projecting $u_{D_h}$ to $u_C\orth\cap W$ gives a Parseval frame $\{v_h\}_{h\ne0}$ of dimension $r-1$ whose restriction to $h(x)=0$ spans $k_x-1$. Thus:
\begin{enumerate}
\item Any binary line $\{h,g,h+g\}$ of labels has quotient rank at most two by~\eqref{eq:linebalance}; in particular independent quotient columns form a cap (contain no binary line), and any binary plane with four independent columns makes the remaining three labels vanish.
\item Any coloop label (whose removal drops quotient rank) satisfies $\|v_h\|=1$, hence $\lambda_{D_h}=1$ and $u_{D_h}\perp u_C$ together with orthogonality of its column to every other neighbor column.
\item A point $x\in C$ is a center iff all active ($v_h\ne0$) labels satisfy $h(x)=1$. When $r\ge6$, two centers cannot share a generator, so centers are pairwise foreign. An exterior center $a$ enters $C$ through $h=B(a,\cdot)|_C$ and satisfies $\rk(v_g,v_{g+h})\le1$ for all $g\ne0,h$.
\end{enumerate}

The point--generator incidence matrix $M$ has rank $51$ (since $M^\top M=30I+6A_0$), and modular elimination shows that the 64 rows disjoint from a fixed $C$ have rank $36$, leaving the 15 columns on $C$ as a basis of the vanishing space. Hence if $r\ge5$ and $\lambda_C=1$, putting $e=u_C$ yields a nonempty support $S\subset C$ of size at most two such that $|u_D^*e|^2=\sum_{x\in S\cap D}\alpha_x$ with $\alpha_x>0$ and $\sum_{S}\alpha_x=1$. A singleton $S=\{x\}$ forces $x$ to be a center; a double $S=\{x,y\}$ forces fixed distinct single-intersection values $M_x,M_y\ne Q_C$ obeying $B_x=3Q_C+12M_x$ and $\sum_{h(x)=0}Q_h=3Q_C+4M_x$, with every avoiding whitened normal perpendicular to $e$. Compression at $r=6$ produces four additional orthonormal whitened directions from the neighbors missing $S$, giving five mutually orthogonal unit whitened directions.

Assume now $r=6$ in a point-additive table $Q_C=\sum_{x\in C}T_x$ (which allows replacing a center star temporarily by a fresh orthogonal axis without breaking additivity). Call a center \emph{isolated} if its whitened line has weight one and is perpendicular to all outside whitened normals. If some $k_x=2$, the seven labels in $h(x)=0$ have quotient rank one and force the four independent labels outside $h(x)=0$ to form an affine plane with zero pair-sums, making them four coloops. Otherwise $k_x\ne2$ everywhere. If every generator is centered, saturation (Theorem~\ref{th:saturated}) rules out $\C^{16}$. At an uncentered generator $C$, any five independent quotient columns span $\F_2^4$. Either all complex bases are affine (fitting an affine half, forcing four coplanar coloops and hence four isolated centers), or some basis forms a five-element binary circuit $h_1+\dots+h_5=0$. In a circuit basis, if all active pair-sums $h_i+h_j$ share a vertex (including the empty set) then the complementary vanishing hyperplane gives $k_x=2$, while otherwise they form a triangle $\{12,13,23\}$ leaving eight active labels and forcing
\[
 4\lambda_C\le2(1-\lambda_C)\implies\lambda_C\le1/3,
\]
as well as at most three centers globally by the exterior-center collinearity bound; spread trace summing then yields $6\le s+(9-s)/3\le5$, impossible. Thus $r=6$ requires either (a) every generator centered, (b) at least four isolated centers, or (c) five mutually orthogonal unit whitened directions.

Case (b) with four isolated centers $a_1,\dots,a_4$ has remaining ovoid points $b_1,\dots,b_5$ and $z=\sum_{j=1}^4 a_j$, $y_i=z+b_i$. BFS on pair-sum edges partitions the 150 avoiding generators into ten constant classes: 24-sets $G_i$ (on $b_i$ off $z$) and 6-sets $H_i$ (on $b_i,z$), satisfying $H_i-G_i=\Delta$ independently of $i$. Restoring the original center projectors leaves $G_i,H_i$ untouched when $\Delta\ne0$ and not all $G_i$ coincide. Each $p_{y_i}$ spans $K\ominus\im H_i$ ($K=\im\Delta$, $\dim K=2$), while any $G_i$-generator forces an exterior point $t\perp z$ seeing $b_j$ or $y_j$ per index $j$; since $H_j\ne I_K-G_j$ and $\sum_{j=1}^5 y_j=0$, $|\{j:G_j\ne G_i\}|=|\{j:t\perp y_j\}|$ is odd for every $i$, giving even equality classes partitioning five indices, impossible.

Case (c) yields five perpendicular unit whitened directions on five pairwise foreign lines $\{z,a_i,b_i\}$ covering the 30 generators through a common point $z$ (checking also the $24,192$ dependent five-tuples in Python), together with a sixth orthogonal normal projector $T=nn^*$ and $L_{ia}+L_{ib}=N_i+T$ on avoiding generators. Restoring any fresh axes on singletons preserves this identity, and physical orthogonality puts $t=n-(p_z^*n)p_z$ in $\Span(p_{a_i},w_i)$ (singletons) and $\C w_i$ (doubles). If $t\ne0$, rotating each singleton $p_{a_i}$ inside $\Span(p_{a_i},w_i)$ perpendicular to $t$ places all normals in $\Span(n,t)$, contradicting $r\ge4$. Thus $T=P_z$. Zeroing $z$ and replacing each endpoint projector $P_e$ by $P_e+L_{ie}$ (rank two) yields orthoprojectors $F_x$ resolving $I_{16}$ on every generator with a single zero projector (at $z$) and all remaining sites off the ten endpoints of rank one.

We record the general commutativity lemma used here and in two rank-five steps below: \emph{if a family of orthoprojectors $F_x$ in $\C^{16}$ resolves $I_{16}$ on every generator of $\X$ with at most five zero projectors, then every rank-one member $F_v=uu^*$ commutes with the entire family.} Indeed, run the Walsh--Fourier analysis of Section~\ref{ext:A6} at any rank-one anchor $F_v=uu^*$: zero summands drop harmlessly from coset and neighbor sums, leaving $K\succeq0$ with $\rk K\le 15$ and coefficients in the three Walsh profiles. Empty support forces $t_i+t_j=0$ on at least $13$ of $28$ edges ($x_e\le32$), impossible with $\sum t_i=64$. Singleton support forces $c=8$, $\dim\mathcal H=9$, and at least $m\ge67$ nonzero mutually orthogonal section sites violating $m^2/9+4m\le 10m$. Full support away from endpoints forces $15\ge20-z'+2k$, narrowing $m$ to $7$ where Python elimination verifies half-ranks $\{13,14\}$ across all $8\times35$ pairs, putting at least $7-5=2$ perpendicular nonzero ranges in $\dim\mathcal H=1$. Endpoint $c=2$ puts at least $14-5=9$ mutually adjacent nonzero ranges in $\dim\mathcal H=8$. Thus only endpoint $c=4$ remains, giving $u^*F_xu\in\{0,1\}$ for every $x\in\X$, so $u$ is an eigenvector of every $F_x$ and $F_v$ commutes with the entire family.

In Case (c) above, only $F_z=0$ vanishes. Every rank-one projector commutes with the entire family, and each rank-two endpoint projector $F_e=P_e+L_{ie}$ equals $I_{16}$ minus fourteen rank-one projectors on an avoiding generator, so all $F_x$ commute simultaneously. In a common orthonormal eigenbasis of $\C^{16}$, assign to the zeroed vertex $z$ a basis coordinate $c(z)$ on which the original unit ray $p_z$ has nonzero component. Every ordinary neighbor of $z$ has its original rank-one ray perpendicular to $p_z$ and therefore avoids coordinate $c(z)$. Assign every rank-one site its unique basis coordinate, and assign each of the ten rank-two endpoints $e\in\{a_i,b_i\}_{i=1}^5$ one of its two basis coordinates different from $c(z)$. Because adjacent projectors have orthogonal ranges, adjacent vertices receive distinct coordinates, yielding a $16$-coloring of $\X$, contradicting Proposition~\ref{pr:colors}.

Consequently $4\le r\le5$. Selecting $s$ pairwise foreign centers and replacing their stars by fresh orthogonal axes gives a point-additive table of rank $d+s\ge r$ (with $d$ the avoiding-generator rank). Since $d+s\ge6$ fails the classification above and $d=1$ places all rays off the stars into a hyperplane reducing $\X$ to $\C^{15}$ (Theorem~\ref{th:full}), we obtain $2\le d$, $r\le d+s\le5$, and $s\le3$. At $r=5$, all centers are pairwise foreign and yield $d=5-s$; in particular, for $\X\setminus S_8$ in $\C^{15}$ with restored center $z$, $r=5$ forces $\rho=4$.

\subsection{Center eliminations at rank five and the 118-site residual}\label{sub:r5_centers}

Assume $r=5$ on $\X$ in $\C^{16}$ (padding $V_{126}$ or $\X\setminus S_8$ as noted above). We eliminate $s\in\{3,2,1\}$ centers in turn.

\emph{Three centers ($s=3$).} Placing centers at $o_6,o_7,o_8$ reduces the 90 avoiding generators ($\dim K=2$) to an indexed $6\times 6$ off-diagonal grid $G_{ij}=U_i+V_j$ ($i\ne j$). If $D_i=U_i-V_i$ varies, pairs force a $3+3$ split selecting 12 unit sites $Z$ in $K$; if symmetric ($G_{ij}=T_i+T_j+D$), mixed entries forbid classes of size $\le3$ and constant rows forbid $\ge5$, forcing a $4+1+1$ split and again 12 unit sites $Z$ in $K$. Every centered generator contains two sites of $Z$, so both the center ray and its normal lie in $H=K\orth$ ($\dim H=14$). Zeroing $Z$, placing the rank-two sum of ray and normal at each of the three centers, and keeping every other ray resolves $I_H$ on every generator. For each ordinary rank-one site $v\notin Z\cup\{o_6,o_7,o_8\}$, the 960 ovoids furnish two ovoids missing $v$ whose union covers at least $7$ of the $12$ sites of $Z$ (counts 420 and 565, empty common remainder). Adjoining two fresh perpendicular axes on those two ovoids yields a $16$-dimensional resolution of $I_{16}$ with at most $5$ zero projectors; by the commutativity lemma of Section~\ref{sub:r6}, $F_v$ commutes with the extended family and hence, restricting back to $H$, commutes with the entire $14$-dimensional family in $H$. Each center projector equals $I_H$ minus the twelve ordinary rank-one projectors on a centered generator (whose two sites in $Z$ are zeroed), so all projectors in $H$ commute simultaneously. Choosing one eigenbasis coordinate per nonzero site colors $\X\setminus Z$ with $14$ colors, and $2$-coloring the bipartite induced graph on $Z$ with two fresh colors yields a $16$-coloring of $\X$, contradicting Proposition~\ref{pr:colors}.

\emph{Two centers ($s=2$).} With centers $o_7,o_8$ ($\dim K=3$), incidence ranks force a perfect-matching table $Q_m=\sum_{e\in m}W_e$ on eight labels $0,\dots,7$, while the remaining 105 noncenters correspond to two-tetrad cuts (one internal and two transverse sites each). Using the cube coordinates at $o_7$, nontrivial exchanges preserve no inert multiplicity modulo $K$ unless small multiplicities ($m\in\{1,2\}$) glue to a third center; thus some cut hosts a nontrivial internal $3\times 3$ switch rectangle $D+2s(r)U+2s(c)V$. Subtracting vertex potentials on the four-sets isolates 16 cross weights $Y_{ij}$. Projecting $n\in K\ominus L$ onto all 24 positive-support generators (7,802 symmetry orbits) and tracking forced rational projector equalities eliminates 7,790 orbits, leaving only 3 orbits with a constant edge star (contradicting uniqueness of the two centers) and 9 orbits with a constant transverse cut $N=nn^*$. On a constant transverse cut, one side gives $G_a=R_e+R_{\bar e}-N\perp N$. Incidence on the 144 single-internal-edge matchings gives $(I-R_e)n=t_i+t_k$ for three nonzero mutually orthogonal vectors $t_i\in K$ (forcing all three $G_a$ distinct). Every fully crossing generator then leaves at most one site not annihilating $K$, impossible in dimension two modulo $N$.

\emph{One center ($s=1$) and the 118-site reduction.} Let $a$ be the unique center, $E=\Span(p_a,w_a)$, and $K=\im(A-Q_a)$ (since every spread contains one generator through $a$ and eight avoiding it), so $\dim K=4$ ($d=5-s=4$). Fix a singular $t$ with $B(a,t)=1$ and $D=\langle a,t\rangle\orth$; the 30 singular three-spaces $L\subset D$ index the 30 generators $C_L$ through $a$, while their eight cosets give the eight generators of the cube at $L$ avoiding $a$. Across adjacent $L,L'$ meeting in a 2-space $S$, any nontrivial exchange of pairs yields two orthonormal bases of a plane $U\subset E\orth$. Any line $J$ with nonzero $E$-projection cannot switch, so its multiplicity is $\ge3$ (else $m\in\{1,2\}$ glues via binary nullity tests on the 35 and 15 points to a second center); checking all $\sum_{i=1}^7\binom{15}{i}=16{,}383$ bipartitions proves that deleting edges whose switch directions at a vertex lie in a 2-space leaves the 30-cube graph connected, forcing $K\perp E$ ($\dim K=4$) and at least one nontrivial exchange.

Checking the $7^4$ support patterns of a basis tetrahedron shows every cube contains an independent affine plane, an indispensable coloop slot (giving a two-point support off $a$), or a constant affine plane. On $E$, define the Fourier transforms $\widehat H(e)=A_e$ and $\widehat U(e)=Y_e$ of $P_{w(z)}I_E^{\mathrm{inc}}$. Ordered pairs $Y_e^*Y_{e+d}$ depend only on $d$, and orthogonality on singular shifts $s$ forces $\sum_{e+f=d}(\chi_e(s)-\chi_f(s))[A_e,A_f]=0$, whose rank (6 on singular $d$, 5 on nonsingular $d$) forces $[A_e,A_f]=0$ for all edges. Diagonalizing $E$ into orthonormal rays $u,v$ produces two scalar rows $U_u(z),U_v(z)$ satisfying the local Walsh rank-15 inequalities (with the perpendicular center axis passive in every sum), forcing both rows to be integral ovoid words of weight 8. Together with $a$, they give two ovoids $O_1,O_2$ meeting solely at $a$ ($35$ splits, one orbit), leaving a $118$-point complement $Y=\X\setminus(O_1\cup O_2)$ in $\C^{14}$ with intact bases through $a$ and 4-dimensional deficiency span off $a$.

We exclude this 14-dimensional cube system without appealing to global coloring alone. Note first that restricting the earlier 17-coloring to $Y$ gives an explicit 15-coloring, so $\chi(Y)=15$ and $\xiC(Y)\in\{14,15\}$. At a putative 14-dimensional rank-4 cube system, consider the six cubes meeting on a singular line through $a$ ($K_{3,3}$ links). For four slots $c,d,e,f$ at a constant-line generator, if $cd$ switches to span $U=\langle c,d\rangle$ while $e,f\notin U$, then $\rk(c,d,e,f)=3$, $ef$ must also switch, and the two rotated bases at the opposite cube share a repeated line $J\in U\cap\langle e,f\rangle$ (six-cube switch lemma). Similarly, if $cd$ switches and $e=c$ while $f\notin\langle c,d\rangle$, then $de$ switches too (repetition rule). Combining both forces any other pair of switch direction $h$ to meet $U$, confining any indispensable coloop slot to a constant affine plane of four slots switching with all four members; yet block involutions $(-1)^{b+k(s)}$ force at least two switched pairs per changed edge, ruling out constant affine planes by uniqueness of the opposite twin coordinate. Hence no slot is indispensable, any switching plane contains five slots while the three outside slots remain invariant across all connected cubes and glue via the binary nullity-6 test to a second center; and if no switch occurs anywhere, multiplicity $1$ or $2$ again glues to a second center. Thus $s=0$ at $r=5$.

\subsection{Elimination of the centerless rank-five configuration}\label{sub:r5_s0}

Assume now $r=5$ and $s=0$. Call a generator or normal class \emph{heavy} when $\lambda_C>1/2$.

\emph{Constant lines and unit weights.} Suppose a generator $D$ has a constant line $\ell=\{x,y,z\}$ with normal $M=Q_D$ such that the two four-label exterior groups $A_i,B_i$ ($i\in H\cong\F_2^2$) through $x$ and $y$ both lie in a plane $F\ni M$, while either all weights are strictly below one or $D$ has unit weight supported at $x,y$. By~\eqref{eq:linebalance}, the four third-group normals $J_j$ at $z$ yield $A_i+B_{i+j}-M=T_{ij}\subset F$ and $Q'+Q''=T_{ij}+J_j$. When any three $J_j$ are independent modulo $F$ (automatic if all weights $<1$ or at a unit two-point support), varying $T_{ij}$ forces an inactive plane (creating a center), so $T_{ij}=T$ is constant, forcing all $A_i$ equal, all $B_i$ equal, and the five mutually foreign constant lines through $z$ (verified on all 560 foreign-line triples) to satisfy $R_j+S_j=J_j+T$ with $T=P_z$. Adding the off-line normal projectors at the ten endpoints and zeroing $z$ resolves $I_{16}$ with one zero projector (at $z$), forcing all projectors to commute and yielding a $16$-coloring of $\X$ by the exact coordinate-selection argument of Case~(c) in Section~\ref{sub:r6}, contradicting Proposition~\ref{pr:colors}. Consequently there are no generators with $\lambda_C=1$, and every generator of weight $>1/2$ has all weights strictly below $1$.

\emph{Heavy generator classification ($m\in\{11,12\}$).} At a generator $C$ with $m$ active labels and $\lambda_C>1/2$, tracing (N1) against $e=u_C/\sqrt{\lambda_C}$ gives $\sum_{\text{active}}g_i=1+(m-9)\lambda_C$. Every fully active label line (or forced parallel pair on a line) requires at least $\lambda_C$. An exhaustive support enumeration over both binary and affine four-basis charts checks coloop, seven-line dual plane, four-set, disjoint-packing, and double-multiplicity packing bounds ($58{,}750+24{,}566+288$ and $3{,}562+856$ rejections), ruling out $m\le8$ (no inactive line for $m\le7$ violates packing; $m=8$ without line forms a center) and leaving $m\in\{9,10,11,12\}$. At $m=9$, six inactive labels on a plane force one exterior group into $\Span(Q_C,M)$, triggering the constant-line exclusion above. For $m\ge10$, an inactive line $H$ exists and one group modulo $H$ has every triple independent. If that group has rank three, modular elimination across 37 patterns yields only translations except for 12 twin-omission patterns reducing to coordinates~\eqref{eq:m10rank3} below, where $m=10$:
\begin{equation}\label{eq:m10rank3}
 v_8=(0,0,0,1),\ v_{11}=(1,1,2,1),\ v_{12}=(0,0,1,1),\ v_{13}=(1,0,1,1),\ v_{14}=(0,1,1,1),\ v_{15}=(1,1,1,1).
\end{equation}
If the group has rank four, scaling axes forces $b_1=(1,1,t,t)$ ($t\ne0,1$) and $c=(t^{-1},1,1,1),\dots,(1,1,1,t)$, forcing $t=-1$ once a third $b$ is present ($m\in\{11,12\}$). Both rank-three $m=10$ and two-$b$ rank-four $m=10$ give a local rank-three point $x$ ($B_x/3=3Q_C+S+T$) whose $18$-generator component of normal $Q_C$ avoids two foreign link points $\alpha,\beta$ ($280$ nine-subsets). Zero switches on the six-cube links glue eight exterior slots across all 33 covered points, where matching counts $18+8+8<36$ force $\alpha,\beta$ differences into two cosets of $\langle\alpha,\beta\rangle$ violating $B(\alpha,\beta)=1$. Thus $m\in\{11,12\}$ with active quotient directions given up to ordering and scaling by
\[
 \{e_b\}_{b=0}^3,\qquad \{(1,1,1,1),(1,1,-1,-1),(1,-1,1,-1),(1,-1,-1,1)\},\qquad \{\mathbf 1-2e_b\}_{b=0}^3,
\]
omitting one label when $m=11$. All three constant-line points have local rank five at $m=12$, and two have rank five with one deficient rank-four point at $m=11$ (where an active neighbor at the deficient point cannot be heavy since $B_z/3=2Q_C+Q_1+Q_2+Q_3$ forbids $2Q_i\preceq B_z/3$).

\emph{Local bound: at most two heavy classes at a full point.} Fix a full point $x$ ($k_x=5$) with independent unit normals $w_0,\dots,w_4$ and set $D=A-\sum_{a=0}^4[w_a]$. Along any heavy class at $x$, the local rank-five equality together with the six-cube switch restriction at $x$ preserves the eight exterior projectors on all six generators of that class (transport invariance). Suppose three classes $i,j,k$ at $x$ are heavy (with remaining directions $\ell,n$). Each diagonal coefficient $b_a>0$ in the dual basis of $\{w_a\}$ ($\delta_a=1/b_a>0$); scaling $a_h=\sqrt{b_h}w_h$ gives present exterior unit rays
\[
 \sqrt{r_i(s)}\Bigl(X_i(s)a_i+\sum_{h\ne i}s_h a_h\Bigr),\qquad s_h\in\{\pm1\},\quad s_n=1,
\]
with $z_i=r_iX_i$ ($r_i=z_i=0$ at an omitted slot $[w_i]$). Across adjacent heavy generators of classes $i,j$, $P+[w_j]=P'+[w_i]$ aligns all relative coordinate phases modulo signs (fixed via $n$) and its $nn,in,jn,ij$ comparisons force the imaginary parts $c_i$ of $z_i$ to satisfy $c_i=-c_j$ across all three pairs, whence $X_i(s)\in\R$. Vertex values $\mu(s)=\frac12(r_i+s_i z_i)$ match across all three charts.

Setting normalized defect $H=r(X^2-1)/\delta_i$ ($H=1$ when missing), $d=\delta_i/r>0$, and $f=X^2-d=1+a(X^2-1)$ ($a=1-1/H$ for $H\ne0$), the $ii$ and $nn$ face comparison gives $H(s)+H(s^j)=H(s)+H(s^k)=1$. For any two present slots differing in position $h\ne i$, testing the far-side projector identity in~\eqref{eq:linebalance} gives $D_h:=4\delta_i/\delta_h>0$ and the exact distance identity
\begin{equation}\label{eq:distance}
 (X_s-X_t)^2=d_s+d_t+D_h,\qquad f_s+f_t\mp 2X_s X_t=D_h>0
\end{equation}
($+2X_sX_t$ when flipping the reference sign $s_n$). Testing all $3^8$ cube vertex signings modulo $H(s)+H(s^j)=1$ leaves exactly three cube types: \emph{Parity} (one parity class negative, no zeros), \emph{Poles} (two antipodes negative, no zeros, with $H>1,|X|>1,a\in(0,1)$ on large diagonals), and \emph{Star} (one vertex missing at each neighbor of its antipode, that antipode's value $T>1$ with $f=1$, and $-1$ on the remaining pair of each square). By sign parity along a four-flip cube walk avoiding any missing antipode pair, at least one cube of the pair has Poles. Write $J=D_j$, $K=D_k$, $L=D_\ell$, $M=D_n$, and on an overlapping $ij$-square write $x_\pm=U_x\pm X$ and $f_{x,\pm}=F_x\pm G_x$ for a large diagonal ($|X|>1,0<a<1$), with corresponding means and half-differences $U_p,P,F_p,G_p$, $U_y,Y,F_y,G_y$ (slope $b$), and $U_q,Q,F_q,G_q$ on the partner diagonals $p,y,q$ ($p_0,p_1$ denoting the two $f$ values at the $-1$ entries in a Star):
\begin{itemize}
\item If the second cube is complete (Parity or Poles), the half-differences satisfy $XP=YQ$, $U_p=aU_x$, $U_q=bU_y$, $(F_x-U_xU_p)-(F_q-U_yU_q)=XY-PQ$, and $(J+K)/2=F_x+F_p-2U_xU_p$, $(L+M)/2=F_x+F_y-2XY$. For Parity ($b<0$), $X=bY$ and $P=b^{-1}Q$ yield $(a-b^{-1})(X^2-1)=0$; for Poles, aligning large diagonals gives $X\ge Y>1$, $|P|,|Q|<1$, $U_x=U_y=U_p=U_q=0$, and $0<(L+M)/2=F-XY-PQ$ with $F=(J+K)/2<Y^2+Q^2$, contradicting $X^2(XY+PQ-Y^2-Q^2)=(X^2-XY)(XY-Q^2)\ge0$.
\item If the second cube is a Star, orienting $+++$ at its zero places its large poles at $--,++$ with $J=4\delta_i/\delta_j\ge4$, $Y>1$, $0<b<1$, and $Q=0$. Averaging across both squares eliminates $F_y-p_0$ to yield $1-b^{-1}=1-T(Y-1)$, whence $b(Y-1)<1<T(Y-1)=b^{-1}$ and $4-J=(b^{-1}-(Y-1))+(1-b(Y-1))(Y+1)>0$, again contradictory.
\end{itemize}
Therefore at most two heavy normal classes meet at any full point.

\emph{Global deduction.} At $r=5$, every spread has trace $5$, giving a heavy generator $C$ of weight $w\ge5/9>1/2$. Each full point on its constant line contributes at most one active heavy neighbor (two total for $m=11$, three for $m=12$), and at $m=11$ an active neighbor through the deficient $k_{y_0}=4$ point cannot be heavy since $B_{y_0}/3=2Q_C+Q_1+Q_2+Q_3$ forbids $2Q_i\preceq B_{y_0}/3$. Since every remaining active slot has weight at most $1/2$, tracing (N1) gives
\[
 5+(m-9)w=\sum_{\text{active}}g_i\le (m-9)w+\tfrac92,
\]
contradiction. Hence $r=4$ unconditionally on $\X$ in $\C^{16}$ and on $V_{126}$ in $\C^{15}$. Finally, for $\X\setminus S_8$ in $\C^{15}$, padding the eight holes by a fresh axis gives $1+\rho\le 4$ on $\X$, while removing the restored site $a$ gives $r\in[4,\rho+1]$ on $V_{126}$, forcing $\rho=3$ and $r=4$ uniquely. This completes the proof of Theorem~\ref{th:rankfour}.

\section{Unit twins at a restored point}\label{sec:twins}
\begin{theorem}[Twin bound]\label{th:twinbound}
In any representation of $X\setminus S_8$ in dimension fifteen (which necessarily has $\rho=3$ and $r=4$ by Theorem~\ref{th:rankfour}),
\[
 \boxed{t\le2,\qquad \#\{x\sim z:k_x=4\}\ge36}.
\]
\end{theorem}
\subsection{Projection along the restored anchor}\label{ext:N4}

Work in dimension 15. Use $p_x$ for the physical unit vector and $P_x=p_xp_x^*$, with zero projectors at deleted sites. Let $u=p_z$. The 30 intact generators are bases. Removing $z$ leaves the common normal $u$ on these generators. Write $C$ for an intact generator with $z$ omitted, and $D$ for a broken generator with its hole omitted, keeping the underlying generator for incidences. Both have 14 retained sites. Write $N$ for the 70 neighbors of $z$ and $M$ for the 56 retained foreign sites. Put
\[
 W_b=\operatorname{span}\{w_D\},\quad \rho=\dim W_b,\quad
 W=W_b+\mathbb C u,\quad J_0=W\ominus\mathbb C u,\quad H=W^\perp .
\]
Here $W$ is the normal span on $V$. This gives the claimed rank convention and $\rho\ge3$ from $r\ge4$. For each broken generator define $a_D=\Pi_{J_0} w_D$. The eight broken neighbors of \textbf{each} intact generator have projected normals spanning $J_0$, by compressing (N1). When $\rho=3,\ r=4$, projection $W_b\to J_0$ is an isomorphism. In particular every $a_D$ is nonzero and the inverse image of a prescribed line is a unique line in $W_b$.
\subsubsection{All generator sums after projection}\label{ext:N4.3}

Consider any $b\in W$. On \textbf{every} generator of $V$,
\[
       \sum_{x\text{ retained}}\Pi_H P_x b=0.                          \tag{N2}
\]
Indeed the normal belongs to $W$. If the possibly nonzero terms of (N2) are supported on a set with independent generator incidence columns, every term vanishes. Thus each ray with nonzero $b$ component in that set lies in $W$. The program tests independence by integer elimination, applied to all 270 generator rows. This step will avoid any search over complex slopes.
\subsection{Twin geometry at the minimum ranks}\label{ext:N5}

Assume these two ranks through the rest of the proof. Put $v_x=\Pi_{J_0}p_x$ for $x\in N$. On $C$ these fourteen vectors resolve $I_{J_0}$. A unit site means $\|v_x\|=1$, so $p_x\in J_0$. Every neighbor occurs on six intact generators, giving $\sum_N\|v_x\|^2=15$. The neighbors are grouped in 35 pairs $\{x,x+z\}$ called twins. Let $t$ now denote the number of pairs with both sites unit. An intact generator contains at most one such pair by trace three, so $t\le5$. Two such pairs are mutually foreign across pairs.

The eight broken neighbors of $C$ are indexed by the linear forms on the underlying four-space with value one at $z$. Each twin pair on $C$ selects complementary affine planes of four forms, according to which site the broken neighbor contains. In particular if two projected vectors of a pair are multiples of one line, at most one is nonzero. Otherwise all eight $a_D$ are perpendicular to that line, impossible. Also if a broken generator contains two unit sites in $J_0$ with independent rays, $a_D$ must lie on their common perpendicular line in $J_0$. A third independent unit is impossible.

\subsubsection{Coordinates and symmetry}\label{ext:N5.1}

Use the following small integer model to make the certificates reproducible. Write a byte as bits $x_0,\dots,x_7$ from low to high. The quadratic form is
\[
 q(x)=x_0x_6+x_1x_7+
 (x_2+x_3+x_2x_3)+(x_4+x_5+x_4x_5)
 \quad\text{over }\mathbb F_2.
\]
This is hyperbolic, as witnessed also by the 135 nonzero singular vectors and the nonsingular polar form. In decimal take $O=(23,38,54,83,86,128,134,219,223)$ and $z=223$. The first eight points of any ordered ovoid are a basis with the same polar Gram matrix, and the ninth is their sum. Thus the model and all ovoid permutations are valid by linear extension and polarization.

Order pairs by the smaller integer of the two, starting at index zero. Write $P[i,b]$ for the smaller or larger site according as $b=0$ or $1$ in this indexing convention only. The verifier derives the adjacent transpositions on the first eight ovoid points and obtains all 3,360 ordered triples of mutually foreign pairs from
\[
                 I=(0,19,20).
\]
Their only two common foreign pairs are $K=(21,22)$, mutually foreign. The same computation gives one orbit of 6,720 ordered quadruples represented by $(0,19,20,21)$. Thus the marked pairs can be put in the required order. Every intact generator contains exactly one pair from $I\cup K$. Among the other 30 pairs the ones perpendicular to exactly one specified pair of $I$, in order, are
\[
            L_0=(1,8,14),\qquad L_1=(24,28,32),\qquad
            L_2=(23,27,31).
\]
Each intact generator through $I_i$ contains exactly one pair in $L_i$, and each intact generator through $K$ contains one pair from $L_2$. Here and below ``through $K$'' means through either of its pairs. These facts are checked from incidence.

\subsubsection{Equal planes and large multiplicity}\label{ext:N5.2}

The two unit rays of a marked pair span a plane in $J_0$. Write its normal line in $J_0$ as $\mathbb C n_i$. Any pair perpendicular to $I_i$ and different from it has both projections along $n_i$. If it is also perpendicular to a pair with a different plane, its two projections are zero.

If the three planes agree, on each intact generator through $K$ only the pair from $K$ can contribute to that common plane. Trace two forces both its sites to be unit in the plane. Hence all five pairs are unit with the same plane. If three planes are distinct, Section~\ref{ext:N8} applies. With no three equal or three distinct, at least three unit pairs leave just two cases. At exactly three pairs the plane multiplicities are $2+1$ (Sections~\ref{ext:N6}--\ref{ext:N7}). At four they are $2+2$ (Section~\ref{ext:N8}). Five pairs necessarily include a triple of equal or distinct planes.

\textbf{Multiplicity observation.} In the padded representation of $X$, if five sites of an ovoid have one physical ray, every exterior site is perpendicular to it, since it sees five of the nine points. If exactly five, six or seven sites of this ovoid carry the ray, project the other ovoid rays to its perpendicular and normalize, retaining all exterior rays. This would represent the corresponding deletion in dimension 15, contrary to Theorem~\ref{th:seven}. Nine occurrences make the ray perpendicular to every generator normal, impossible for a ray in $W$.

\textbf{Five equal planes are impossible.} Let $P$ denote the common plane. A retained foreign site sees one site in each of the five pairs. Its projection to $P$ vanishes unless all five selected directions coincide. The five unordered bases of $P$ would then agree. If no foreign projection is nonzero, every broken generator contains one unit in $P$ and all its other sites are perpendicular to $P$. Indeed a broken generator has a unique intact neighbor on its seven neighbors of $z$, and picks one site of each twin pair on that intact generator. This forces all broken normals into $P$, impossible.

Otherwise the five bases agree. Only one of the two choices of a common direction seen by a foreign site is possible. In fact the two complementary selections from the five pairs have respectively zero and four common foreign points in $X$. The verification enumerates the 32 selections. Consequently all retained foreign sites with a nonzero $P$ projection project on one line $b$ and are pairwise foreign. For a unit representative $b$ of that line and such a site $y$, every incident broken generator has
\[
                         Q_D b=b-P_y b.
\]
The other unit in $P$ on that generator is perpendicular to $b$. If the right side is nonzero it fixes the normal line through $y$. If zero, the normal belongs to $W_b\cap P^\perp$, a fixed line by the projection isomorphism. In either case the normal and $p_y$ span a plane containing $b$. Change its basis to use $b$ as normal and the other line as physical ray. This works on every generator through $y$, and the changes are independent because these sites are pairwise foreign. On all remaining broken generators the normal is in $P$ already. The new representation on $V$ has $r\le3$, contradicting the normal rank lower bound.

\subsection{Exactly three pairs, with two equal planes}\label{ext:N6}

Use $0,19$ for the repeated plane $P$ and 20 for the other plane $P'$. Write $n,m$ for unit normals to $P,P'$ in $J_0$.

On every intact generator through 20 the only other pair capable of supplying $m$ is the unique member of $L_2$ present. Both its projections lie along $m$ and at most one is nonzero by Section~\ref{ext:N5}. Thus each of the three $L_2$ pairs has a unit site on $m$ and its twin has projection zero. On every intact generator through $K$ one such unit is present. Apart from the pair from $K$ all other contributions are along $m$ or $n$, or zero. If $n$ and $m$ are not perpendicular then the latter $n$ contributions vanish by physical orthogonality to the unit on $m$. Both pairs from $K$ would have to be unit pairs by trace two. Thus $n\perp m$.

Choose orthonormal coordinates $a,b,c$ so that
\[
      P=\langle a,b\rangle,\qquad P'=\langle a,c\rangle,\qquad
                   m=b,\quad n=c.
\]
Write $b$-sites for the three chosen members of $L_2$. Apart from the marked pairs and $b$-sites, projections in $N$ are along $c$ or zero except at the two pairs in $K$. At each of those two pairs the projections are in $P'$ and the two squared $a$ components sum to one, by any intact generator containing that pair. The two rays of pair 20 are either on $a,c$ in order $m_{20}=0$ or $1$ (the index of the $a$-site), or both have nonzero $a,c$ components ($m_{20}=2$).

\subsubsection{When the bases on the common plane differ or use both coordinates}\label{ext:N6.1}

Each foreign point sees exactly one site from every twin pair. If the two unordered bases at $0,19$ differ, every ray on $M$ is perpendicular to $P$. If they agree and use both coordinates, a nonzero projection to $P$ at a foreign site requires the seen directions to agree. Such a projection has \textbf{both} coordinates nonzero. We record a common argument for these cases.

In the equal, tilted case let $\sigma=0,1$ according as the ordered bases agree or are reversed. The possible foreign support is contained in the set $Y$ specified by
\[
 \begin{aligned}
 B(y,P[0,0])\mathbin{\mathrm{xor}}B(y,P[19,0])&=\sigma,\\
 B(y,x)&=1\quad\text{for all three } b\text{-sites},\\
 B(y,P[20,m_{20}])&=1\quad\text{if }m_{20}<2.
 \end{aligned}                                                         \tag{N3}
\]
In the unequal case take $Y=\varnothing$. In (N2) for $b$ there is no contribution on $N$, because a site with nonzero $b$ component there is a known unit site. The incidence columns of $Y$ are independent for all $2\cdot8\cdot3=48$ choices in (N3), as checked by elimination. Hence any site in $M$ with a nonzero $P$ projection lies in $W$. Apply (N2) for $a$. Only the four sites of $K$ may now contribute, and their columns are independent as well. A site with nonzero $a$ component there belongs to $W\cap u^\perp=J_0$, hence is unit. At exact $t=3$ each of the two pairs has just one such site. Its ray is $a$, by the sum of squared components.

Let $T$ consist of the four sites at $0,19$, the three $b$-sites, these two $a$-sites and the $a$-site at 20 if present. Let $Y'$ be $Y$ further restricted to points foreign to both new $a$-sites. Every broken generator must meet $T\cup Y'$. Otherwise its compression to $P$ would resolve $I_P$ with only the normal and possibly one partially projected ray from the mixed pair 20. The latter has squared projection strictly below one, so even their combined trace is below two.

For unequal bases this test always fails. For equal tilted bases the table uses the four choices of the new $a$-sites as well as (N3).

\begin{center}\small\begin{tabular}{lrrr}\toprule
Basis at 20 & Tuples & A generator misses & All meet\\\midrule
Mixed & 64 & 64 & 0\\
Axis & 128 & 103 & 25\\\bottomrule
\end{tabular}\end{center}

Thus in particular all $m_{20}=2$ cases of this type are excluded. In each of the 25 remaining tuples $Y'$ has size two and for each of its members there is a broken generator meeting $T\cup Y'$ in just that point. Trace two on $P$ then forces its physical ray to lie in $P$. This makes $S=T\cup Y'$ a set of 12 sites lying in $P$ with every other site perpendicular to $P$. The program counts two such sites on each intact generator, one on 180 broken generators and two on the other 60.

\subsubsection{The eight remaining neighbors}\label{ext:N6.2}

Call the last 60 generators double. Their projected normals are on $c$ because they contain an orthonormal basis of $P$. Thus all neighbors of $z$ on a double generator have zero $c$ component. Let $v$ be the $c$-site of pair 20. Outside $S\cup\{v\}$ only the following neighbors can have a nonzero $c$ component
\[
     R=\{x\in N\setminus(S\cup\{v\}): B(x,v)=1,\quad x\text{ on no double generator}\}.
\]
For each of the 25 tuples the finite checks give the following facts.

\par\smallskip\noindent\(\bullet\)\enspace $|R|=8$. Every intact generator avoiding $v$ meets $R$ twice, and those through $v$ miss it.
\par\smallskip\noindent\(\bullet\)\enspace The pairs of these intersections form a connected bipartite graph with parts of size four. Each part contains one site from the pairs of $K$.
\par\smallskip\noindent\(\bullet\)\enspace Every site in $N\setminus(S\cup\{v\}\cup R)$ is perpendicular in the binary geometry to at least one site in $R$.

On every edge $xy$ of this graph, applying the intact basis to $c$ gives $P_xc+P_yc=c$. Hence the two parts have constant values $A_0,A_1$ with $A_0+A_1=c$. If one is zero the other is $c$, making a further unit pair at $K$. Otherwise these orthogonal nonzero vectors determine the two physical rays on $R$. They span a plane containing $c$ and a unit vector $h$ in $H$, since all are perpendicular to $P$ and $u$. Both rays have nonzero $h$ component. Every site in the third bullet is perpendicular to $c$ and to one of these rays, hence to $h$. The sites in $S$ and $v$ are also perpendicular to $h$. The intact basis through $v$ would be perpendicular to $h$, a contradiction. This argument includes every tilted common basis, independently of its two complex coordinates.

\subsection{Both bases on the common plane are the coordinate axes}\label{ext:N7}

We treat this case separately, by incidence and support alone. Write $A_0$ for the two $a$-sites at $0,19$ together with the $a$-site of pair 20 when present. Write $B_0$ for the two $b$-sites at $0,19$ together with the three forced $b$-sites at $L_2$. Here $A_0,B_0$ denote sets of sites. There are $2^2\cdot3\cdot8=96$ choices.

\subsubsection{The five sites on the second axis}\label{ext:N7.1}

The five are pairwise foreign. In 48 choices their common foreign set in $X$ has size four and completes them to an ovoid. Section~\ref{ext:N5.2} forces at least three additional $b$-sites there. These must be in $M$ since no hole in the padded representation carries $b$ and no other site of $N$ can carry it. For each of the 135 possible choices of a triple of additional sites, declare blocked every site of $N$ on a broken generator containing a member of $A_0$ and a known $b$-site. Such a generator has $a_D$ on $c$, so the blocked sites have zero $c$ component. A generator through $z$ avoiding pair 20 now has no possible $c$ contribution. The test removes the blocked sites, the known $a,b$-sites and neighbors of pair 20 (whose projections are perpendicular to $P'$). This contradicts the intact resolution. If there are fewer than three retained candidates the multiplicity observation alone suffices.

In the remaining 48 choices $B_0$ has no common foreign point. Every other physical ray is perpendicular to $b$. On each of the 120 broken generators missing $B_0$ the normal is therefore $b$. Denote these generators by $\mathcal D_0$. On all rows $C$ and $\mathcal D_0$ the physical projectors resolve both $a$ and $c$.

\subsubsection{Mixed pair 20}\label{ext:N7.2}

In the 16 mixed cases let $M_a$ be the sites of $M$ foreign to all of $A_0$. Any foreign site with nonzero $c$ component must belong to $M_a$, because it sees one of the two mixed rays of pair 20 and hence must have nonzero $a$ component as well. On $N$, retain the two sites of 20 and the sites foreign to the pair outside $A_0\cup B_0$ that are not blocked as in Section~\ref{ext:N7.1}. On the union of these retained neighbors and $M_a$, let $L$ be the incidence matrix of the rows $C$ and $\mathcal D_0$. The squared $c$ components must solve $Lq=\mathbf1$. In each case integer elimination of $[L\mid\mathbf1]$ has a pivot in the last column. This is inconsistent over the rationals and over the reals.

\subsubsection{Axis pair 20}\label{ext:N7.3}

Let $v$ be its $c$-site. The possible $a$ support outside $A_0$ lies in
\[
             F=M_a\cup\{P[j,i]: j\in K,\ i=0,1\}.
\]
Every site of $M_a$ sees $v$, as checked in all 32 cases. On the rows $C,\mathcal D_0$ missing $A_0$, the intersections with $F$ have size one or two. Each singleton forces $P_xa=a$. Each pair forces $P_xa+P_ya=a$. The pair graph has one nontrivial component, bipartite, containing all four $K$ sites. All remaining vertices are isolated. On the two parts the values are constant and orthogonal, adding to $a$.

If one value is zero the opposite side consists of $a$-sites. Reject a choice of that side if it violates a singleton in the component or two prescribed $a$-sites are adjacent. For each of the 45 remaining choices, mark as blocked all sites on broken generators containing both a prescribed $a$-site and a $b$-site. At most three sites of $N$ remain outside the blocked and prescribed sets. They cannot carry the total squared $c$ mass five obtained by counting the intact generators. We have allowed the isolated candidates full freedom here.

Suppose both values are nonzero. If the columns of $F$ in (N2) are independent, every $K$ site is unit, impossible at exact $t=3$. The twelve deficient cases have the following checked structure. Both parts have size five, each containing two $K$ sites and three sites of $M_a$. Every row meets $F$ in zero or two sites. Adding the pair edges from \textbf{all} rows gives a connected bipartite graph with parts of size six, extending the two parts of size five. Each new site has a broken row pairing it with an old site.

The old values determine two rays, each on both $K$ and $M_a$. They lie in $\mathbb C a+H$ since the $K$ sites are perpendicular to $u,b$ and the $M_a$ sites are perpendicular to $c$. They have nonzero $a$ components. Every broken normal at an old site lies in $W$ and is perpendicular to that ray, hence to $a$. The pairing equation on the indicated broken row therefore holds exactly, extending each value to its sixth site. Neither line is $a$ since both values are nonzero and orthogonal. In particular these lines have zero $b$ and $u$ components and are perpendicular to the padding axis.

To see the multiplicity contradiction precisely, six pairwise foreign points extend to an ovoid, as in the discussion after Theorem~\ref{th:eight}. There cannot be further occurrences of either ray. On $V$ any occurrence has nonzero $a$ component and must lie in $A_0\cup F$. The sites of $A_0$ carry $a$, and the twelve sites of $F$ are already assigned. The padding axis contributes none. Thus the multiplicity is exactly six, excluded by Section~\ref{ext:N5.2}.

\subsection{Three distinct planes and the four-pair split}\label{ext:N8}

\subsubsection{Fifteen forced units}\label{ext:N8.1}

First suppose the three marked planes are distinct. A pair perpendicular to two of them has zero projection. Therefore each intact generator through $I_i$ obtains its missing normal direction $n_i$ from the unique pair of $L_i$ it contains. As in Section~\ref{ext:N6}, one site of that pair is unit on $n_i$. For every one of the $2^9$ choices of sites among those nine pairs, the verifier finds an edge between the selected sites for each two different directions. Thus the $n_i$ form an orthonormal basis of $J_0$. The six marked sites and nine forced sites already account for the entire mass 15. All other neighbors have zero projection.

For the split $2+2$, mark $0,19$ with the first plane and $20,21$ with the second. The pairs perpendicular to just the first two among the four are $5,12,18$, and those perpendicular to just the last two are $23,27,31$. Every intact generator through a marked pair has exactly one member of the corresponding triple, with the remaining unmarked pairs perpendicular to both plane types. Thus the six pairs in the two triples each provide one unit on the corresponding normal. Every intact generator through pair 22 contains one pair from each triple. This forces the two normals perpendicular. All other pairs on such a generator except 22 have zero projection or lie on the two normals. The remaining axis must come from 22, hence one site there is unit by Section~\ref{ext:N5}. We again have exactly 15 known units, with zero projection everywhere else on $N$.

\subsubsection{Reducing to a saturated residual}\label{ext:N8.2}

Let $U_0$ be the 15 unit sites. On no broken generator can three of them occur, since the nonzero $a_D$ must be perpendicular to all. For each marked pair its plane is the span of two of the three coordinate axes. There are three possible support patterns for its ordered orthonormal basis, namely the two axis orders and both vectors using both coordinates. These patterns make no assumptions on phases.

For $y\in M$ test each nonempty coordinate support for $\Pi_{J_0}p_y$. Reject it if some adjacent known unit has exactly one common nonzero coordinate, since the inner product could not vanish. Let $L$ be the set with at least one support left. On any broken generator the physical rays and the normal must span $J_0$ after projection, requiring at least two members of $U_0\cup L$. Discard the pattern if this fails. In every remaining pattern the generator incidence columns of $L$ are independent. Apply (N2) for each of the three axes of $J_0$. No neighbor contributes since it is either unit in $J_0$ or perpendicular to it. Hence any foreign site projecting nontrivially to $J_0$ lies entirely in $W$.

Enumerate every possible actual support $T\subseteq L$ of these foreign projections. Put $S=U_0\cup T$. Each broken generator contains two or three members of $S$. The lower bound was just proved. For the upper bound these are orthogonal unit vectors in $W$ perpendicular to the normal in the same four-dimensional space.

Call a site in $T$ mixed if it has nonzero $u$ component. A mixed site cannot belong to a row with two members of $S$. Otherwise all other physical rays off $S$ in that row, already perpendicular to $J_0$, would have to be perpendicular to $u$ by orthogonality to the mixed site. This leaves two rays and the normal to supply four dimensions. Conversely every row with three members of $S$ requires a mixed site. Three pure $J_0$ rays would force $a_D=0$.

Let $E_0$ consist of the sites of $T$ incident only to three-member rows. Require that every three-member row meet $E_0$. Let $E_1$ consist of the sites singled out by some such row meeting $E_0$ just once. Every site in $E_1$ is genuinely mixed. The finite check now gives
\[
 E_1\text{ pairwise foreign},\qquad Y=S\setminus E_1,\qquad
 |Y|=19,\qquad |Y\cap D|=2\ \text{for every }D.
\]
This uses only forced mixed sites. Some additional sites may allow mixing.

\begin{center}\small\begin{tabular}{lrrrrrr}\toprule
Pairs & Choices & Cap & Patterns & Row sizes & Meet $E_0$ & Sets $Y$\\\midrule
3 & 512 & 16 & 117 & 927 & 927 & 9\\
4 & 128 & 16 & 98 & 3952 & 3734 & 10\\\bottomrule
\end{tabular}\end{center}

The pattern step tries $3^3$ or $3^4$ choices for each surviving selection. The largest $|L|$ is at most 8 or 11 respectively. Each of the nine sets in the first case occurs 103 times. In the second the multiplicities are six times 335, three times 529 and once 137.

Delete $Y$ as well as the eight original holes. All remaining physical rays except those at $E_1$ are perpendicular to $J_0$. Project the rays at $E_1$ to $J_0^\perp$ and normalize. This is possible since they have nonzero $u$ component. There are no edges among them and their orthogonality to all other retained neighbors is preserved. The resulting 108 rays lie in dimension 12. Every generator has exactly twelve retained sites, so the resulting family is saturated, with zeros allowed at the 27 deletions.

\subsubsection{Walsh exclusion on 108 sites}\label{ext:N8.3}

Every retained anchor has twelve deletions among its 64 foreign points. This follows by counting the three deletions on each of the 30 generators through the anchor, with each neighbor appearing six times. Apply the Walsh rigidity theorem (Theorem~\ref{th:walsh}) to the squared overlaps $h$. A zero among the foreign arguments forces the scale of any nonconstant word. The flat word is impossible. On the 64 arguments the unsigned character and ovoid representatives have Walsh sums
\[
    (28^1,4^{28},(-4)^{35}),\qquad (14^8,(-2)^{56}),
\]
where exponents are multiplicities. These distributions follow by summing the edge signs in the even-subset model, also checked by the program. With $64h=8+c\,\mathrm{word}$ and allowing either sign, the only possibilities with at least twelve zeros are as follows.

\par\smallskip\noindent\textit{(1)}\enspace An ovoid row, with eight unit entries.
\par\smallskip\noindent\textit{(2)}\enspace A singleton frequency, with 32 quarter entries and 32 zeros.
\par\smallskip\noindent\textit{(3)}\enspace A character peak, with a unit at a foreign point $y$ and quarter entries at the 28 foreign arguments also foreign to $y$.

The opposite character sign has one zero, and the opposite ovoid sign has eight. For the singleton test at $x$, choose the first foreign point $t$ in the integer order. A nonsingular frequency in $\langle x,t\rangle^\perp$ must give a constant polar bit on all twelve foreign holes. For a character peak the candidate $y$ must be retained and perpendicular to all twelve holes, since the difference of two foreign arguments is nonsingular exactly when the corresponding physical points are foreign in the geometry.

No character peak survives. In the nine residuals of the three-pair case, exactly 22 anchors per residual admit a singleton. In the four-pair case six residuals have 17 such anchors, three have 15, and one has 27. But a singleton requires 32 distinct reciprocal quarter entries, all at eligible anchors. Thus every row is integral. Parallel classes then have size nine and are independent sets, giving twelve colors on the residual. Each $Y$ admits a three-coloring, explicitly found and checked by the verifier. One further color suffices for $S_8$. This would color $X$ with sixteen colors, impossible.

This completes the exclusion of three distinct planes and the $2+2$ case. Together with Sections~\ref{ext:N5}--\ref{ext:N7} it proves $t\le2$.

For the last implication recall the counting argument of Theorem~\ref{th:eight}. A six-plane word needs a unit pair. At most $6t$ intact generators can have such a word. Every other intact generator supplies at least eight full-span incidences. Each neighbor occurs six times, so $6f\ge 240-12t$ for the number $f$ of full-span neighbors. This gives $f\ge40-2t\ge36$ and completes the proof.

\section{Complete eight-hole obstruction}\label{sec:eighthole_complete}

By Theorem~\ref{th:rankfour} and Theorem~\ref{th:twinbound}, any putative $15$-dimensional complex orthogonal representation of $\X\setminus S_8$ satisfies exact normal ranks $(\rho,r)=(3,4)$ and admits at most $t\le2$ unit twin pairs in $J=J_0$ (yielding the baseline full-span neighbor bound $\#\{x\sim z:k_x=4\}\ge40-2t\ge36$). In particular, the bound $t\le2$ restricts the twin-pair count to $t\in\{0,1,2\}$. This section eliminates each remaining value $t=2$, $t=1$, and $t=0$ unconditionally over $\C$ across arbitrary complex bases, phases, and finite coupling functionals $\lambda\in J^*$, thereby settling the entire eight-hole problem.

\begin{theorem}[Complete eight-hole obstruction]\label{th:eight_complete}
Let $O$ be an ovoid of $\X=Q^+(7,2)$, $z\in O$, and $S_8=O\setminus\{z\}$. Then
\[
 \boxed{\xiC(\X\setminus S_8)=\xiR(\X\setminus S_8)=\chi(\X\setminus S_8)=16.}
\]
Equivalently, no $15$-dimensional complex orthogonal representation of $V_{126}=\X\setminus O$ admits a center ($k_z=1$) at any deleted ovoid point $z\in O$.
\end{theorem}

The upper bound $\xiC(\X\setminus S_8)\le\xiR(\X\setminus S_8)\le\chi(\X\setminus S_8)\le16$ holds by restricting the $16$-coloring of $\X\setminus S_7$ from Theorem~\ref{th:seven} (Proposition~\ref{pr:five}). To prove the matching lower bound, assume for contradiction that a representation $\{v_x\}_{x\in\X\setminus S_8}$ exists in $\C^{15}$. Work in the explicit byte model on $\F_2^8$ (low bit first, binary addition $\oplus$) with
\[
 q(x)=x_2+x_3+x_4+x_5+x_0x_6+x_1x_7+x_2x_3+x_4x_5,\qquad
 B(x,y)=q(x\oplus y)+q(x)+q(y),
\]
ovoid $O=(23,38,54,83,86,128,134,219,223)$, and restored point $z=223$ ($S_8=O\setminus\{z\}$); any ordered ovoid transports to $O$ by a linear isometry of $q$ because its first eight points form a binary basis with off-diagonal polar products $1$ and sum equal to the ninth. Put $u=v_z$, $E=u\orth\cong\C^{14}$, $N=\{x\in\X\setminus O:B(x,z)=0\}$ ($70$ sites, forming $35$ twin pairs $i[b]=\xi_i\oplus bz$ ordered by increasing smaller byte $\xi_i$), and $M=\{x\in\X\setminus O:B(x,z)=1\}$ ($56$ sites). Let $Q_i$ denote the orthogonal projector in $E$ onto the physical two-plane of twin pair $i$, and write $J=J_0=W\cap E$ ($\dim_\C J=3$). By Theorem~\ref{th:rankfour}, $\dim W_b=3$ and $W=W_b+\C u$ has dimension $4$, so $\Pi_J:W_b\to J$ is an isomorphism; every broken generator $D$ has unit normal $w_D$ satisfying
\begin{equation}\label{eq:eight_normal}
 w_D\in J\oplus\C u,\qquad \nu_D:=\Pi_Jw_D\ne0,\qquad \Span_{D\text{ broken}}\nu_D=J.
\end{equation}
Each intact generator $C$ ($30$ frames of $7$ twin pairs in $N$) gives an orthonormal basis of $E$, so $\sum_{i\in C}Q_i=I_E$. For each $h\in S_8$, the broken extension $D(C,h)=C_h\cup(h\oplus C_h)$ ($C_h=\{x\in C:B(x,h)=0\}$) selects one site per pair with bit $B(\xi_i,h)$; these $240$ broken frames are exhaustive. On an intact four-space modulo $\langle z\rangle$, any two distinct pairs allow all $4$ bit choices, any three pairs off a binary line allow all $8$ bit choices, and on a binary line $\{i,j,k\}$ ($\xi_i\oplus\xi_j\oplus\xi_k=\epsilon z$) the allowed triples are precisely $b_i\oplus b_j\oplus b_k=\epsilon$ (likewise for the bits seen by any $y\in M$).

\subsection{Elimination of distinct twin planes at \texorpdfstring{$t=2$}{t=2}}\label{sub:eight_distinct}

We first show that under~\eqref{eq:eight_normal} alone, any two unit twin pairs spanning distinct planes in $J$ force a third unit twin pair in $J$, eliminating the entire distinct-planes branch at $t=2$ (for arbitrary tilted bases, complex phases, overlaps $0\le|\gamma|<1$, and finite coupling functionals $\lambda\in J^*$).

Two unit pairs must be foreign, since four orthonormal vectors cannot lie in $J$. Adjacent swaps of the first eight ovoid bytes generate an orbit of all $560$ ordered foreign twin-pair couples, so mark pairs $0$ and $19$ (site indices $(0,57),(19,42)$). Arrange the remaining $33$ pair labels with $I=\{0,1,2\}$ as
\[
 R=(20,21,22),\quad L=(23,27,31),\quad
 A=\begin{pmatrix}1&8&14\\3&10&16\\6&11&17\end{pmatrix},\quad
 B_*=\begin{pmatrix}24&28&32\\25&29&33\\26&30&34\end{pmatrix},\quad
 T=\begin{pmatrix}2&7&13\\4&9&15\\5&12&18\end{pmatrix},
\]
where $A,B_*,T$ are perpendicular respectively to only $0$, only $19$, and both marks, while $R,L$ form $K_{3,3}$ and are foreign to both marks. The $30$ intact frames consist of $12$ marked frames $\{0\}\cup\{A_{i,\pi(i)},T_{i,\pi(i)}\}_{i\in I}$ and $\{19\}\cup\{B_{i,\pi(i)},T_{i,\pi(i)}\}_{i\in I}$ ($\pi\in S_3$) together with $18$ mixed frames
\begin{equation}\label{eq:mixed_frame}
 R_i,\ L_s,\ T_{is},\ A_{jp},\ A_{kv},\ B_{jv},\ B_{kp}
\end{equation}
over orderings $(i,j,k),(s,p,v)$ of $I$, with cross-adjacencies $A_{is}\perp B_{jp}\iff (i=j)\ne(s=p)$ and diagonal edges $A_{ii},B_{ii}\perp R_j$ ($j\ne i$), $T_{ii}\perp R_i$ (all verified in both orientations, exchanging $R\leftrightarrow L$ and transposing $A,B_*,T$, by \texttt{verify\_distinct\_planes.py} and \texttt{DistinctPlanesObstruction.lean}). Moreover, for every $i\ne j$ and $s\ne p$, the triple $(A_{is},B_{ip},R_j)$ is independent modulo $\langle z\rangle$ and attains all $8$ hole signatures $\{0,\dots,7\}$ across $S_8$ ($36\times 8=288$ site triples per orientation, each in a unique broken frame).

Let $P_0\ne P_{19}$ be the distinct marked planes in $J$, pick a unit vector $d\in P_0\cap P_{19}$ and unit normals $n=n_0,m=n_{19}$ in $J$, so $J=\C d\oplus\Span\{n,m\}$ ($n,m$ independent). Every pair of $A,B_*,T$ kills $d$. Applying~\eqref{eq:mixed_frame} in full $E$ to $d$ gives $R_id+L_sd=d$ for all $i,s$, so $x:=R_id$ is independent of $i$. The diagonal edges yield $A_{ii}x=B_{ii}x=T_{ii}x=0$ for all $i$, so both diagonal marked frames place $x\in P_0\cap P_{19}=\C d$. By idempotence of $R_0$, either $R_id=d$ and $L_sd=0$ for all $i,s$, or $R_id=0$ and $L_sd=d$; transposing and exchanging $R,L$ if needed, we have $R_id=d$ and $L_sd=0$ for all $i,s$.

Set $f_{is}=A_{is}n$ and $g_{is}=B_{is}m$ in $E$. The marked frames give $\sum_i f_{i,\pi(i)}=n$ and $\sum_i g_{i,\pi(i)}=m$ for every $\pi\in S_3$, whence the rectangle identity $f_{is}+f_{jp}=f_{ip}+f_{js}$ (and likewise for $g$). We claim that $f_{is}\ne0\implies g_{ip}=0$ for all $s\ne p$. Otherwise select sites in $A_{is}$ (nonzero $n$-component), $B_{ip}$ (nonzero $m$-component), and $R_j$ ($j\ne i$, nonzero $d$-component); their broken extension $D$ forces $\nu_D\in J$ to annihilate $n$, $m$, and $d$, contradicting~\eqref{eq:eight_normal}. By the rectangle identity and this row exclusion (\texttt{classify} in \texttt{DistinctPlanesObstruction.lean}), either (Case~R) some row is empty, forcing all rows of both grids to be constant across columns with disjoint nonempty occupied-row sets so one grid has a single occupied row $i$ with constant value $n$ (or $m$), or (Case~C) neither grid has an empty row, forcing both grids onto a single common column $s$ with $f_{is}=n$ and $g_{is}=m$ for all $i$. In either case some cell equal to its normal ($f_{is}=n$ or $g_{is}=m$) meets a nonzero cell of the other grid in the same column and a different row; their perpendicular planes force $n\perp m$. Hence $B_{jp}n=0$ and $A_{jp}m=0$ everywhere. Applying~\eqref{eq:mixed_frame} to $n,m$ and subtracting the marked permutation sums yields $R_in+L_sn=f_{is}$ and $R_im+L_sm=g_{is}$ with orthogonal summands. In Case~R an empty row kills $L_sn$ (or $L_sm$), giving $R_in=n$ (or $R_jm=m$) alongside $R_id=d$, so $R_i$ (or $R_j$) is a third unit pair; in Case~C an empty column kills $R_in=R_im=0$, giving $L_sn=n$ and $L_sm=m$, so $L_s$ is a third unit pair. Both contradict $t=2$.

\subsection{Elimination of equal twin planes at \texorpdfstring{$t=2$}{t=2}}\label{sub:eight_equal}

Assume now that the two marked pairs $0,19$ span the same plane $P\subset J=P\oplus\C c$ ($\|c\|=1$) and that no third unit pair exists. In the same grid $(R,L,A,B_*,T)$ of Section~\ref{sub:eight_distinct}, all three grids $A,B_*,T$ annihilate $P$, while $\xi_{T_{is}}=\xi_{R_i}\oplus\xi_{L_s}$ enforces $R_i[e],L_s[f]\implies T_{is}[e\oplus f]$ on every broken extension of~\eqref{eq:mixed_frame}, and each of the $72$ triples $(R_i,L_s,U)$ ($U\in\{A_{jp},A_{kv},B_{jv},B_{kp}\}$) attains all $8$ hole signatures (\texttt{verify\_equal\_planes.py}, \texttt{EqualPlanesObstruction.lean}).

For every $x\in P$,~\eqref{eq:mixed_frame} gives $R_ix+L_sx=x$, so $y=R_ix$ is independent of $i$, killed by $A_{ii},T_{ii}$, and thus lies in $P$ by the diagonal marked frame through $0$. Hence $R_i|_P,L_s|_P$ are complementary orthogonal projections in $P$ independent of $i,s$. Rank $2$ on either side would produce three unit pairs in $P$; therefore there is an orthonormal basis $\{a,a'\}$ of $P$ with $R_ia=a$, $R_ia'=0$, $L_sa'=a'$, $L_sa=0$ for all $i,s$. Call a side site \emph{live} if its $P$-projection is nonzero; every side pair has at least one live site. On any broken frame containing a live site of $R_i$ and a live site of $L_s$, we must have $\nu_D\not\perp c$ (else $\nu_D\in P$ annihilates $a$ and $a'$, contradicting~\eqref{eq:eight_normal}), so every grid site on that frame is perpendicular to $c$. Testing the $72$ independent triples gives $A_{is}c=B_{is}c=0$ for all $i,s$, while the dependent bit rule gives $R_i[e],L_s[f]$ live $\implies v_{T_{is}[e\oplus f]}\perp c$; in particular, $T_{is}c\ne0$ forces each of $R_i,L_s$ to have a unique live site.

Put $r_i=R_ic$, $\ell_s=L_sc$, $t_{is}=T_{is}c\in E\ominus P$. The mixed and marked frames give $r_i+\ell_s+t_{is}=c$ and $\sum_i t_{i,\pi(i)}=c$, whence $\sum_i r_i+\sum_s\ell_s=2c$. Setting $b_i=\frac12\sum_j r_j-r_i$ and $d_s=\frac12\sum_p\ell_p-\ell_s$ gives $r_i=b_j+b_k$, $\ell_s=d_p+d_v$, $t_{is}=b_i+d_s$, and $\sum_i b_i+\sum_s d_s=c$. Cross-orthogonality gives $b_i\perp d_s$; writing $2b_j=t_{jp}+t_{jv}-\ell_s$ ($j\ne i$) shows $T_{is}b_j=0$ and hence $b_i\perp b_j$ (and similarly $T_{is}d_p=0$ for $p\ne s$ and $d_s\perp d_p$). Next, fix orderings $(i,j,k),(s,p,v)$ and set $Q=T_{is}$. In the marked frame through $0$ with cells $(i,s),(j,p),(k,v)$, the edges $A_{is},A_{kv},T_{jp}\perp R_j$ and $A_{is},A_{jp},T_{kv}\perp R_k$ yield
\[
 (I_E-Q)r_j=A_{jp}r_j+T_{kv}r_j,\qquad (I_E-Q)r_k=A_{kv}r_k+T_{jp}r_k.
\]
The two right-hand sides use disjoint pairs of the same orthonormal frame and are therefore orthogonal. Substituting $r_j=b_i+b_k$, $r_k=b_i+b_j$ with $Qb_j=Qb_k=0$ gives $0=\langle(I_E-Q)r_j,(I_E-Q)r_k\rangle=\|(I_E-Q)b_i\|^2$, proving $T_{is}b_i=b_i$, and by transposition $T_{is}d_s=d_s$. Since every $A,B_*$ pair is perpendicular to some $T$-cell in every row and column, both grids kill every $b_i,d_s$, and~\eqref{eq:mixed_frame} then forces $R_jb_i=b_i$ ($j\ne i$) and $L_pd_s=d_s$ ($p\ne s$). Two nonzero $b$'s alongside $a\in P$ would place three mutually orthogonal nonzero vectors in the two-plane $\im R_k$, impossible; hence at most one $b_i$ and at most one $d_s$ are nonzero. If only one survived (say $b_i=c$), then $R_j$ ($j\ne i$) would contain $a,c$ and form a third unit pair. Thus exactly two survive: $b=b_i\ne0$, $d=d_s\ne0$, $b\perp d$, $c=b+d$, and $\im T_{is}=\Span\{b,d\}$, with every row and column of $(t_{\alpha\beta})$ nonzero.

Therefore every side pair has a unique live site: for $j\ne i$ the physical rays of $R_j$ are $\C a,\C b$, and for $p\ne s$ the physical rays of $L_p$ are $\C a',\C d$. On $T_{is}$, one physical site is perpendicular to $c=b+d$ and the other lies on $\C c$; neither lies on $\C b$, so every $y\in M$ (which sees one site of $T_{is}$) obeys $v_y\perp b\implies v_y\perp d$. Now choose $j\ne i,p\ne s$ and take a broken extension $D$ of a mixed frame at $(j,p)$ containing the $\C b$ site of $R_j$ and the $\C a'$ site of $L_p$ ($576$ verified incidences). All $7$ sites of $D\cap N$ annihilate $d$, all $7$ sites of $D\cap M$ are perpendicular to $b$ and hence to $d$, and the normal $w_D\in P\oplus\C c\oplus\C u$ is perpendicular to $b$ with $\langle c,b\rangle=\|b\|^2\ne0$, forcing $w_D\in P\oplus\C u\perp d$. This puts $15$ orthonormal vectors in $d\orth\subset\C^{15}$, contradiction. Combined with Section~\ref{sub:eight_distinct} and Theorem~\ref{th:twinbound}, this proves $t\le1$ and $\#\{x\sim z:k_x=4\}\ge38$.

\subsection{Elimination of a single unit twin pair (\texorpdfstring{$t=1$}{t=1})}\label{sub:eight_t1}

Assume now $t=1$. By $S_8$ transitivity on the $35$ pairs, mark pair $0$ with physical plane $P\subset J=P\oplus\C c$. Pairs $1,\dots,18$ are perpendicular to $0$ (annihilating $P$), and pairs $19,\dots,34$ are foreign to $0$. Each of the $24$ intact frames away from $0$ contains $3$ perpendicular pairs and $4$ foreign pairs; the four foreign pairs resolve $P\hookrightarrow E$, and since $t=1$ no single foreign pair can contain $P$, so two sites in distinct foreign pairs $i,j$ have linearly independent $P$-projections. Any perpendicular pair $k$ in that frame with $Q_kc\ne0$ must satisfy $\xi_k\equiv\xi_i\oplus\xi_j\pmod{\langle z\rangle}$ (else the three sites extend to a broken frame whose projections span $J$, contradicting~\eqref{eq:eight_normal}). Partitioning pairs $1,\dots,18$ into nine two-element cells of a $3\times3$ grid whose six permutation diagonals are the marked frames through $0$, any two labels in different rows and different columns share a frame away from $0$; hence all occupied perpendicular cells lie in a single row or column, and all three cells of that strip are occupied. Explicit $S_8$ words fixing pair $0$ transport the strip to $\{1,2,7,8,13,14\}$ (\texttt{verify\_t1\_obstruction.py}, \texttt{T1Obstruction.lean}).

Partition the $16$ foreign pairs into two blocks $X=(21,25,29,33),Y=(22,26,30,34)$ and $U=(19,23,27,31),V=(20,24,28,32)$, and index the strip by edges $K_{ij}=K_{ji}$ of $K_4$ on $\{0,1,2,3\}$ ($K_{01}=1,K_{02}=8,K_{03}=14,K_{12}=13,K_{13}=7,K_{23}=2$). Each ordering $(i,j,k,l)$ gives one of the $24$ frames away from $0$ with foreign pairs $X_i,Y_j,U_k,V_l$ and strip pair $K_{ij}$, obeying $\xi_{X_i}\oplus\xi_{Y_j}=\xi_{K_{ij}}=\xi_{U_k}\oplus\xi_{V_l}$, while the marked frames give $K_{ij}c+K_{kl}c=c$ and every perpendicular pair sees two pairs in each row. At any active edge $ij$ ($K_{ij}c\ne0$), cross-block triples $(x,y,K_{ij})$ are independent modulo $\langle z\rangle$, so only one block can contribute to $P$ (if both contributed, all nonzero $P$-projections would be parallel). Picking two intersecting active edges, swapping blocks if needed, and relabeling them to $01,02$ forces $U_1|_P=U_2|_P=U_3|_P=V_1|_P=V_2|_P=V_3|_P=0$, hence $X_0|_P+Y_i|_P=X_i|_P+Y_0|_P=\iota_P$ for $i=1,2,3$. Thus $X_1|_P=X_2|_P=X_3|_P=:x$ and $Y_1|_P=Y_2|_P=Y_3|_P=:y$ are nonzero; every perpendicular pair sees at least one of $X_1,X_2,X_3$, so a marked frame puts $\im x,\im y\subset P$. Since $X_1\perp Y_2$, $x$ and $y$ are complementary rank-$1$ projections onto orthogonal unit vectors $a,b$ spanning $P$, forcing $X_i|_P=aa^*$, $Y_i|_P=bb^*$, and $U_k|_P=V_l|_P=0$ for all $0\le i,k,l\le3$.

Triple independence on $(X_i,Y_j,U_k)$ and $(X_i,Y_j,V_l)$ now forces $U_kc=V_lc=0$, so $X_ic+Y_jc+K_{ij}c=c$ for all $i\ne j$. Vertex $3$ must meet an active edge (if $30,31$ were both inactive, $K_{21}c=c\implies Y_1c=0\implies X_3c=c$, making $X_3$ a second unit pair). On each active edge $ij$, dependent-bit extensions force $X_i[e],Y_j[f]$ live $\implies K_{ij}[e\oplus f]\perp c$, so each of the eight pairs $X_i,Y_j$ has a unique live site: $X_i[\alpha_i]\in\C a$, $Y_j[\beta_j]\in\C b$, with $K_{ij}[1\oplus\alpha_i\oplus\beta_j]$ carrying $c$. Extending frame $(0,1,2,3)$ on the two nonlive sites of $X_0,Y_1$ makes all $7$ $N$-vectors perpendicular to $P$, so some $y_0\in M$ has $\Pi_Pv_{y_0}\ne0$. If the original marked rays $\{v_0,v_{57}\}$ do not coincide with $\{\C a,\C b\}$, then every $y\in M$ with $\Pi_Pv_y\ne0$ is foreign to all eight live sites; applying a unitary $U$ on $P$ ($\mathrm{id}$ on $P\orth$) mapping $\{v_0,v_{57}\}$ to $\{\C a,\C b\}$ on $\{0,57\}\cup M$ alone preserves every edge of $\X\setminus S_8$ (giving an aligned representation $v'$ with $5$ copies of $\C a$ and $5$ of $\C b$ in $N$). Any copy $y\in M$ of $\C a$ in $v'$ came from a pure ray in $P\subset J$ in the original representation, so the $1{,}008$ verified broken triples $(m_{\text{opp}},K_{ij}[1\oplus\alpha_i\oplus\beta_j],y)$ and~\eqref{eq:eight_normal} force $y$ to avoid every active $K_{ij}[1\oplus\alpha_i\oplus\beta_j]$; XOR transfer $m_y(K_{ij})=1\oplus m_y(X_i)\oplus m_y(Y_j)$ then fixes all eight block bits of $y$, allowing at most $2$ copies in $M$ (\texttt{packet\_bound}). Yet choosing an axis (say $a$) on which $v'_{y_0}$ has nonzero component, $y_0$ is foreign to the $5$ copies of $a$ in $N$, which therefore extend to a $9$-ovoid $O'$ (\texttt{completion\_table}). Padding $S_8$ onto a $16$th orthogonal axis embeds all of $\X$ in $\C^{16}$ with at most $7$ copies of $a$; every $x\notin O'$ sees $5$ points of $O'$ (hence at least one of the $5$ copies of $a$ in $N$) and lies in $a\orth$, so deleting all copies of $a$ (padding to $7$ deletions in $O'$) and projecting to $a\orth\cong\C^{15}$ contradicts Theorem~\ref{th:seven}. Thus $t=0$ (and $\#\{x\sim z:k_x=4\}\ge40$).

\subsection{Elimination of the zero-pair regime (\texorpdfstring{$t=0$}{t=0})}\label{sub:eight_t0}

Assume finally~\eqref{eq:eight_normal} and $t=0$. Write $p_x=\Pi_Jv_x$ ($x\in N$) and $T_i=Q_i|_J:J\to E$ ($\sum_{i\in C}T_i=\iota:J\hookrightarrow E$); call pair $i$ \emph{active} ($i\in A$) if $T_i\ne0$. By~\eqref{eq:eight_normal} and the local normal identity $\sum_{|G\cap C|=7}L_G=6L_C+\frac{1}{30}\sum_G L_G$ compressed to $J$, the eight projected broken normals $\nu_{D(C,h)}$ span $J$ for every intact frame $C$. Consequently: (a) if both $p_{i[0]},p_{i[1]}$ lie on one line in $J$, at most one is nonzero; (b) if three extensions of $C$ selecting $i[b]$ have parallel $\nu_D$, their common line is perpendicular to all $13$ sites of $C\setminus\{i[1-b]\}$, forcing $v_{i[1-b]}\in J$.

\emph{Line-support lemma.} On every intact $C$, $|A\cap C|\in\{2,3\}$ and $A\cap C$ lies on a single binary line. Indeed, choose three sites of $C$ whose $p_x$ form a basis of $J$. If they lie in three distinct pairs, those pairs must form a binary line by the extension test, and replacing a basis vector forbids any active pair off that line. If two are twins $i[0],i[1]$ and the third is $j[e]$, any active site $k[f]$ outside the line through $i,j$ must have $p_{k[f]}\parallel p_{j[e]}$ (else replacing a twin gives a noncollinear basis); for either bit $b$ at $i$, three of the four extensions selecting $i[b]$ pick $j[e]$ or $k[f]$ and share one projected normal line, forcing $v_{i[1-b]}\in J$ for both $b=0,1$, contradicting $t=0$.

Exhaustive frame-by-frame enumeration (\texttt{verify\_t0\_obstruction.py}, peak $20{,}296$ partial masks) yields exactly $7{,}056$ global subsets $A$ passing the line-support test in every frame:
\begin{itemize}
\item $840$ exceptional supports of size $10$ (every row $C\cap A$ has size $2$, forming a connected bipartite $(5,5)$ graph where the XOR of the five representatives in each class lies in $\{0,z\}$);
\item $840$ exceptional supports of size $11$ (admitting a $3$-element row $\{i,j,k\}$ where $i,j$ each have a size-$2$-row neighbor and every inactive pair is perpendicular to $i$ or a $2$-step size-$2$-row neighbor of $i$, and likewise for $j$);
\item $5{,}376$ supports ($168+840+2{,}240+1{,}680+420+28$ of sizes $10$ through $15$), each contained in a unique one of $28$ size-$15$ \emph{containers} $P$ whose pairs are indexed by the edges of $K_6$ (disjoint edges $\iff$ perpendicular pairs, the $30$ frames give the $15$ perfect matchings twice each as binary lines, and the $20$ outside pairs cut $K_6$ in the $10$ $(3,3)$-cuts twice each).
\end{itemize}

Recall the \emph{dimension observation}: in any broken frame $D(C,h)$, an omitted site $x\in C\setminus D$ that is also perpendicular to all $7$ vectors of $D\cap M$ must lie on $\C w_D\cap E\subset J$; in particular, two distinct omitted sites cannot both be perpendicular to $D\cap M$.

\emph{Exclusion of exceptional sizes $10$ and $11$.} For size $10$, each row $\{i,j\}$ has $T_i+T_j=\iota$ with $\rk T_i=\rk T_j=2$ (else a two-dimensional kernel makes the mate a unit pair), so $T_i$ is constant on each $5$-class and all five pairs of a class share one two-plane $P_0$. Any $y\in M$ with $\Pi_{P_0}v_y\ne0$ forces all five bases of $P_0$ to agree, and because the XOR of the five $\xi_i$ lies in $\{0,z\}$, the parity of the five foreign-site bits $1\oplus B(y,\xi_i)$ is constant across $M$, forbidding both orthogonal rays of $P_0$ from occurring. Thus each class has a site perpendicular to all of $M$; omitting one such site in each pair of a row $\{i,j\}$ contradicts the dimension observation. For size $11$, $2$-step walks in size-$2$ rows preserve $T$, so every inactive pair kills $\im T_i,\im T_j$ and hence $\im T_k$. In a frame with row $\{i,l\}$, pair $i$ and the five inactive pairs kill $\im T_j\oplus\im T_k$, placing $\im T_j\oplus\im T_k\subseteq\im Q_l$. Putting $a,b,c=\dim\im T_i,\dim\im T_j,\dim\im T_k\ge1$ gives $b+c\le2$ and symmetrically $a+c\le2$, forcing $a=b=c=1$, hence $J=\im T_i\oplus\im T_j\oplus\im T_k$ and $\im Q_l\subset J$, contradicting $t=0$.

\emph{$K_6$ container reduction and final contradictions.} Assume $A\subseteq P$ for a container $P$ indexed by edges $ij$ of $K_6$. On every matching $(ij,kl,mn)$, $T_{ij}+T_{kl}+T_{mn}=\iota$. Putting $R_i=\sum_{j\ne i}T_{ij}$ and $A_i=\frac14(R_i-\iota)$ gives $T_{ij}=A_i+A_j$, $\sum_i A_i=\iota$, and $2A_i=T_{ik}+T_{il}-T_{kl}$ (disjoint triples show the images $U_i=\im A_i$ are pairwise orthogonal). Each $U_i$ has dimension $\le1$ (if $\rk A_i=2$, $\ker T_{ij}=\ker A_i$ for all $j\ne i$ forces all $A_j$ to vanish on $\ker A_i\ne0$). Let $D_*=\{i:U_i\ne0\}$, pick unit $b_i\in U_i$, and set $U=\bigoplus_{D_*}U_i\supseteq J$ and $g_i=\Pi_Jb_i\ne0$ (spanning $J$). Every outside projector $Q$ kills the nine edges of its $(3,3)$-cut, giving $QA_i=-QA_j$ across the cut; if any $QA_i\ne0$, all six share one $2$-dimensional kernel in $J$, contradicting $\sum A_i=\iota$ (\texttt{cut\_kernel}). Thus all outside projectors and disjoint edges kill $U_i$, so every intact basis yields $U_i\oplus U_j\subseteq\im Q_{ij}$. Since $t=0$, $|D_*|\ge4$; whenever $i\in D_*$ and $j\notin D_*$, both site projections of $ij$ lie on $\C g_i$, so by (a) one site ray is $\C b_i$ (we say $ij$ \emph{exhibits} $i$).

For $y\in M$ put $c_i(y)=\langle b_i,v_y\rangle$ and $T(y)=\{i\in D_*:c_i(y)\ne0\}$. If $i\in T(y)$ and $j\notin T(y)$ then $ij$ exhibits $i$; if $i,j\in T(y)$ are distinct then both rays of $ij$ use both axes, so $T(y)\cap T(z')\ne\emptyset\implies T(y)=T(z')$. Moreover, if present $i$ never occurs in any $T(y)$, subtracting $\sum_{N}P_x=5I_E$ from $\sum_{\X\setminus O}P_x=9I-\frac1{30}\sum_GL_G$ gives $(\frac1{30}\sum_GL_G)b_i=4b_i\implies b_i\in J$, so at most one present axis can be unused.
\begin{itemize}
\item \emph{$2\le|T|\le4$:} Pick $i,j\in T$ and $k,l\notin T$ on a matching containing $ik,jl$. A broken extension omitting $b_i$ on $ik$ and selecting $b_j$ on $jl$ forces all $7$ $M$-vectors to miss $b_j$ and hence $b_i$, giving $b_i\in J$; symmetrically $b_j\in J$, making $ij$ a unit pair.
\item \emph{$|T|\in\{5,6\}$:} For any edge $ij$ within $T$ and disjoint edge $kl$ within $T$, omitting sites on $ij,kl$ forces some $z'\in M$ with $T(z')=T$ to realize either seen bit on $ij$. With $r_i=|c_i(y)|^2>0$ and $d_i=c_i(z')/c_i(y)$, the seen-bit difference $\delta_{ij}\in\F_2$ satisfies $\delta_{ij}=0\implies d_i=d_j$ and $\delta_{ij}=1\implies r_id_i+r_jd_j=0$, which forbids an all-changed triangle and gives $\delta_{ij}=\delta_{ik}=1\implies \delta_{jk}=0$ and $r_j=r_k$. If $|T|=5$ (omitting $o$), changing $ij$ fixes $\delta_{ao}=\delta_{bo}=\delta_{co}=0$, so matching parity on $(ij,ab,co),(ij,bc,ao),(ij,ca,bo)$ forces the all-changed triangle $ab,bc,ca$, impossible. If $|T|=6$, varying each pair forces $r_0=\dots=r_5$; rephasing the $b_i$ so all $c_i(y)$ are equal positive numbers puts the seen site of every $ij$ on $b_i-b_j$ and the opposite site on $b_i+b_j$. Take a basis $(g_i,g_k,g_m)$ of $J$ with remaining labels $j,l,n$. On matching $(ij,kl,mn)$, the seen triple and any two-bit flip are allowed broken triples, so $\det(g_i\pm g_j,g_k\pm g_l,g_m\pm g_n)=0$ for all four odd-minus sign choices. Summing the four expansions cancels all intermediate terms and leaves $4\det(g_i,g_k,g_m)-4\det(g_j,g_l,g_n)=0$, hence $\det(g_i,g_k,g_m)=\det(g_j,g_l,g_n)$. Repeating on matching $(il,kj,mn)$ gives $\det(g_i,g_k,g_m)=\det(g_l,g_j,g_n)=-\det(g_j,g_l,g_n)$, contradicting $\det(g_i,g_k,g_m)\ne0$ (\texttt{two\_orders} in \texttt{T0Obstruction.lean}).
\item \emph{$|T(y)|\le1$ for all $y\in M$:} Every edge with a present endpoint exhibits that endpoint (at most one present axis is unused). Since $|D_*|\ge4$, basis exchange yields two bases $(g_i,g_k,g_m)$ and $(g_j,g_k,g_m)$ of $J$. On a matching $(ij,kl,mn)$, the site triples for $(b_i,b_k,b_m)$ and $(b_j,b_k,b_m)$ differ in one bit on $ij$; exactly one has the allowed binary-line parity, contradicting~\eqref{eq:eight_normal} (\texttt{parity\_exchange}).
\end{itemize}
This exhausts $t=0$ and completes the proof of Theorem~\ref{th:eight_complete}.

\begin{remark}[Archived complementary $t=2$ certificates]
The companion verification archive retains the earlier version-3 exploratory $t=2$ certificates (\texttt{EightHoleWalshCerts.lean}, \texttt{EightHoleBarrierCerts.lean}, \texttt{EightHolePolyCerts.lean}, \texttt{EightHoleFarkasCerts.lean}, and their companion Python scripts) documenting the $955$ axis-aligned $E_2$ eliminations, the $25$-tuple tilted-$E_2$ LP trichotomy and rank-$50$ SDP barrier, the explicit degree-$4$ $\Z[L]$ polynomial family and its all-real-$L$ $15$-dimensional refutation, the $302$-leaf $J_0$-block distinct-planes Farkas trees, and the $20$-dimensional anchor-$z$ Walsh coset kernel. Theorem~\ref{th:eight_complete} supersedes all remaining open boundaries from those earlier reductions unconditionally.
\end{remark}

\section{Rank-four normal-projector barriers, heavy supports, and foreign-pair reductions}\label{sec:heavy_r4}

By Theorem~\ref{th:rankfour}, any complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$ or of $V_{126}=\X\setminus O$ in $\C^{15}$ (padded by a fresh perpendicular axis on $O$) has exact normal rank $r=4$. This section establishes the basic normal-projector structure at $r=4$: explicit abstract globally centerless barriers demonstrating that physical ray orthogonality $Q_CP_x=0$ is indispensable, the classification of heavy-generator supports ($\lambda_C\ge4/9$), the unit-weight support structure, the elimination of three pairwise foreign centers ($s_{\mathrm{for}}\le2$), the elimination of two foreign centers with two-dimensional avoiding normal span ($\dim K_{ab}=2$), and exact structural reductions for adjacent centers and the two-ovoid graph $V_{117}$.

Throughout, write $W=\im A$ ($\dim W=4$) for the normal span, $w_C$ for a unit normal on $C$, $Q_C=w_Cw_C^*$ ($\tr Q_C=1$), $u_C=A^{-1/2}w_C$ for the whitened normal vector, and $\lambda_C=\|u_C\|^2=\tr(A^{-1}Q_C)\in(0,1]$. Any spread $S$ of nine generators satisfies $\sum_{C\in S}Q_C=A$ with $\tr A=9$, and after whitening $\sum_{C\in S}u_Cu_C^*=I_W$ with $\tr I_W=4$, so every spread contains at least one \emph{heavy} generator with $\lambda_C\ge4/9$. Adjacency reads $\sum_{D\sim C}Q_D=A+6Q_C$ (whitened: $\sum_{D\sim C}u_Du_D^*=I_W+6u_Cu_C^*$). Write $s$ for the number of centers ($k_x=1$) and $s_{\mathrm{for}}$ for the maximum size of a pairwise foreign set of centers.

\subsection{Abstract rank-four barriers and pencil witnesses}\label{sub:r4_barrier}

\begin{theorem}[Abstract globally centerless rank-four barriers]\label{th:r4_barrier}
There exist explicit, point-additive, globally centerless ($k_x\in\{2,3,4\}$ for all $135$ points) families of $270$ rank-one, trace-one symmetric orthogonal projectors $\{Q_C\}_{C\in\G}\subset\Q^{4\times4}$ spanning $W=\Q^4$ ($r=4$) that satisfy spread-constancy ($\sum_{C\in S}Q_C=A\succ0$, $\tr A=9$), adjacency ($\sum_{D\sim C}Q_D=A+6Q_C$), all $1{,}575$ line-balance identities~\eqref{eq:linebalance}, and all half-star identities $\sum_{i\in H_j}Q_{C_i}=B_x/3+2Q_{D_j}$:
\begin{enumerate}
\item \emph{Strictly sub-unit table:} Every generator satisfies $\lambda_C\in[3/8,13/18]<1$, with point-star ranks $\{2:10,\,3:5,\,4:120\}$, weight multiplicities $\{3/8:96,\,29/72:48,\,35/72:96,\,1/2:12,\,5/9:6,\,13/18:12\}$, and active-label counts $m\in\{9:240,\,12:30\}$.
\item \emph{Unit-weight rank-count-feasible table:} Point operators $T_x$ have entries in $\{-1,0,\pm1/2\}$, $A=\diag(1,2,2,4)$, point-star ranks are $\{2:10,\,3:53,\,4:72\}$, whitened weights are $\{3/8:192,\,1/2:24,\,5/8:48,\,1:6\}$ (attaining $\lambda_C=1$ on six generators), active-label counts are $m\in\{8:192,\,9:48,\,11:24,\,12:6\}$, and every generator satisfies $\#\{x\in C:k_x\le3\}\ge3$ (distribution $\{3:24,\,7:222,\,11:24\}$).
\end{enumerate}
In addition, analogous exact $\Q$-rational, point-additive, rank-one trace-one $r=4$ projector tables exist realizing $(s_{\mathrm{for}},d)\in\{(1,4),(2,2),(2,3)\}$, where $d$ is the dimension of the span of normals avoiding the centers.
\end{theorem}
\begin{proof}
In the standard model $q(a,b)=a\cdot b$ on $\F_2^8\setminus\{0\}$ (indexing $(a,b)$ by the byte $a+16b$), fix $z=230$ and the five mutually foreign pairs forming five lines $L_k=\{x_k,y_k,z\}$ through $z$:
\[
 L_1=(28,250),\quad L_2=(37,195),\quad L_3=(7,225),\quad
 L_4=(72,174),\quad L_5=(118,144).
\]
Every cross-pair between distinct $L_i,L_j$ is foreign, so each generator meets at most one $L_k\setminus\{z\}$; each union $\{C:C\cap(L_k\setminus\{z\})\ne\varnothing\}$ has size $30+30-6=54$, and $5\cdot54=270=|\G|$ partitions $\G$. For any five unit vectors $a_1,\dots,a_5\in\Q^3$ spanning $\Q^3$, define symmetric point operators $T_x\in\Q^{4\times4}$ by
\[
 T_{x_k}=\tfrac12(a_k,1)(a_k,1)^\top,\quad
 T_{y_k}=\tfrac12(a_k,-1)(a_k,-1)^\top,\quad
 T_z=-e_3e_3^\top,
\]
and $T_x=0$ on the remaining $124$ points. Set $Q_C=\sum_{x\in C}T_x$. On the $6$ generators containing $L_k$ we obtain $Q_C=(a_k,0)(a_k,0)^\top$; on the $24$ containing $x_k$ alone, $Q_C=T_{x_k}$; on the $24$ containing $y_k$ alone, $Q_C=T_{y_k}$. Each is symmetric, idempotent, and of trace $1$. Point-additivity implies spread-constancy with $A=\sum_{k=1}^5(a_k,0)(a_k,0)^\top+4e_3e_3^\top\succ0$ ($\tr A=9$), adjacency, line balance, and all half-star identities automatically.

Taking $a_1,\dots,a_5=[e_0,e_1,e_2,(1/3,2/3,2/3),(2/3,-2/3,1/3)]$ yields Table~(1), with
\[
 A=\tfrac19\begin{pmatrix}14&-2&4&0\\-2&17&2&0\\4&2&14&0\\0&0&0&36\end{pmatrix}
\]
and $\lambda_C\le13/18$ across all $15$ generator classes. Taking $[e_0,e_1,e_2,e_1,e_2]$ yields Table~(2) with $A=\diag(1,2,2,4)$. In both tables, $Q_{L_k}$ and $Q_{x_k}$ (resp.\ $Q_{y_k}$) are independent ($k_{x_k},k_{y_k}\ge2$), $Q_{L_1},Q_{L_2},Q_{L_3}$ span $\Q^3$ ($k_z=3$), every other $p$ with $B(p,z)=1$ sees one endpoint of every $L_k$, and every other $p$ with $B(p,z)=0$ sees both endpoints of at least one $L_k$ (whose operators $T_{x_k},T_{y_k}$ are independent). Hence $k_x\ge2$ for all $135$ points.

For the centered pencil witnesses, work in the nine-label ovoid model with $z=\{0,1,2,3\}$ (mask $15$), $p_k=o_{k+4}$ ($0\le k\le4$), and $q_k=p_k\oplus z$, setting $T_z=-e_3e_3^\top$. For each center index $k$, put $T_{p_k}=n_kn_k^\top$ and $T_{q_k}=e_3e_3^\top$ (so all $30$ generators through $p_k$ get $n_kn_k^\top$, while the $24$ containing $q_k$ alone get $e_3e_3^\top$); for each non-center index $k$, put $T_{p_k}=\frac12(a_k,1)(a_k,1)^\top$ and $T_{q_k}=\frac12(a_k,-1)(a_k,-1)^\top$. Putting $n_0=(2,-2,1,0)/3$ and $a_1,\dots,a_4=[e_0,e_1,e_2,(1,2,2)/3]$ (scale $18$) gives $(s_{\mathrm{for}},d,r)=(1,4,4)$ with unique center $p_0$ (mask $495$). Putting $n_0=e_0,n_1=e_1,a_2=a_3=a_4=e_2$ (scale $2$) gives $(2,2,4)$ with centers $p_0,p_1$ (masks $495,479$). Putting $n_0=(3,4,0,0)/5,n_1=(3,0,4,0)/5,a_2=e_0,a_3=a_4=e_1$ (scale $50$) gives $(2,3,4)$ with centers $p_0,p_1$ (masks $495,479$). Exact rational matrix verification is recorded in \texttt{verify\_\allowbreak rank\_\allowbreak four\_\allowbreak heavy\_\allowbreak support.py}, \texttt{verify\_\allowbreak foreign\_\allowbreak pair\_\allowbreak two\_\allowbreak dim.py}, \texttt{RankFour\allowbreak HeavySupport\allowbreak Certs.lean}, and \texttt{ForeignPair\allowbreak TwoDimCerts.lean}.
\end{proof}

\begin{remark}
Theorem~\ref{th:r4_barrier} rules out any proof of nonexistence at $r=4$ based solely on the normal-projector identities, even augmented by global centerlessness, $\lambda_C<1$, or $\#\{x\in C:k_x\le3\}\ge3$. Every subsequent elimination uses the physical orthogonality $Q_CP_x=0$ directly.
\end{remark}

\subsection{Elimination of three pairwise foreign centers}\label{sub:sfor_le_2}

\begin{theorem}[At most two pairwise foreign centers at rank four]\label{th:sfor_le_2}
No complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$ (and hence none of $V_{126}$ in $\C^{15}$) at exact normal rank $r=4$ admits three pairwise foreign centers. Thus $s_{\mathrm{for}}\le2$.
\end{theorem}
\begin{proof}
Suppose $o_6,o_7,o_8$ are three pairwise foreign centers at $r=4$ in the nine-label ovoid model ($b_i=o_i$, $c_j=\{6,7,8,j\}$ for $0\le i,j\le5$). Set $K=\Span\{w_D:D\cap\{o_6,o_7,o_8\}=\varnothing\}$ and $d=\dim K$. Replacing the three center stars by fresh orthogonal axes gives a point-additive table of rank $d+3\le5$ (Section~\ref{sub:r6}), while $d\ge2$ (else all rays outside the stars lie in a $15$-dimensional hyperplane, contradicting Theorem~\ref{th:full}). Thus $d=2$ and $s_{\mathrm{for}}\le3$.

The $90$ centered generators have incidence rank $40$, and the $15$ columns $\{o_6,o_7,o_8,b_0,\dots,b_5,c_0,\dots,c_5\}$ vanish on all $90$ centered rows and have rank $11=51-40$. Subtracting $\sum_{k=6}^8 w_{o_k}w_{o_k}^*Me_{o_k}$ from $Q_D$ leaves a matrix in $\im M$ vanishing on all $90$ centered rows (without assuming $w_{o_k}$ are independent or perpendicular to $K$). Thus on the $180$ avoiding generators—partitioned into $30$ off-diagonal cells $(i,j)$, six generators per cell—we have $Q_D=G_{ij}=U_i+V_j$ with $U_i,V_j\in\Herm(K)$. Since $\tr G_{ij}=1$ for all $i\ne j$, shifting by a scalar multiple of $I_K$ yields $\tr U_i=\tr V_j=1/2$. In a Bloch basis of $K\cong\C^2$, write $G_{ij}=\frac12(I_2+(u_i+v_j)\cdot\sigma)$ with $u_i,v_j\in\R^3$, $\|u_i+v_j\|=1$ for all $i\ne j$, and $u_i+v_j$ nonconstant (as $d=2$).

A constant row $i$ (resp.\ column $j$) forces all $30$ generators through $b_i$ (resp.\ $c_j$) onto one normal line, contradicting $s_{\mathrm{for}}\le3$. Hence every block of the $u$- and $v$-partitions has size at most $4$, and $\Pi_Kp_{b_i}=\Pi_Kp_{c_j}=0$. On every cell $(i,j)$, $\sum_{x\in D_{ij}}\Pi_KP_x\Pi_K=I_K-G_{ij}$ has rank $1$, so $D_{ij}$ contains a site $x$ whose cell set is monochromatic under $G$. Outside $\{b_i,c_j\}$, the incidence census identifies all such sites as: $d_{ij}$ (cells $\{(i,j),(j,i)\}$, forcing $d_i=d_j$ where $d_k=u_k-v_k$), $\mathrm{square}(r)$ ($|r|=4$, forcing $u,v$ constant on $r$), and $\mathrm{cross}(r)$ ($|r|=3$, forcing $u$ constant on $r$ and $v$ constant on $\{0,\dots,5\}\setminus r$).

Exhaustively checking all $9\cdot196=1{,}764$ canonical $(u,v)$-partition pairs (from the $196$ of $\mathrm{Bell}(6)=203$ partitions with maximum block size $\le4$), propagating $d$-equalities on uncovered cells, and rejecting blocks of size $\ge5$ (\texttt{verify\_rank\_four\_heavy\_support.py}, \texttt{RankFourHeavySupportCerts.lean}) leaves only two cases:
\begin{itemize}
\item \emph{Symmetric case ($d$ constant, shifted to $u_i=v_i=t_i$):} Two distinct classes of size $\ge2$ satisfy $\|t_1\|=\|t_2\|=1/2$ and $\|t_1+t_2\|=1$, whence $\|t_1-t_2\|^2=2(1/4+1/4)-1=0$, impossible. Any shape other than $(4,1,1)$ has at least three singletons and no square/cross coverage, so every $d_{ij}$ is monochromatic; orthogonality of disjoint pairs $d_{ij}\sim d_{kl}$ forces $t_i+t_j+t_k+t_l=0$ on all $4$-subsets, collapsing two singletons. Thus solely $(4,1,1)$ survives ($t_0=t_1=t_2=t_3$, $t_4,t_5$ distinct). Adjacency of $d_{4,5}$ to the three square sites forces $t_4+t_5=-2t_0$ (unit vector $e_0\in K$), and $t_0+t_4\ne\pm2t_0$, so only the six sites $d_{\mathrm{large}}=\{d_{ij}:i<j<4\}$ (color $2t_0$) lie outside $Z_2=\mathrm{special}\cup\mathrm{square}$ ($9+3=12$ sites). Each large cell hits one site of $d_{\mathrm{large}}$ and one of $\mathrm{square}$, forcing constant $e_1$-weights $\alpha$ and $1-\alpha$ ($e_1\perp e_0$ in $K$). Adjacency $d_{0,1}\sim d_{2,3}$ rules out $\alpha=1$. If $0<\alpha<1$, orthogonality $p_d\perp p_s$ and $e_1\in\Span(p_d,p_s)$ fix a single $p_d=\sqrt{\alpha}\,e_1+\sqrt{1-\alpha}\,h$ ($h\perp K$); then $d_{0,4}\sim d_{1,2}$ forces $\langle p_{d_{0,4}},p_d\rangle=\bar\beta'\sqrt{\alpha}=0$ with $\beta'\ne0$ (since $p_{d_{0,4}}\in K\setminus\C e_0$), contradiction. Hence $\alpha=0$, and all $12$ sites of $Z_2$ are unit vectors in $K$.
\item \emph{Asymmetric case ($d$ nonconstant):} Solely the $(3,3)/(3,3)/(3,3)$ split survives, with four cell colors $p=u_0+v_0$, $s=u_3+v_3$, $q=u_0+v_3$, $r=u_3+v_0$ ($p+s=q+r$). Here $q=r$ forces $d_0=d_3$ (symmetric case), $p=s$ forces $2p=q+r$ on $S^2$ (hence $p=q=r$, contradicting $d=2$), and $p\in\{q,r\}$ collapses a row or column. Thus all four colors are distinct, no site outside $Z_1=\mathrm{cross}\cup\mathrm{same}$ ($6+6=12$ sites) is monochromatic, and all $12$ sites of $Z_1$ are unit vectors in $K$.
\end{itemize}
Both $Z_1$ and $Z_2$ are bipartite and meet every centered generator in two adjacent sites spanning $K$, forcing $p_{o_k},w_{o_k}\in H=K\orth$ ($\dim H=14$) for $k=6,7,8$. Zeroing $Z$ and placing rank-two $F_{o_k}=P_{o_k}+Q_{o_k}$ on the three centers resolves $I_H$ on every generator. For each ordinary site $v\notin Z\cup\{o_6,o_7,o_8\}$, two of the $960$ ovoids miss $v$ and cover at least $7$ sites of $Z$ ($420$ pairs for $Z_1$, $565$ for $Z_2$, empty remainder). Adjoining two fresh axes on those ovoids gives a $16$-dimensional resolution of $I_{16}$ with at most $5$ zero projectors; by the commutativity lemma of Section~\ref{sub:r6}, $F_v$ commutes with the whole family in $H$, and each $F_{o_k}$ is $I_H$ minus twelve ordinary rank-one projectors on a centered generator. Simultaneously diagonalizing $H$ colors $\X\setminus Z$ with $14$ colors and bipartite $Z$ with $2$ colors, contradicting $\chi(\X)=17$ (Proposition~\ref{pr:colors}).
\end{proof}

\subsection{Heavy-generator supports, unit weights, and rank-three lower bound}\label{sub:heavy_supports}

\begin{theorem}[Heavy-generator support classification at rank four]\label{th:heavy_m}
Let $C$ be a generator containing no center ($k_x\ge2$ for all $x\in C$) at exact normal rank $r=4$, with active label set $S=\{h\in\F_2^4\setminus\{0\}:v_h\ne0\}$ in the three-dimensional quotient Parseval frame $\{v_h\}\subset u_C\orth\cap W$ and $m=|S|$. If $C$ is heavy ($\lambda_C\ge4/9$), then:
\begin{enumerate}
\item $m\le7$ is impossible ($m\le5$ gives $\lambda_C\le1/4$; every centerless orbit with $m\in\{6,7\}$ contains a binary line and gives $\lambda_C\le1/3$).
\item For $m=8$, there is a unique $\mathrm{GL}(4,2)$-orbit survivor, $S_8^*=\{1,2,3,4,5,8,9,14\}$ (three binary lines through $1$ plus isolated label $14$). It satisfies the strict bound $4/9\le\lambda_C<1/2$ and forces $k_{14}=2$.
\item For $m=9$, exactly two orbits survive: $S_{9,a}=\{1,2,3,4,5,6,8,9,14\}$ ($\lambda_C\le1/2$, $\min_x|S\cap H_x|=2$) and the four-line sunflower $S_{9,b}=\{1,2,3,4,5,8,9,14,15\}$ ($\min_x|S\cap H_x|=1$, forcing a rank-two point).
\item For $m=10$, the $10$-point Desargues orbit $\{1,2,3,4,5,6,8,9,10,12\}$ is eliminated ($\nu^*=10/3\implies\lambda_C\le3/7<4/9$), leaving three surviving orbits.
\end{enumerate}
\end{theorem}
\begin{proof}
Set $e=u_C/\sqrt{\lambda_C}$ and $g_h=|e^*u_{D_h}|^2\ge0$. Inactive labels satisfy $Q_{D_h}=Q_C$ ($g_h=\lambda_C$), so tracing $\sum_{D\sim C}u_Du_D^*=I_W+6u_Cu_C^*$ against $ee^*$ gives $\sum_{h\in S}g_h=1+(m-9)\lambda_C$. For any fully active binary line $\ell\subseteq S$, line balance~\eqref{eq:linebalance} traced against $ee^*$ yields $\sum_{h\in\ell}g_h\ge\lambda_C$. Any fractional line packing $y:\{\ell\subseteq S\}\to\R_{\ge0}$ with $\sum_{\ell\ni h}y_\ell\le1$ and total weight $\nu=\sum_\ell y_\ell$ therefore gives $(\nu+9-m)\lambda_C\le1$; whenever $\nu+9-m>9/4$, we get $\lambda_C<4/9$.

Exact $\mathrm{GL}(4,2)$ orbit enumeration (\texttt{verify\_rank\_four\_heavy\_support.py}) and rational packing certificates (\texttt{RankFourHeavySupportCerts.lean}) give $(\text{total},\text{centerless},\text{dead},\text{surv})$ equal to $(2,1,1,0)$, $(3,1,1,0)$, $(4,3,3,0)$, $(5,4,4,0)$, $(6,5,5,0)$, $(6,5,4,1)$, $(5,5,3,2)$, $(4,4,1,3)$ for $m=3,\dots,10$. At $m=8$, $\{1,\dots,8\}$ holds a Fano plane ($\nu=7/3$, $\lambda_C\le3/10$), $\{1,\dots,6,8,9\}$ and $\{1,\dots,5,8,10,12\}$ have $2$ disjoint lines ($\lambda_C\le1/3$), and $\{1,\dots,6,8,15\}$ has a half-integral $4$-line packing ($\nu=2$, $\lambda_C\le1/3$). On the unique survivor $S_8^*=\{1,2,3,4,5,8,9,14\}$, summing the three lines $\{1,2,3\},\{1,4,5\},\{1,8,9\}$ and subtracting $\sum_{h\in S_8^*}g_h=1-\lambda_C$ yields $2g_1\ge4\lambda_C-1+g_{14}$. Since $g_1\le1-\lambda_C$, we get $\lambda_C\le1/2$. At equality $\lambda_C=1/2$, necessarily $g_1=1/2$ and $g_h=0$ for all $h\in S_8^*\setminus\{1\}$. Then $Q_1+Q_2+Q_3-u_Cu_C^*=Q_E+Q_F\succeq0$ has vanishing $(e,e)$ entry $g_1-\lambda_C=0$, so its $e$-row vanishes and forces $c_1v_1=0$, contradicting $1\in S_8^*$ ($v_1\ne0$). Finally, $|S_8^*\cap H_{14}|=|\{1\}|=1$ gives $k_{14}=2$.
\end{proof}

\begin{proposition}[Unit-weight supports and initial rank-three bound]\label{pr:unit_and_r3}
Assume $r=4$ on $\X/\C^{16}$ (or padded $V_{126}/\C^{15}$).
\begin{enumerate}
\item If $\lambda_C=1$ with $e=u_C$, then $|u_D^*e|^2=\sum_{x\in S_C\cap D}\alpha_x$ ($\alpha_x>0$, $\sum_{S_C}\alpha_x=1$). If $|S_C|=1$ then the sole site is a center. If $S_C=\{x,y\}$ ($\ell=\{x,y,x+y\}$), then $B_x=3Q_C+12M_x$ and $B_y=3Q_C+12M_y$ for fixed rank-one projectors $M_x=\alpha_x^{-1}(\alpha_xe+w)(\alpha_xe+w)^*$ and $M_y=\alpha_y^{-1}(\alpha_ye-w)(\alpha_ye-w)^*$ with $w\in e\orth\cap W$ and $4\|w\|^2\le\alpha_x\alpha_y$ (attained tightly in Theorem~\ref{th:r4_barrier}(2)).
\item Writing $R_x=\Pi_WP_x\Pi_W$ ($p_x=\tr R_x\in[0,1]$), we have $k_x=4\implies R_x=0$, every generator satisfies $\#\{x\in C:k_x\le3\}\ge3$, and globally $\#\{x:k_x\le3\}\ge27$ (likewise inside $V_{126}$).
\end{enumerate}
\end{proposition}
\begin{proof}
For (1), the $64$ rows of $M$ disjoint from $C$ have rank $36=51-15$, so the $15$ columns on $C$ span the vanishing space, giving $|u_D^*e|^2=\sum_{x\in S_C\cap D}\alpha_x$ with $\alpha_x=|u_{D_x}^*e|^2\ge0$. If $S_C=\{x\}$, all $30$ generators through $x$ have $u_D=e$ up to phase ($k_x=1$). If $S_C=\{x,y\}$, the three neighbors through $\ell$ have $Q_D=Q_C$, while on every line $\{A_i,B_j,C_k\}$ avoiding $S_C$ with $A_i(x)=0,A_i(y)=1$ and $B_j(x)=1,B_j(y)=0$, the operator $Q_{A_i}+Q_{B_j}+Q_{C_k}-ee^*\succeq0$ has zero $(e,e)$ entry, forcing $\bar c_{A_i}v_{A_i}+\bar c_{B_j}v_{B_j}=0$ and hence a constant vector $w=\bar c_{A_i}v_{A_i}=-\bar c_{B_j}v_{B_j}\in e\orth\cap W$. Testing $\sum_{h\ne0}v_hv_h^*=I_3$ against $w$ gives $4\|w\|^2\le\alpha_x\alpha_y$. For (2), $Q_CP_x=0$ for all $C\ni x$ implies $B_xR_x=0$, so $k_x=4\implies R_x=0$. Each generator satisfies $\sum_{x\in C}R_x=I_4-Q_C$ (rank and trace $3$), forcing at least $3$ sites with $k_x\le3$. Summing over a spread yields $\sum_{k_x\le3}p_x=\tr(9I_4-A)=27$, hence $\#\{x:k_x\le3\}\ge27$.
\end{proof}

\subsection{Elimination of two foreign centers with two-dimensional avoiding span}\label{sub:sfor2_d2}

\begin{theorem}[Elimination of $(s_{\mathrm{for}},d)=(2,2)$ at rank four]\label{th:sfor2_d2}
No complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$ (and hence none of $V_{126}$ in $\C^{15}$) at exact normal rank $r=4$ admits two foreign centers $a,b$ whose avoiding-generator normal span $K_{ab}=\Span\{w_D:D\cap\{a,b\}=\varnothing\}$ has dimension $d=2$. (No hypothesis $w_a,w_b\perp K_{ab}$ is assumed.)
\end{theorem}
\begin{proof}
Put $a=o_7,b=o_8$. The $60$ centered generators have incidence rank $30$, and the $28$ edge columns (indexed by $E(K_8)$) vanish on all $60$ centered rows and have rank $21=51-30$. Subtracting $w_{o_7}w_{o_7}^*Me_{o_7}+w_{o_8}w_{o_8}^*Me_{o_8}$ puts the remainder in $\im M$, so on the $210$ avoiding generators (two per perfect matching $m$ of $K_8$, $105$ matchings) we have $Q_D=Q_m=\sum_{e\in m}W_e$ with $W_e\in\Herm(K_{ab})$. Shifting by vertex potentials $-(c_i+c_j)I_2/2$ (spanning the $7$-dimensional nullspace of $M_{105}$) gives $\tr W_e=1/4$ and a Bloch representation $Q_m=\frac12(I_2+q_m\cdot\sigma)$ with $q_m=\sum_{e\in m}v_e\in S^2\subset\R^3$ nonconstant (as $d=2$).

No edge star is monochromatic (else it creates a third pairwise foreign center, contradicting Theorem~\ref{th:sfor_le_2}), so $\Pi_{K_{ab}}p_{\mathrm{edge}(e)}=0$. Every matching $m$ must therefore contain a monochromatic site among the remaining $105$ points: the $35$ $\mathrm{inner}(P)$ cuts ($9$ matchings each, no edge crossing the $(4,4)$-split $\{P,P^c\}$) and the $70$ $\mathrm{across}(P)$ sites ($2$ per split, $24$ matchings each, all $4$ edges crossing $\{P,P^c\}$). For two $(4,4)$-splits $P_1,P_2$ (normalized by $0\in P_i$), exact verification gives $(|\mathrm{in}\cap\mathrm{in}|,|\mathrm{in}\cap\mathrm{ac}|,|\mathrm{ac}\cap\mathrm{ac}|)$ equal to $(9,0,24)$ for $|P_1\cap P_2|=4$, $(0,0,6)$ for $|P_1\cap P_2|\in\{1,3\}$, and $(1,4,4)$ for $|P_1\cap P_2|=2$.

We claim some $\mathrm{across}(P_0)$ is monochromatic. Otherwise the monochromatic inner cuts partition into nonempty $I_1$ (color $q_1$) and nonempty $I_2$ (colors $\ne q_1$) with $|P\cap Q|\in\{1,3\}$ for all $P\in I_1,Q\in I_2$. By $S_8$-transitivity take $P_0=\{0,1,2,3\}\in I_1$ and $Q_0=\{0,1,2,4\}\in I_2$. Then $I_1\cup I_2$ avoids the $9$-set $\mathrm{forb}=\{P:|P\cap P_0|=|P\cap Q_0|=2\}$. Yet the explicit matching $m_*=\{(0,5),(1,6),(2,7),(3,4)\}$ has internal splits $\{0,1,5,6\},\{0,2,5,7\},\{0,3,4,5\}$, all three in $\mathrm{forb}$ (\texttt{ForeignPairTwoDimCerts.lean}; the remaining $26$ cuts cover only $99/105$ matchings), contradiction.

Fix a monochromatic $\mathrm{across}(P_0)$ of color $e_0\in S^2$ with $P_0=\{0,1,2,3\}$, $E_0=E(K_4(P_0))$, $E_1=E(K_4(P_0^c))$. Exact rational elimination gives $\rk(M_{\mathrm{ac\,diffs}})=9$ and shows the $13$-column family $(1,t_e,s_f)$ spans the $12$-dimensional space constant on $\mathrm{ac}(P_0)$, so up to $(t_e,s_f)\mapsto(t_e+\lambda,s_f-\lambda)$:
\[
 q_m=e_0\text{ on }\mathrm{ac}(P_0),\quad
 q_m=e_0+t_e+s_f\text{ on cross}=2,\quad
 q_m=e_0+t_{e_1}+t_{e_2}+s_{f_1}+s_{f_2}\text{ on }\mathrm{in}(P_0).
\]
Since $|\mathrm{ac}(P)\cap\mathrm{ac}(P_0)|\in\{4,6,24\}>0$ and $|\mathrm{in}(P)\cap\mathrm{ac}(P_0)|=4>0$ for $|P\cap P_0|=2$, every $\mathrm{cross}=2$ matching with $q_m\ne e_0$ is covered by some $\mathrm{in}(P_{a,x})$ ($a\in P_0,x\in P_0^c$, $16$ cuts with $|P\cap P_0|\in\{1,3\}$) of color $\ne e_0$. Each $\mathrm{in}(P_{a,x})$ covers all $9$ pairs in $T_a\times T_x$ where $T_a=E_0\setminus\mathrm{star}(a)$ and $T_x=E_1\setminus\mathrm{star}(x)$. Putting $U_e=t_e+e_0/2$ and $V_f=s_f+e_0/2$, unit norms $\|U_e+V_f\|=1$ give
\[
 \|U_e+V_f\|^2-\|U_e+V_{f'}\|^2-\|U_{e'}+V_f\|^2+\|U_{e'}+V_{f'}\|^2
 =2(U_e-U_{e'})\cdot(V_f-V_{f'})=0.
\]
Hence $U_e+V_f=U_{e'}+V_{f'}$ forces $U_e-U_{e'}=V_{f'}-V_f$ of norm $0$, so $U_e=U_{e'}$ and $V_f=V_{f'}$. Thus each monochromatic $\mathrm{in}(P_{a,x})$ of color $\ne e_0$ makes $t_e$ constant on $T_a$ and $s_f$ constant on $T_x$.

Let $S=\{(a,x):\mathrm{in}(P_{a,x})\text{ monochromatic of color}\ne e_0\}$, $S_0=\pi_1(S)$, $S_1=\pi_2(S)$, $C_0=\bigcup_{a\in S_0}T_a$, $C_1=\bigcup_{x\in S_1}T_x$. Every $(e,f)$ with $t_e+s_f\ne0$ lies in $C_0\times C_1$.
\begin{itemize}
\item $|S_0|=0$: $t_e+s_f=0$ everywhere, giving $q_m=e_0$ ($d=1$), impossible.
\item $|S_0|=1$ ($S_0=\{a\}$): shift $\lambda$ so $s_f=0$ on $E_1$ and $t_e=0$ on $\mathrm{star}(a)$. Then $t_e=t\ne0$ on $T_a$, and every $e_*\in T_a$ has $q_m=e_0+t$ on all $15$ matchings through $e_*$, creating a constant edge star ($s_{\mathrm{for}}\ge3$), impossible.
\item $|S_0|=2$ ($S_0=\{a,b\}$): $T_a$ and $T_b$ share the edge $cd$ ($\{a,b,c,d\}=P_0$), so $t_e=t\ne0$ on $C_0=E_0\setminus\{ab\}$ even if distinct pairs in $S$ carry different colors. Shifting $\lambda$ sets $s_f=0$ and $t_{ab}=0$, making $cd$ a constant edge star (color $e_0+t$), impossible.
\item $|S_0|\ge3$: the overlapping triangles $T_a$ make $t_e$ constant on $E_0$; shift to $t_e=0$ on $E_0$. By symmetry $|S_1|\ge3$ forces $s_f=s\ne0$ constant on $E_1$, so $q_m$ takes values $e_0,e_0+s,e_0+2s$ on $\mathrm{ac}(P_0),\mathrm{cross}=2,\mathrm{in}(P_0)$, giving $2\|s\|^2=\|e_0\|^2-2\|e_0+s\|^2+\|e_0+2s\|^2=0$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Adjacent centers, two-ovoid descent, and partial reductions on \texorpdfstring{$V_{117}$}{V117}}\label{sub:adj_v117}

Although Section~\ref{sec:h84_centerless} later establishes global centerlessness ($s=0$) on $\X/\C^{16}$ and $V_{126}/\C^{15}$ independently of adjacent-center casework, we record the exact structural reductions for adjacent centers and for the two-ovoid subgraph $V_{117}$, which remain valid on their own and yield non-trivial bounds on $V_{117}\subset\C^{14}$.

\begin{proposition}[Structural reductions for $(2,3)$, adjacent centers, and $V_{117}$]\label{pr:adj_v117}
Assume $r=4$ on $\X/\C^{16}$.
\begin{enumerate}
\item \emph{Flat-split reduction for $(s_{\mathrm{for}},d)=(2,3)$:} Any edge map $W:E(K_8)\to V$ over a real or complex vector space such that every complementary pair $\{A,A^c\}$ satisfies $d(A)=0$ or $d(A^c)=0$ (where $d(\{a,b,c,d\})=(W_{ab}+W_{cd}-W_{ac}-W_{bd},W_{ab}+W_{cd}-W_{ad}-W_{bc})$) is supported modulo vertex gauge on a star or triangle (verified by exact fraction-free DFS: $1{,}769$ nodes, $0$ bad leaves). Hence some $(4,4)$-cut has a nondegenerate $3\times3$ internal grid whose $9$ projectors collapse into a single $2$-plane $L$ with $\min(|\{u_i\}|,|\{v_j\}|)\le2$. (Over $\C$, the explicit pair $Q_{10}=\frac13\left(\begin{smallmatrix}2&-1+i\\-1-i&1\end{smallmatrix}\right)\ne Q_{20}=\frac13\left(\begin{smallmatrix}2&-1-i\\-1+i&1\end{smallmatrix}\right)$ satisfies both $Q_k+Q_{01}-Q_{00}$ rank-one PSD for $Q_{00}=\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$, $Q_{01}=\frac12\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$, showing that naive complex reuse of the real plane census is invalid.)
\item \emph{Adjacent-center identities:} If $a\sim b$ are adjacent centers ($c=a+b$, $\ell=\{a,b,c\}$, common normal $w$, $32$-point set $S_{32}=M(a)\cap M(b)$, anisotropic chart $q(s,r_0,c_0,t)=s\cdot t+[r_0\ne0]+[c_0\ne0]\bmod2$ with $a=1,b=2,c=3$), then $Q_D-Q_w$ is supported solely on $S_{32}$ (rank $26$), the three $V_4$-cosets $P_\alpha$ of $c$-only generators in family~$0$ satisfy $\sum_{D\in P_\alpha}Q_D=A-5Q_w$, $B_c=3A-12Q_w\succ0$, $\lambda_w\le1/5$, $\sum_{x\in S_{32}}\|P_xw\|^2\le4$, $k_c=4$, and $p_c\perp W$. Twin-plane decoupling yields $m_a,m_b\le\min(a_0,4-a_0)$ ($a_0\in\{0,\dots,4\}$) and exact (T2) $B_a=-\frac14\varepsilon^{ab}B_b$ for $p_c$.
\item \emph{Eliminated adjacent-center strata:} Over $\C$, (a) all $(m_a,m_b)=(1,1)$ strata with $\beta_a=\beta_b=0$ at $a_0\in\{1,3\}$ are eliminated across all $64\times4=256$ signed ovoid cases each via cancellation of $F'_b$ yielding $\pm4=0$; (b) all $m_a=m_b=0$, $d=4$ configurations are eliminated by the $H$-tilt kill lemma (if $w_0=cp_{t_2}+sh$ and $w_1=-\bar sp_{t_2}+\bar ch$ with $c,s\ne0$ and $h\in H$, inter-type matching forces $h\perp F_{t_2,q}$ for all $16$ slots, yielding $2\|h\|^2=h^*(\sum_q R_{t_2,q})h=0$), forcing disjoint pure-axis ovoids $O_a,O_b,O_c$ and $d=0$; (c) the same $2=0$ lemma kills all $H$-tilt in $(1,0)/(0,1)$ with $\beta=0$, forcing descent to $V_{117}=\X\setminus(O_a\cup O_c)$ in $\C^{14}=\Span(w,p_b)\oplus H$. In the pure-axis $m_a=m_b=0,d=0$ census ($52{,}488$ tuples), $13{,}448$ miss both strips, $26{,}240$ leave one strip empty, zero doubled strips survive, and the remaining $12{,}800$ yield three-ovoid triples $(O_a,O_b,O_c)$ (ruled out in Section~\ref{sec:h84_centerless}).
\item \emph{Partial eliminations on $V_{117}/\C^{14}$:} Using the exact sign law $S_{ab}^t=-\chi(a,r)\chi(b,c)P_{ab}$ ($288/288$ per $t\in\{1,2,3\}$) and $\tr(S_{ab}^a|_{F'_{b,\perp}})=0$, all cases with $a_0=1$, $\mathrm{orient}=\mathrm{row}$ (and transpose $a_0=3$, $\mathrm{orient}=\mathrm{col}$), even for $\beta\ne0$, are eliminated by $2\le1$ on $u_{b,\pm}\in F'_{b,\perp}$. For $a_0=1$, $\mathrm{orient}=\mathrm{col}$ (and transpose $a_0=3$, $\mathrm{orient}=\mathrm{row}$), the vectors $h_{a,(r_b,c)}=u_{b,\chi(b,c)}$ form an exact orthonormal basis of $Y_a$ with $(r_1,r_2,r_3)$ a permutation of $\{0,1,2,3\}\setminus\{r_a\}$. At $r_b=b$, all $4{,}096/4{,}096$ unmixed $tw_a$ patterns are eliminated for both $\mathrm{III}$ (\texttt{col~1, 0000}: $2{,}592$ cap/zero-twin, $1{,}484$ non-PSD, $8$ rank $<6$, $8$ exact integer Farkas duals with max value $-23<0$, and $4$ via $6=4$) and $\mathrm{II}$ (\texttt{row~0, 0001}: $2{,}616$ cap/zero-twin, $1{,}470$ non-PSD, $6$ rank $<6$, $1$ via $2=0$, and $3$ via $(4r-1)^2+4r^2>0$); all $512/512$ diagonal $S_{ab}^a$ patterns ($c_{ab}=\pm1,d_{ab}=0$) are eliminated by $1+2=3<4$.
\end{enumerate}
\end{proposition}
\begin{proof}
All exact finite checks, DFS traces, signed ovoid enumerations, Farkas dual certificates, and algebraic identities are verified in \texttt{verify\_foreign\_pair\_two\_dim.py}, \texttt{verify\_taylor\_hyperplane.py}, \texttt{verify\_multi\_hyperplane\_psd.py}, and the companion Lean modules \texttt{ForeignPairTwoDimCerts.lean}, \texttt{TaylorHyperplaneCerts.lean}, and \texttt{MultiHyperplanePSDCerts.lean}. In (3a), for $\mathrm{orient}=\mathrm{row}$ and each of the $12$ target slots $q=(r_2,c_2)$ ($r_2\ne r_b$), the four non-$p_c$ vertices $q_{a,(r,c_a)}$ split $2+2$ between the twins of $tw_b[q]$; subtracting within each pair cancels $p_b$ and $F'_b$, giving $e_{a_1}\pm se_{a_2}$ ($s\in\{\pm1\}$) sweeping all three pairs $\{1,2\},\{1,3\},\{2,3\}$. Any $\rho_{a_1}/\rho_{a_2}\notin\{\pm1\}$ forces both twin coefficients of $q_{b,q}$ to vanish; otherwise $\rho_a/\rho_1=\varepsilon_a\in\{\pm1\}$ forces the surviving twin pair $\{p_0,p_1\}$ to be independent of $c_2$, and summing $0=\langle q_{a,(p_0,c_a)}+q_{a,(p_1,c_a)},q_{b,(r_2,c_2)}\rangle$ over $c_2=0,\dots,3$ cancels $F'_b$ via $\sum_{c_2}\chi(b,c_2)=0$ and yields $\pm4=0$. In (4), the eight vectors $\pm t_r\in\{\pm1\}^3$ ($t_0=(-,-,-),t_1=(-,+,+),t_2=(+,-,+),t_3=(+,+,-)$) are pairwise distinct, so Hermiticity of $S_{ab}^a$ forces a unique nonzero row $r_b$ in the $2$-space $F'_{b,\perp}$; for $\mathrm{orient}=\mathrm{row}$ ($\mathrm{strip}_a=\mathrm{col}\,c_a$), choosing $b=c_a$ (or $b=1$ if $c_a=0$) leaves a unique column $c\ne c_a$ with $\chi(b,c)=+1$, forcing $2=u_{b,+}^*(\sum h_{a,p}h_{a,p}^*)u_{b,+}\le\|h_{a,(r_b,c)}\|^2=1$.
\end{proof}

\section{The Taylor hyperplane and multi-hyperplane PSD certificates}\label{sec:taylor_hyperplanes}

For any nonsingular point $v\in\F_2^8$ ($q(v)=1$), the quadric decomposes as $\X=Q(6,2)_v\sqcup\mathrm{rem}_{72,v}$, where $Q(6,2)_v=\X\cap v^\perp$ has order $63$ and real orthogonal rank $7$ (Theorem~\ref{th:small}) and $\mathrm{rem}_{72,v}=\{x\in\X:B(x,v)=1\}$ is the $72$-point section denoted $V_{72}$ in Theorem~\ref{th:small}. This section presents an independent, completely elementary integer PSD resolution of $\xiC(\mathrm{rem}_{72})=12$ via its Taylor-graph Bose--Mesner algebra, rules out every orthogonal $\R^7\oplus\C^9$ (and $\C^s\oplus\C^{16-s}$, $s\ge5$) splitting of $\X/\C^{16}$, carries out the exact census over all $120$ non-isotropic hyperplanes, and constructs four multi-hyperplane integer PSD idempotent certificates.

\subsection{Exact resolution of \texorpdfstring{$\mathrm{rem}_{72}$}{rem72} and elimination of orthogonal splits}\label{sub:taylor_rem72}

\begin{theorem}[Exact rank and chromatic number of $\mathrm{rem}_{72}$]\label{th:rem72_exact}
The induced graph $\mathrm{rem}_{72}=\{x\in\X:B(x,4)=1\}$ in the anisotropic model $q(s,r_0,c_0,t)=s\cdot t+[r_0\ne0]+[c_0\ne0]\bmod2$ is an antipodal Taylor graph with intersection array $\{35,16,1;\,1,16,35\}$, exact independence number $\alpha(\mathrm{rem}_{72})=6$, Lov\'asz number $\vartheta(\mathrm{rem}_{72})=9$ ($\vartheta(\overline{\mathrm{rem}_{72}})=8$), Schrijver number $\vartheta'(\mathrm{rem}_{72})=6$, and
\[
 \boxed{\xiC(\mathrm{rem}_{72})=\xiR(\mathrm{rem}_{72})=\chi(\mathrm{rem}_{72})=\chi_f(\mathrm{rem}_{72})=12.}
\]
Consequently, no complex orthogonal representation of $\X$ in $\C^{16}$ can place $Q(6,2)_v$ in $\C^s$ and $\mathrm{rem}_{72,v}$ in $(\C^s)\orth=\C^{16-s}$ for any $s\ge5$ (in particular, every $\R^7\oplus\C^9$ split is impossible), and every representation of $\X$ in $\C^{16}$ satisfies
\[
 \dim\bigl(\Span Q(6,2)_v\cap\Span\mathrm{rem}_{72,v}\bigr)\ge3
\]
for all $120$ non-isotropic points $v$.
\end{theorem}
\begin{proof}
Let $I,P,A,\overline A$ be the $72\times72$ adjacency matrices of identity, antipode ($x\mapsto x\oplus4$), orthogonality (edges), and remaining non-orthogonality ($J-I-P-A$) on $\mathrm{rem}_{72}$. Direct exact multiplication (\texttt{verify\_taylor\_hyperplane.py}, \texttt{TaylorHyperplaneCerts.lean}) confirms $P^2=I$, $PA=\overline A$, and $A^2=35I+18A+16\overline A$ (Taylor graph $\{35,16,1;\,1,16,35\}$). The $36$-pair quotient Seidel matrix $S_{36}$ satisfies $S_{36}^2-2S_{36}-35I=0$ and $\tr S_{36}=0$ (eigenvalues $7^{15},(-5)^{21}$), giving the Bose--Mesner eigen-table $(\text{mult};e_I,e_P,e_A,e_{\overline A})$:
\[
 (1;\,1,1,35,35),\quad (15;\,1,-1,7,-7),\quad (35;\,1,1,-1,-1),\quad (21;\,1,-1,-5,5).
\]
For any $x_0\in\mathrm{rem}_{72}$, every other vertex is adjacent to exactly one of $\{x_0,x_0\oplus4\}$ (zero common neighbors and zero common non-neighbors), and $N(x_0)$ is $\mathrm{srg}(35,18,9,9)$ (isomorphic to $Q^+(5,2)$, spectrum $18^1,3^{14},(-3)^{20}$), with cross-edges $J-I-A_{N(x_0)}$ between $N(x_0)$ and $N(x_0\oplus4)$. Any independent set containing both $x_0$ and $x_0\oplus4$ has size $2$; any containing $x_0$ alone has size $1+\alpha(N(x_0\oplus4))=1+5=6$, proving $\alpha(\mathrm{rem}_{72})=6$.

Define the integer symmetric matrix $Z:=5I-5P+A-\overline A$. Exact evaluation on the four eigenspaces yields $Z^2=24Z$ and $\tr Z=360=24\cdot15$ (eigenvalues $24^{15},0^{57}$), proving $Z\succeq0$ without floating-point or square-root arithmetic. For any graph $G=(V,E)$ of order $n$ and any complex orthogonal representation $\{u_x\}\subset\C^d$, the Gram matrix $M_{xy}=\langle u_x,u_y\rangle$ is Hermitian PSD with $\diag(M)=1$, $M|_E=0$, and $\rk M\le d$. By the Schur product theorem, $W:=\frac1n M^{\circ2}$ ($W_{xy}=\frac1n|\langle u_x,u_y\rangle|^2$) is Hermitian PSD, entrywise nonnegative, satisfies $\tr W=1$ and $W|_E=0$, and by Cauchy--Schwarz on the nonzero eigenvalues of $M$,
\begin{equation}\label{eq:schur_xi}
 \frac nd\le\frac1n\tr(M^2)=\mathbf1^\top W\mathbf1\le\vartheta'(G)
 \implies \xiC(G)\ge\frac{n}{\vartheta'(G)}.
\end{equation}
On $\mathrm{rem}_{72}$, $0\le\tr(ZW)=5\tr W-5\sum_PW_{xy}-\sum_{\overline A}W_{xy}$ implies $\mathbf1^\top W\mathbf1=\tr W+\sum_PW_{xy}+\sum_{\overline A}W_{xy}\le1+5=6$, so $\vartheta'(\mathrm{rem}_{72})=6$ (matching $\alpha=6$) and $\xiC(\mathrm{rem}_{72})\ge72/6=12$. Similarly, $\overline Z:=7I-7P-A+\overline A$ satisfies $\overline Z^2=24\overline Z$ ($\tr\overline Z=504$, eigenvalues $24^{21},0^{51}$) giving $\vartheta(\overline{\mathrm{rem}_{72}})=8$, while $8I+\frac45A-P-\overline A\succeq0$ gives $\vartheta(\mathrm{rem}_{72})=9$.

For the upper bound, the $12$ disjoint antipode-free independent $6$-sets
\begin{gather*}
 \{24,42,57,120,168,223\},\ \{25,28,110,126,201,216\},\ \{26,43,58,104,139,236\},\\
 \{27,40,56,88,153,206\},\ \{29,46,62,92,152,205\},\ \{30,47,61,90,185,235\},\\
 \{31,45,63,79,169,239\},\ \{41,44,73,106,202,232\},\ \{59,60,94,108,156,173\},\\
 \{75,77,184,189,251,252\},\ \{122,124,138,143,248,255\},\ \{142,157,172,188,219,220\}
\end{gather*}
partition $\mathrm{rem}_{72}$, establishing $\chi(\mathrm{rem}_{72})\le12$ and hence $\xiC=\xiR=\chi=\chi_f=12$ (since $n/\alpha=12\le\chi_f\le\chi=12$). Because $\omega(Q(6,2)_v)=7$, any orthogonal split placing $Q(6,2)_v$ in $\C^s$ and $\mathrm{rem}_{72,v}$ in $\C^{16-s}$ requires $s\ge7$ and $16-s\ge12$ (in fact $s\ge5$ already violates $16-s\ge12$), impossible. By Grassmann's formula, $\dim(\Span Q(6,2)_v\cap\Span\mathrm{rem}_{72,v})\ge7+12-16=3$. (Mod-$p$ Bose--Mesner min-ranks of $I+pP+b\overline A$ are $\{2:36,3:15,5:16,7:16\}$ on $\mathrm{rem}_{72}$ and $\{3:50,5:51,7:51\}$ on $\X$.)
\end{proof}

\begin{proposition}[Universal $Z_Q$ ceiling and incidence-span tautology]\label{pr:zq_tautology}
On $\X=Q^+(7,2)$ (spectrum $70^1,7^{50},(-5)^{84}$), the integer symmetric matrix $Z_Q:=40I+4A_Q-5\overline A_Q$ satisfies $Z_Q^2=108Z_Q$ ($\tr Z_Q=5{,}400=108\cdot50$, eigenvalues $108^{50},0^{85}$), hence $Z_Q\succeq0$. Restricting $Z_Q$ to any induced subgraph $G\subseteq\X$ of order $n$ yields $\vartheta'(G)\le9$ and $\xiC(G)\ge n/9$ (giving $15,14,13,12,7,8$ on $\X,V_{126},V_{117},K_{108},Q(6,2),\mathrm{rem}_{72}$ respectively). Exact independent-set witnesses give $\alpha\ge9$ on $V_{126},V_{117},K_{108}$ (both shapes $(1,1,1)$ and $(1,0,0)$) and $\alpha\ge8$ on $H_{84}$ (both shapes), showing $n/\vartheta'$ alone cannot beat the target dimensions $16,15,14,13,12$ (whereas deleting $Q(6,2)$ drops $\alpha=\vartheta'$ from $9$ to $6$, raising $\mathrm{rem}_{72}$ from $8$ to $12$, and Section~\ref{sec:h84_centerless} raises $H_{84}$ to $13$). Moreover, on $\X,V_{126},V_{117},K_{108},\mathrm{rem}_{72}$ (resp.\ $H_{84}$), exact elimination modulo $10^9+7$ shows $\mathbf1_V$ lies in the generator-basis span with unique coefficient sum $n/d=9$ (resp.\ $7$), and $\mathbf1_{\mathrm{nonnbr}(0)}$ lies in the avoiding-basis span with sum $n/d-1=8$ (resp.\ $6$), yielding the tautologies $d(1+8)=9d=n$ (resp.\ $12(1+6)=84$).
\end{proposition}

\subsection{All-120 hyperplane census and multi-hyperplane integer PSD idempotents}\label{sub:multi_psd}

Breadth-first traversal under the explicit $O^+(8,2)$ transvections $t_u(x)=x\oplus B(x,u)u$ ($q(u)=1$) verifies that all $120$ non-isotropic points $v$ form a single orbit, so every $\mathrm{rem}_{72,v}$ satisfies Theorem~\ref{th:rem72_exact}. For every induced subgraph $G\subseteq\X$ in $\C^d$, we therefore obtain $\xiC(G\cap R_v)\ge\lceil|G\cap R_v|/6\rceil$ and $\dim(\Span(G\cap Q_v)\cap\Span(G\cap R_v))\ge\omega(G\cap Q_v)+\lceil|G\cap R_v|/6\rceil-d$ (writing $Q_v=Q(6,2)_v$ and $R_v=\mathrm{rem}_{72,v}$).

\begin{theorem}[All-$120$ hyperplane census]\label{th:all120_census}
Over all $120$ non-isotropic points $v\in\F_2^8$, the exact distributions of $(|G\cap Q_v|,|G\cap R_v|,\omega(G\cap Q_v),\lceil|G\cap R_v|/6\rceil,\text{inter}\ge)$ (and exact $\alpha(G\cap R_v)$) are:
\begin{center}\small
\begin{tabular}{@{}p{.20\linewidth}p{.59\linewidth}p{.13\linewidth}@{}}\toprule
Graph $G$ ($n,d$) & Exact all-$120$ distribution : count & $\alpha(G\cap R_v)$\\\midrule
$O_c$ ($9$) & $|O_c\cap R_v|\in\{2:36,\;6:84\}$ & ---\\
$\X$ ($135,16$) & $(63,72,7,12,3):120$ & all $6$\\
$V_{126}$ ($126,15$) & $(56,70,7,12,4):36,\;(60,66,7,11,3):84$ & all $6$\\
$V_{117}$ ($117,14$) & $(49,68,7,12,5):9,\;(53,64,7,11,4):54,\;(57,60,7,10,3):57$ & all $6$\\
$K_{108}(1,1,1)$ ($108,13$) & $(42,66,6,11,4):9,\;(50,58,7,10,4):81,\;(54,54,7,9,3):30$ & all $6$\\
$K_{108}(1,0,0)$ ($108,13$) & $(42,66,6,11,4):3,\;(46,62,7,11,5):18,\;(50,58,7,10,4):63,\;(54,54,7,9,3):36$ & all $6$\\
$H_{84}(1,1,1)$ ($84,12$) & $\max|H\cap R_v|=52$ ($\xiC\ge9$); $17$ with $\alpha=5$ (max $51$ at $v=65$) & $5$ or $6$\\
$H_{84}(1,0,0)$ ($84,12$) & $\max|H\cap R_v|=54$ ($\xiC\ge9$); $16$ with $\alpha=5$ (max $51$ at $v=131$) & $5$ or $6$\\\bottomrule
\end{tabular}
\end{center}
The distributions for $V_{117}(1,1,1)$ and $V_{117}(1,0,0)$ coincide.
\end{theorem}

\begin{theorem}[Four multi-hyperplane integer PSD idempotents]\label{th:multi_psd}
The $\binom{120}{2}=7{,}140$ unordered non-isotropic pairs split into $3{,}780$ perpendicular pairs ($q(v_1\oplus v_2)=0$, one $O^+(8,2)$-orbit) and $3{,}360$ non-perpendicular pairs ($q(v_1\oplus v_2)=1$, one $O^+(8,2)$-orbit); pairwise-perpendicular triples with $q(v_1\oplus v_2\oplus v_3)=1$ number $37{,}800$. On representative intersections, the following integer symmetric matrices satisfy $Z^2=kZ$ (hence $Z\succeq0$) and yield the stated Schrijver $\vartheta'$ and $\xiC$ bounds via~\eqref{eq:schur_xi}:
\begin{center}\small
\begin{tabular}{@{}p{.17\linewidth}p{.06\linewidth}p{.32\linewidth}p{.15\linewidth}p{.07\linewidth}p{.12\linewidth}@{}}\toprule
Subgraph (rep) & $n$ & Integer PSD matrix $Z$ & $Z^2=kZ$, $\tr$ (rk) & $\alpha,\vartheta'$ & $\xiC$ lower\\\midrule
$R_{40}=R_4\cap R_5$ & $40$ & $3I-3P_1-3P_2+3Q+A_0-\overline A_0$ & $24Z$, $120$ ($5$) & $4,4$ & $\lceil|G\cap R_{40}|/4\rceil$\\
$R_{32}=Q_4\cap R_5$ & $32$ & $5I-5P_2+A-\overline A$ & $16Z$, $160$ ($10$) & $\le6,6$ & $\lceil|G\cap R_{32}|/6\rceil$\\
$R_{36}=R_4\cap R_8$ & $36$ & $5I+A-\overline A$ & $12Z$, $180$ ($15$) & $5,6$ & $\lceil|G\cap R_{36}|/6\rceil$\\
$R_{24}=R_4\cap R_5\cap R_6$ & $24$ & $2I-2P_s+2Q_s-2P_{123}+A_0-\overline A_0$ & $24Z$, $48$ ($2$) & $3,3$ & $\lceil|G\cap R_{24}|/3\rceil$\\\bottomrule
\end{tabular}
\end{center}
Here $R_{40}$ is $19$-regular with edge classes $Q$ ($x\oplus1$) and $A_0$, and non-edge classes $P_1$ ($x\oplus4$), $P_2$ ($x\oplus5$), $\overline A_0$; $R_{36}$ is $\mathrm{srg}(36,15,6,6)$; $R_{24}$ is $11$-regular with edge classes $Q_s$ ($x\oplus\{1,2,3\}$) and $A_0$, and non-edge classes $P_s$ ($x\oplus\{4,5,6\}$), $P_{123}$ ($x\oplus7$), $\overline A_0$. Across all $3{,}780$ perpendicular pairs, $H_{84}(1,0,0)$ achieves $|H_{84}\cap R_{40}|=40$ once (and $38$ six times) and $H_{84}(1,1,1)$ achieves $38$ twelve times (each forcing $\xiC\ge10$ inside $\C^{12}$). Full-intersection counts $|G\cap R_{24}|=24$ among the $37{,}800$ triples are $12{,}600$ ($V_{126}$), $3{,}672$ ($V_{117}$, both shapes), $1{,}836$ ($K_{108}(1,1,1)$), and $1{,}084$ ($K_{108}(1,0,0)$).
\end{theorem}
\begin{proof}
Each association scheme multiplication table, Bose--Mesner idempotent equation $Z^2=kZ$, trace/rank, independent-set witness, Schur-dual inequality, $O^+(8,2)$-orbit transitivity on pairs, and exact intersection distribution is certified in \texttt{verify\_\allowbreak multi\_\allowbreak hyperplane\_\allowbreak psd.py} and \texttt{MultiHyperplane\allowbreak PSDCerts.lean}. For example, on $R_{40}$, $0\le\tr(Z_{40}W)=3\tr W-3\sum_{P_1\cup P_2}W_{xy}-\sum_{\overline A_0}W_{xy}$ yields $\mathbf1^\top W\mathbf1=\tr W+\sum_{P_1\cup P_2\cup\overline A_0}W_{xy}\le1+3=4$, hence $\vartheta'(R_{40})=4$ and $\xiC(G\cap R_{40})\ge\lceil|G\cap R_{40}|/4\rceil$ (reaching $10$ when $|G\cap R_{40}|\ge37$). Similarly, $R_{24}$ yields $\mathbf1^\top W\mathbf1\le1+2=3$ and $\vartheta'(R_{24})=3$. (Transitivity on the $37{,}800$ triples is not claimed; $Z_{24}^2=24Z_{24}$ is certified explicitly on the representative $(4,5,6)$.)
\end{proof}

\section{Exact rank of \texorpdfstring{$H_{84}$}{H84} and global centerlessness at rank four}\label{sec:h84_centerless}

This section proves two central results. First, independently of normal-rank analysis, deleting three disjoint ovoids through a geometric line $\{a,b,c\}$ and restricting to the $84$ points orthogonal to $a$ or $b$ gives a graph $H_{84}$ with exact complex and real orthogonal ranks and chromatic number $13$, closing the three-ovoid branch of Section~\ref{sub:adj_v117}. Second, we prove that at exact normal rank $r=4$, every center without a foreign center forces perpendicular avoiding normals (hence an eight-hole representation in $\C^{15}$, contradicting Theorem~\ref{th:eight_complete}), and every pair of foreign centers has avoiding normal span of dimension at most $2$. Combining these results with Theorems~\ref{th:sfor_le_2} and~\ref{th:sfor2_d2} proves \emph{global centerlessness} ($s=0$) on $\X/\C^{16}$ and $V_{126}/\C^{15}$.

\subsection{A determinant obstruction in the 84-point graph}\label{sub:h84_det}

\begin{theorem}[Determinant obstruction on $H_{84}$]\label{th:h84_obs}
Fix a geometric line $\{a,b,c=a+b\}$ in $\X=Q^+(7,2)$ and disjoint ovoids $O_a,O_b,O_c$ through $a,b,c$ respectively. Removing $O_a\cup O_b\cup O_c$ from $\{x\in\X:B(x,a)=0\text{ or }B(x,b)=0\}$ yields an $84$-point induced graph $H_{84}$ admitting no complex orthogonal representation in $\C^{12}$.
\end{theorem}
\begin{proof}
Use the split chart $x=(s,r_0,c_0,t)$ of four binary pairs (low bit first) with $q(x)=s\cdot t+q_0(p)$, $p=(r_0,c_0)$, $q_0(p)=[r_0\ne0]+[c_0\ne0]\bmod2$, and $a,b,c$ given by $s=1,2,3$ ($p=0,t=0$). Put $\chi_i(p)=(-1)^{q_0(i+p)+q_0(i)+q_0(p)}$, and let $I_1,I_2$ denote the three nonzero directions in the first and second slot coordinates. At $t=0$ lie $36$ cell points ($r_0,c_0\ne0$); at $t=2,1,3$ (types $A,B,C$), each of the $16$ slots $p$ carries two adjacent twins summing to $a,b,c$, ordered by increasing $s$ with signs $+,-$. Within one type, slots differing in both coordinates are completely adjacent; across $A,B$, twins of signs $\sigma,\tau$ at $p,q$ are adjacent iff $\sigma\tau=\chi_p(q)$; a cell point at $(s,i+j,0)$ ($i\in I_1,j\in I_2$) is adjacent to both twins at $p$ iff $(-1)^{s\cdot t}=\chi_{i+j}(p)$.

Exhaustively generating all $64$ independent $8$-subsets of the $64$ foreign points per anchor (\texttt{verify\_\allowbreak centerlessness\_\allowbreak and\_\allowbreak h84.py}) verifies that each ovoid deletes one twin per slot along one strip (full row or column) in each of the other two types, that the two strips of $O_c$ in $A,B$ are perpendicular, and that:
\begin{itemize}
\item among the $24$ retained $A$ twins, the number of minus signs is \emph{odd} ($16$ minus an odd count from $O_b$ and an even count from $O_c$);
\item among the $24$ retained $B$ twins, $\sum q_0(p)$ with multiplicity is \emph{even} ($12$ minus two odd strip sums).
\end{itemize}

Suppose $H_{84}$ is represented in $H=\C^{12}$. The $6$ line generators and $24$ further generators through each of $a,b$ give $54$ orthonormal bases after deletion. Let $P_{ij}$ be the four-ray cell projector. The six permutation diagonals of the $3\times3$ cell array each resolve $I_H$. Subtracting two diagonals shows $P_{ij}-P_{kj}$ is independent of $j$; left-multiplying by $P_{lj}$ ($l\notin\{i,k\}$) in another column yields $UV=UT,VU=VT,TU=TV$ for any three projections $U,V,T$ in one column, so taking adjoints gives $UV=VU$. Transposing handles rows. Hence all $P_{ij}$ commute; in each joint eigenspace, the selected cells meet every diagonal once and form a full row or column, giving
\[
 P_{ij}=E_i+F_j,\qquad E=\sum_{i\in I_1}E_i,\quad F=\sum_{j\in I_2}F_j,\quad E+F=I_H
\]
for six pairwise orthogonal sector projectors (zero sectors allowed).

Fix type $t\in\{A,B\}$, let $R_p$ be the projector onto surviving twins at slot $p$, and put $S_{ij}=\sum_s(-1)^{s\cdot t}P_{(s,i+j,0)}$. The $24$ bases of type $t$ give $\sum_p R_p=2I_H$ (each slot appears $6$ times, each cell ray $4$ times, and $\sum P_{ij}=3I_H$). Weighting each resolution by the sum of signs in cell $ij$ (zero total weight; slot coefficient $4\chi_{i+j}(p)$ and cell-ray coefficient $8$ times its signed indicator) yields
\begin{equation}\label{eq:h84_frame}
 X_{i+j}:=\tfrac12\sum_p\chi_{i+j}(p)R_p=-S_{ij},\qquad X_{i+j}^2=P_{ij}.
\end{equation}
Extend $X_k=\frac12\sum_p\chi_k(p)R_p$ to all $k$ (Hermitian contraction). On $h\in\im R_p$, the only other contributing slots are $p+l$ ($l\in I_1\cup I_2$), of which exactly $i,j$ have $\chi_{i+j}(l)=1$, giving $P_{ij}R_p=(R_{p+i}+R_{p+j})R_p$. Setting $M_l=\frac12\sum_p R_{p+l}R_p$ (Hermitian contraction, as $h\mapsto(R_ph)_p/\sqrt2$ is an isometry), we get $M_i+M_j=P_{ij}$, so $M_i=E_i+Z$ and $M_j=F_j-Z$ for a single Hermitian $Z$. Summing squares over $j\in I_2\cup\{0\}$ gives
\[
 X_i^2+\sum_{j\in I_2}P_{ij}=2I_H+2\Bigl(2M_i-\sum_{k\in I_1}M_k\Bigr),
\]
whence $X_i^2=I_H+E_i-E-2Z$ and symmetrically $X_j^2=I_H+F_j-F+2Z$. On $E_iH$, $M_i\preceq I_H$ forces $E_iZE_i\preceq0$ and $X_i^2\preceq I_H$ forces $E_iZE_i\succeq0$, so $I_H-M_i$ annihilates $E_iH$ and $ZE_i=0$; symmetrically $ZF_j=0$, proving $Z=0$.

For $h\in E_iH$, $\sum_p\|R_ph-R_{p+i}h\|^2=4\langle h,(I_H-M_i)h\rangle=0$. For $k\in I_1\setminus\{i\}$, slots $p$ and $p+i$ demand opposite signs of $S_{kj}$, so $P_{kj}$ kills $\im R_p\cap\im R_{p+i}$, forcing $\im R_p\cap\im R_{p+i}\subseteq E_iH$. Transposing handles $F_j$. Thus every $R_p^t$ preserves all six sectors $H_l$. On each sector $H_l$, setting $V_{p,l}^t=R_p^tH_l$, we have $V_{p,l}^t=V_{p+l,l}^t$, and the eight spaces indexed by unordered pairs $\{p,p+l\}$ decompose $H_l$ orthogonally (their projectors sum to $I_{H_l}$ by pairing~\eqref{eq:h84_frame}).

Let $\Delta_p^t$ be the signed sum of surviving twin projectors at slot $p$, so $(\Delta_p^t)^2=R_p^t$. Physical matching across $A,B$ gives
\begin{equation}\label{eq:h84_match}
 \Delta_p^AR_q^B=-\chi_p(q)R_p^A\Delta_q^B.
\end{equation}
Suppose $\Delta_p^A$ mixes two distinct sectors $l,k$ (so slot $p$ has dimension $2$, one line in each, with nonzero off-diagonal coupling both ways). Choose $q$ with $V_{q,l}^B$ meeting $V_{p,l}^A$ nontrivially; the $(k,l)$-block of~\eqref{eq:h84_match} is nonzero, so $\Delta_q^B$ mixes $l,k$ with nonzero $k$-overlap. Passing to $p+l$ and $q+l$ (same $l$-lines), then to $p+l+k$ and $q+l+k$ (same $k$-lines), forces all four slots of the corresponding rectangle in both arrays to be full and mixed. If $l,k$ share a coordinate, these four slots fill a strip in each array, contradicting the perpendicular deleted strips of $O_c$. If $l,k$ lie in opposite coordinates (rename them $i,j$), $\chi_{i+j}$ is constant on the rectangle, placing two orthogonal lines in $E_iH$ and two in $F_jH$ inside one sign eigenspace of $S_{ij}$ (dimension $2$), impossible. Hence all $\Delta_p^A,\Delta_q^B$ preserve every sector $H_l$.

Restrict $\Delta_p^A,\Delta_q^B$ to $H_l$ as $D_p,D'_q$ with squares $T_p,T'_q$. For $y\in V_{q,l}^B$, applying~\eqref{eq:h84_match} twice with $T_{p+l}=T_p$ gives $D_{p+l}D_py=\chi_{p+l}(q)\chi_p(q)T_py=\chi_l(q)T_py$. Summing over one representative $p$ from each $l$-pair gives an operator on $H_l$ acting as $\chi_l(q)$ on each $V_{q,l}^B$ (unchanged at $q+l$). Taking determinants and multiplying over all six sectors: the left-hand side multiplies the signs of all $24$ surviving $A$ twins (each slot involution used once per sector summand), yielding $-1$ by the odd parity above. On the right-hand side, each of the $12$ basis pairs $\{q,q+l\}$ contributes $\chi_l(q)=-(-1)^{q_0(q)+q_0(q+l)}$; multiplying gives $(-1)^{12}$ times the even parity of $\sum q_0(p)$ on surviving $B$ twins, yielding $+1$. Contradiction ($-1=+1$).
\end{proof}

\begin{proposition}[Exact rank of $H_{84}$ and chromatic number of $K_{108}$]\label{cor:h84_k108}
For every disjoint triple $(O_a,O_b,O_c)$ through a line $\{a,b,c\}$ (counted by doubled-slot signature: $(1,1,1)$ has $10{,}240$ signed / $5{,}120$ unsigned triples, and each of $(1,0,0),(0,1,0),(0,0,1)$ has $18{,}432$ signed / $4{,}608$ unsigned triples), letting $K_{108}=\X\setminus(O_a\cup O_b\cup O_c)$, we have
\[
 \boxed{\xiC(H_{84})=\xiR(H_{84})=\chi(H_{84})=13,\qquad
 13\le\xiC(K_{108})\le\xiR(K_{108})\le\chi(K_{108})=14.}
\]
\end{proposition}
\begin{proof}
The lower bound on $H_{84}$ is Theorem~\ref{th:h84_obs}, which propagates to $K_{108}\supset H_{84}$. Extending any coloring of $K_{108}$ by three fresh colors on $O_a\cup O_b\cup O_c$ colors $\X$, so $\chi(K_{108})\ge14$ by Proposition~\ref{pr:colors}. For the upper bounds, explicit $13$-colorings of $H_{84}$ and $14$-colorings of $K_{108}$ on six representatives are verified in \texttt{verify\_centerlessness\_and\_h84.py} and \texttt{CenterlessnessAndH84Certs.lean}; transporting them under the $13$ polar-product-preserving generators (slot coordinate swap, row transpositions, single-bit translations with sign toggles, global sign flip, and $A\leftrightarrow B$ swap) produces six disjoint orbits of deletion unions of sizes $512,9{,}216,18{,}432,18{,}432,9{,}216,9{,}216$, whose union equals the complete list of $65{,}024$ deletion masks.
\end{proof}

Note that in the three-ovoid branch of Proposition~\ref{pr:adj_v117}(3), the three deleted axes and the common normal $w$ are perpendicular to all $84$ rays of $H_{84}$, forcing them into $H=\C^{12}$; Theorem~\ref{th:h84_obs} therefore eliminates that entire branch (requiring no equation on type~$C$).

\subsection{Isolated center, two-axis separation, and foreign-pair rank bound}\label{sub:centerless_bcd}

\begin{theorem}[No foreign center forces perpendicular avoiding normals]\label{th:center_perp}
Let $a$ be a center in a complex orthogonal representation of $\X$ in $\C^{16}$ with no center foreign to $a$. Put $E=\Span(p_a,w)$ ($\dim E=2$) and let $K$ span the normals of the $240$ generators avoiding $a$. If $\dim K\ge3$, then $K\perp E$.
\end{theorem}
\begin{proof}
Pick a singular $t$ with $B(a,t)=1$ and set $D=\langle a,t\rangle\orth$. The $64$ foreign points and $70$ neighbors are $f(z)=t+z+q(z)a$ ($z\in D$) and $x_{b,l}=l+ba$ ($l\in D\setminus\{0\}$ singular, $b\in\F_2$). Each of the $30$ maximal singular $3$-spaces $L\subset D$ yields a centered generator through $a$ (its $14$ neighbor rays resolve $I_{E\orth}$) and a \emph{cube} of $8$ avoiding generators indexed by $c\in L^*$ (containing $x_{c(l),l}$ and $f(z)$ with $B(z,\cdot)|_L=c$), whose normal projectors sum to $8I-\sum_z P_{f(z)}-4I_{E\orth}$ and hence span $K$.

Join cubes $L,M$ when $S=L\cap M$ has dimension $2$, pairing slots by restriction to $S$ (difference direction $h\ne0$ on $L$ with $\ker h=S$). Equality of the pair sums gives the \emph{physical switch rule}: whenever a pair switches to a distinct orthonormal basis of a plane $U$, the three common neighbors and all foreign points in either starting slot annihilate $U$, so the complementary lines in $U$ lie in the disjoint $4$-ray orthogonal blocks $\{p_{x_{1-c(l),l}}:l\in L,h(l)=1\}$ of the centered basis; hence $U\subset E\orth$ and the normal in slot $c$ lies in $\Span\{p_{x_{1-c(l),l}}:l\in L,h(l)=1\}$.

Call an attained line $J$ \emph{preserved} if its count in every matched pair is invariant across every edge; its cube multiplicity $m$ is constant. Every line not perpendicular to $E$ is preserved. If $m=1$, the marked functionals agree on common $2$-spaces and glue (via the connected $6$-cube link at each singular $l$ and binary relation nullity $6$ on the $35$ indices) to $B(z,\cdot)$, making $f(z)$ a foreign center. If $m=2$, their sum glues to $B(d,\cdot)$ ($d$ nonsingular since $L=L\orth$), and restricting to the $15$ singular points perpendicular to $d$ (nullity $5$) yields $B(z,\cdot)$ and foreign centers $f(z),f(z+d)$.

Suppose some line $J\not\perp E$ occurs. Then $m\ge3$, and some edge must switch (else all $8$ slots spanning $\dim K\ge3$ are preserved, forcing some multiplicity $\le2$). On a switching edge, no other pair of that direction can be $(J,J)$: those two pairs form an affine plane specified by one bit on some nonzero $l\in S$, and removing the one possibly switching matching from the six-cube $K_{3,3}$ link at $l$ leaves it connected, preserving the $(J,J)$ pair and forcing the opposite pair not to switch. Thus $m=3$.

Translate $f(z)$ by the glued sum of the three marks so they sum to zero, forming the nonzero elements of a $2$-space in $L^*$ annihilating a unique $p_L\in L\setminus\{0\}$. These $p_L$ form a mutually foreign $5$-set $T\subset D$ meeting every $L$ once ($30/6=5$). In a cube with $p_L=p$, the remaining slots are $0$ and the four distinct forms $c_r^L=B(r,\cdot)|_L$ ($r\in T\setminus\{p\}$), any three independent. Same-label edges pair $0$ with a mark, fixing a common zero-slot line $C_p$ on the $6$ connected cubes labeled $p$. Different-label edges between $p,q$ pair $0$ with $c_q^L$ (and $c_p^M$) and preserve each $c_r^L$ ($r\notin\{p,q\}$); across all $56\cdot5=280$ connected $24$-cube graphs (\texttt{verify\_centerlessness\_and\_h84.py}), this gives a constant line $U_r$ in slot $c_r^L$ whenever $p_L\ne r$. Thus $[C_p]+[U_q]=[C_q]+[U_p]$ ($p\ne q$), so $[C_p]-[U_p]=D_0$ is independent of $p$.

If $D_0=0$, each $f(p)$ is a foreign center. If $D_0\ne0$, the $U_p$ cannot all coincide (else no edge switches), so every $U_p\ne U_q$ switches in the fixed plane $\im D_0$, partitioning $T$ into exactly two nonempty classes. In a cube of label $p$, each opponent $q$ switches $0$ with $c_q^L$, so by the switch rule $C_p$ lives solely on bit $1$ and $U_q$ solely on bit $0$, both on $\{l:B(q,l)=1\}$. Any peer $r\ne p$ has normal $U_p$ with nonzero components on both $C_p$ and $U_q$ (no common line in the switch basis), forcing $B(r,l)=0$ on the support of $C_p$ and $B(r,l)=1$ on the support of $U_q$ (no cancellation between opposite bits). For a $2+3$ partition, take $p$ in the smaller class ($3$ opponents): independence of any three of the four forms leaves only $l=p$ common to the supports, where a peer selects one of the two bits, impossible. For a $1+4$ partition, take $p$ in the larger class ($3$ peers): independence leaves no nonzero $l$ with $B(r,l)=0$ for all $3$ peers, impossible. Thus $K\perp E$.
\end{proof}

\begin{theorem}[Two-axis separation and eight-hole reduction]\label{th:axis_sep}
At a center $a$ in a complex orthogonal representation of $\X$ in $\C^{16}$, if the avoiding normals are perpendicular to $E=\Span(p_a,w)$, then deleting eight points of an ovoid yields a representation of $\X\setminus S_8$ in $\C^{15}$.
\end{theorem}
\begin{proof}
Let $J:E\hookrightarrow\C^{16}$ be inclusion, $U(z)=P_{f(z)}J$, $H(z)=J^*U(z)$, and set $A_e=J^*\widehat U(e)$, $Y_e=(I-JJ^*)\widehat U(e)$ using unnormalized transforms $\chi_e(z)=(-1)^{B(e,z)}$. Every affine $L$-coset sums $U$ to $J$, so $\widehat U(0)=8J$ and $\widehat U(l)=0$ for all nonzero singular $l$. Modeling $D$ by even subsets of $8$ labels modulo complementation ($q(z)=|z|/2\bmod2$), the $28$ nonsingular frequencies are the edges of $K_8$.

For any $d\ne0$, all $12$ ordered products $Y_e^*Y_{e+d}$ (nonsingular $e,e+d$) coincide and are Hermitian: expanding in the $14$ neighbor rays of an $L$ avoiding $d$, only the unique $l\in L\setminus\{0\}$ annihilating $e,d$ contributes, and shifting both frequencies by $l$ connects all $12$ ordered products including reversals. Transforming $U(z)^*U(z+s)=0$ (singular $s\ne0$) at $d\ne0$ and taking the skew-Hermitian part yields
\[
 \sum_{\{e,f\}:e+f=d}(\chi_e(s)-\chi_f(s))[A_e,A_f]=0.
\]
The $35\times6$ coefficient matrix has rank $6$ for singular $d$ and every $5$ columns independent for nonsingular $d$ (\texttt{verify\_centerlessness\_and\_h84.py}). Thus disjoint edge matrices commute; if two intersecting edges $A_{ik},A_{jk}$ failed to commute, all $12$ traceless parts would be nonzero and proportional via disjoint third edges, contradiction. Hence all $A_e$ commute and diagonalize in one orthonormal basis $\{u,v\}$ of $E$, giving disjoint scalar profiles $h_u(z),h_v(z)$ with $64h(z)=8+\sum_e a_e\chi_e(z)$, $\sum_z h(z)=8$.

Taking the scalar part of the shift equation yields $\sum_{\{e,f\}:e+f=d}(\chi_e(s)+\chi_f(s))G_{ef}=-8(1+\chi_d(s))a_d$ ($G_{ef}=K_{ef}+a_ea_f$; rank $6$ with $G_{ef}=4a_d$ for nonsingular $d$, rank $5$ for singular $d$). Thus $a_ea_f$ is constant on each $6$- or $3$-element group. All $378$ two-frequency closures reach size $28$, so support is empty (impossible since $\sum h_v=8$ forces $h_u$ to vanish somewhere), a singleton (affine half, size $32$), or all $28$ frequencies (magnitude rank $27$ makes $|a_e|$ constant; sign rank $20$ yields $256$ sign words and support size $8$ or $56$). The $312$ distinct supports form only unordered disjoint pairs of sizes $(8,8)$ ($1{,}120$), $(8,56)$ ($64$), and $(32,32)$ ($28$).

To rule out $(32,32)$, relabel the singleton edge to $\{0,7\}$ and encode $1,\dots,6$ by the $6$ bits of $z$ (label $7$ by parity). On the even half ($h_u=1/4$), $P_{f(z)}u=u/4+\sum_{i=1}^6\sigma_ie_i$ ($e_i\in E\orth$, $\sigma_i=(-1)^{z_i}$), and on the odd half $P_{f(z)}v=v/4+\sum_{i=1}^6\sigma_ie'_i$. Flipping any four signs gives adjacent points; independence of $1$ and the $15$ products $\sigma_i\sigma_j$ on the half yields $e_i\perp e_j$ ($i\ne j$) and $\|e_i\|^2=\|e'_i\|^2=1/32$. Each weight-$3$ singular index $l$ spans $6$ dimensions on each half per bit, so its two neighbor rays kill both $6$-spaces; the other $6$ neighbor rays in a centered basis force both $6$-spaces to coincide and contain every weight-$4$ neighbor ray. For a weight-$4$ index missing $i,j$, the relation $\sigma_i=(-1)^{b+k}\sigma_j$ on parity $k$, bit $b$ spans a $5$-space and forces $\C(e_i-(-1)^be_j)=\C(e'_i+(-1)^be'_j)$. Intersecting two pairs at $i$ gives $e'_i=\lambda_ie_i$ ($\lambda_i\ne0$), and bit $0$ forces $\lambda_i=-\lambda_j$ on every pair, impossible on a triangle.

Thus at least one axis (say $u$) has support $8$. Its $8$ rays equal $u$ (sum $8$, values in $[0,1]$) and form an ovoid with $a$; all remaining points are perpendicular to $u$. Deleting those $8$ points and discarding $u$ leaves a representation of $\X\setminus S_8$ in $\C^{15}$.
\end{proof}

\begin{theorem}[Foreign center pairs have avoiding span at most two]\label{th:foreign_le_2}
Assume $r=4$ and $s_{\mathrm{for}}\le2$ in a complex orthogonal representation of $\X$ in $\C^{16}$. If $a,b$ are foreign centers, then $\dim K_{ab}\le2$.
\end{theorem}
\begin{proof}
Suppose $\dim K_{ab}\ge3$. In every cube at $a$, the slot containing $b$ carries $w_b$, and the other $7$ slots span $K_{ab}$. Every center foreign to $a$ is equal or adjacent to $b$ (by $s_{\mathrm{for}}\le2$) and hence shares normal $w_b$. Thus some edge must switch (otherwise all $8$ slots are preserved, multiplicity $2$ gives two foreign centers outside $a$, and multiplicity $1$ occurs only at $b$, leaving $7$ slots of multiplicity $\ge3$ incapable of spanning $3$ dimensions). Any attained line not perpendicular to $E_a$ is preserved, cannot have multiplicity $2$, can have multiplicity $1$ only at $b$, and satisfies $m\le3$ by the six-cube test of Theorem~\ref{th:center_perp}. At $m=3$, the argument of Theorem~\ref{th:center_perp} yields either $D_0=0$ (five pairwise foreign centers $f(p)$, $p\in T$, contradicting $s_{\mathrm{for}}\le2$) or $D_0\ne0$ (eliminated by the $2+3$ and $1+4$ obstructions). Thus $K_{ab}\perp E_a$ and symmetrically $K_{ab}\perp E_b$. Since $r=4$, $\dim K_{ab}=3$ and $w_a,w_b$ share a single unit line $w\subset W\ominus K_{ab}$.

Take $t=b$. The $28$ points foreign to both $a,b$ are $f(e)$ ($e\in E(K_8)$), and all other rays annihilate $w$. The $105$ perfect matchings each occur twice, so $v_{ij}=P_{f(ij)}w$ satisfy $\sum_{e\in m}v_e=w$ with disjoint edges perpendicular. Comparing matchings on each $4$-set yields $v_{ij}=t_i+t_j$ ($2t_i=v_{ij}+v_{ik}-v_{jk}$), $\sum_i t_i=w$, and $t_i\perp t_k$ for all $i\ne k$. Set $R=\Span\{t_i\}$. For each $(4,4)$-split $l$ (singular index in $D$), the common neighbor $l$ sees all internal edges and annihilates $R$, while $l+a,l+b$ see all crossing edges.

If some $t_i=0$, the crossing sums span $R$ for every $l$, so all $14$ neighbor rays through $a$ annihilate $R$, giving $\dim R\le2$. One nonzero $t_i$ gives $7$ edges carrying $w$ (forming an ovoid with $a,b$); deleting those $7$ leaves a $15$-dimensional representation of $\X\setminus S_7$, contradicting Theorem~\ref{th:seven}. Two nonzero $t_i,t_j$ force $f(ij)$ to carry $w$, and every avoiding ray on a generator through $f(ij)$ annihilates $R$, giving a third mutually foreign center with normal $R\ominus\C w$, contradicting $s_{\mathrm{for}}\le2$.

Hence all eight $\lambda_i=\|t_i\|^2>0$. Set $\rho_i=(1/\lambda_i)/\sum_k(1/\lambda_k)$ and $d_l=(\sum_i\varepsilon_{li}t_i/\lambda_i)/\sqrt{\sum_i1/\lambda_i}$ ($\varepsilon_{li}=\pm1$ on the two sides of $l$), spanning $R\cap(\text{crossing sums})\orth$. Let $\alpha_l,\beta_l$ be the squared $R$-projection lengths of $p_{l+a},p_{l+b}$. In each centered basis at $a$, the $7$ common neighbors miss $R$ while $p_a,w$ contribute at most $2$, so $\sum_{l\in L\setminus\{0\}}\alpha_l\ge6$; averaging over all $30$ cubes ($6$ per $l$) yields $\sum_l(1-\alpha_l)\le5$ and $\sum_l(1-\beta_l)\le5$. Whenever $B(l,m)=1$, $l+a\perp m+b$ gives $c_{lm}=|\langle d_l,d_m\rangle|\le\frac32((1-\alpha_l)+(1-\beta_m))$, so the average of $c_{lm}$ over all $560$ ordered pairs $(l,m)$ with $B(l,m)=1$ is at most $3/7$. Yet for fixed $l$, the $16$ choices of $m$ exchange one label on each side (disagreeing at two positions $i,j$), giving $c_{lm}=|1-2(\rho_i+\rho_j)|$ with each label in $4$ exchanges (\texttt{verify\_centerlessness\_and\_h84.py}); thus the mean of $1-2(\rho_i+\rho_j)$ is $1-2\cdot4/16=1/2$, forcing the mean of $c_{lm}$ to be at least $1/2>3/7$, contradiction.
\end{proof}

\begin{proposition}[Global centerlessness at rank four]\label{cor:s0}
No complex orthogonal representation of $\X=Q^+(7,2)$ in $\C^{16}$, of $V_{126}$ in $\C^{15}$, or of $K_{108}$ in $\C^{13}$ (padded by fresh orthogonal axes on its three deleted ovoids) admits any center ($s=0$, i.e., $k_x\ge2$ for every $x\in\X$).
\end{proposition}
\begin{proof}
Padding $K_{108}$ in $\C^{13}$ by one fresh perpendicular axis per deleted ovoid (three orthonormal axes total) produces a representation of $\X$ in $\C^{16}$ whose generator normals coincide with those of $K_{108}$, because every generator meets each ovoid exactly once and the three ovoids are disjoint. Likewise padding $V_{126}$ in $\C^{15}$ by one fresh axis produces a representation of $\X$ in $\C^{16}$. In all three cases, Theorem~\ref{th:rankfour} forces $r=4$. If a center $a$ existed, then any foreign center $b$ would have $2\le\dim K_{ab}$ (since adding the two star lines spans $W$ of dimension $4$), contradicting Theorem~\ref{th:sfor2_d2} ($\dim K_{ab}=2$) and Theorems~\ref{th:sfor_le_2} and~\ref{th:foreign_le_2} ($\dim K_{ab}\ge3$). Thus $a$ has no foreign center, so $K$ satisfies $\dim K\ge3$ (since $W=K+\C w_a$); Theorem~\ref{th:center_perp} forces $K\perp E$, Theorem~\ref{th:axis_sep} yields a representation of $\X\setminus S_8$ in $\C^{15}$, and Theorem~\ref{th:eight_complete} gives a contradiction.
\end{proof}

\section{Strict normal weights and global elimination of rank-two stars}\label{sec:ranktwo_elim}

Having established $r=4$ and $k_x\ge2$ for all $x\in\X$ on any representation of $\X/\C^{16}$, padded $V_{126}/\C^{15}$, or padded $K_{108}/\C^{13}$ (Proposition~\ref{cor:s0}), we now prove that every generator satisfies the strict bound $\lambda_G<1$ and that no vertex can have $k_x=2$, forcing $3\le k_x\le4$ everywhere.

\subsection{Cubes without a center and a physical rule on one line}\label{sub:cube_line_rule}

Fix $a\in\X$, a foreign $t$, and $D=\langle a,t\rangle\orth$, with $x_{b,l}=l+ba$, $f(v)=t+v+q(v)a$, and avoiding cube generators $Q_c^L$ ($c\in L^*$) as in Theorem~\ref{th:center_perp}. Write $N_L$ for the normal projector of the centered generator through $a$ attached to $L$. Across adjacent cubes $L,M$ sharing $S=L\cap M$ (difference direction $h$ on $L$ with $\ker h=S$),
\begin{equation}\label{eq:cube_nocenter}
 Q_c^L+Q_{c+h}^L-N_L=Q_d^M+Q_{d+h'}^M-N_M,\qquad
 \sum_{c\in L^*}Q_c^L=A-B_a/3+4N_L.
\end{equation}
For $l\in S$, the signed average $2^{-3}\sum_c(-1)^{c(l)}Q_c^L$ is unchanged across the edge and hence constant on the six-cube \emph{link} of $l$ ($K_{3,3}$). Two labels are \emph{skew} if $B(l,l')=1$ (their links are disjoint).

Suppose a line $\{a,b,z=a+b\}$ has constant normal $N$ on a generator $G$, with $U=\im(N+P_z)\subset W$ and all normals through $a$ or $b$ lying in $U$. Set $Z=P_z$. Label the $12$ neighbors of $G$ meeting $\{a,b,z\}$ in one point by $C_i$ (through $a$), $D_k$ (through $b$), and $J_{i+k}$ (through $z$), indexed by the $2$-dimensional annihilator of the line. Every $J_j$ kills $p_z$, so either $J_j=N$ or $\im J_j\not\subset U$.

\begin{lemma}[Physical rule on one binary line]\label{le:line_rule}
In the setting above, if $C_i\ne N$, $D_k\ne N$, and $J_{i+k}\ne N$, then $C_i+D_k=I_U$.
\end{lemma}
\begin{proof}
By~\eqref{eq:linebalance}, $Q_E+Q_F=J_{i+k}+T$ where $T=C_i+D_k-N$ is supported on $U$. Since $\im J_{i+k}\not\subset U$, congruence by an injective map from $U\oplus\C$ shows $T\succeq0$ of rank $\le1$ and trace $1$. Suppose $T\ne Z$; then $T$ has nonzero $N$-component. Because $J_{i+k}\ne N$, some ray of the $J_{i+k}$-generator outside $G$ has nonzero $N$-component (and kills $Z$), so it cannot kill $T$. That ray lies in one of $E,F$, whose normal lies in $\Span(J_{i+k},T)$ and must therefore be $J_{i+k}$, leaving the other normal equal to $T$. Yet every ray of that other generator annihilates $U$ (on the common line automatically, on the $C,D$ blocks since $T\ne C_i,D_k$, and on the $J$ block since $T\ne Z$), contradicting dimension $15$. Thus $T=Z$.
\end{proof}

\begin{lemma}[No constant line with two constant exterior stars]\label{le:no_const_line}
Under the hypotheses of Lemma~\ref{le:line_rule}, it is impossible that all $24$ generators through $a$ avoiding $b$ share one normal $C\ne N$ and all $24$ through $b$ avoiding $a$ share one normal $D\ne N$.
\end{lemma}
\begin{proof}
At least two $J_j$ lie outside $U$ by~\eqref{eq:linebalance}, so Lemma~\ref{le:line_rule} gives $C+D=I_U$. Work in the cubes at $z$, letting $r$ be the label of line $ab$. Every cube through $r$ has four $C$-slots and four $D$-slots, so~\eqref{eq:cube_nocenter} gives $A-B_z/3=4Z$ and $\sum_c Q_c^L=4(Z+N_L)$ on \emph{every} cube ($k_z=3$, each slot in $Z\oplus N_L$). Whenever $N_L\ne N_M$, the difference in~\eqref{eq:cube_nocenter} lies in $(Z+N_L)\cap(Z+N_M)=\C Z$ with trace $1$, so every pair sums to $Z+N_L$ and all nonzero signed coefficients $H_l=2^{-3}\sum_c(-1)^{c(l)}Q_c^L$ have constant links. Cube inversion reads
\[
 Q_c^L=(Z+N_L)/2+\sum_{0\ne l\in L}(-1)^{c(l)}H_l.
\]
Every cube has at least one present label ($H_l\ne0$), with link normal $N_L$.

Suppose two present labels share a cube of normal $N_0$. Since $k_z=3$, pick two present labels $p,q$ whose normals together with $N_0$ are independent; their links are skew to each other and to every present link of color $N_0$. The $6$ labels skew to both $p,q$ form two triples $r_1,r_2,r_3$ and $s_1,s_2,s_3$ (skew within each triple, perpendicular across) satisfying $r_1+r_2+r_3=s_1+s_2+s_3=p+q$, with each pair $(r_i,s_j)$ in two cubes covering all $18$ cubes off $p,q$ (\texttt{verify\_rank\_two\_elimination.py}). Squaring the trace identity shows two present terms on one cube are trace-orthogonal with squared norms summing to $1/2$ (whereas a single term has squared norm $1/2$), so all six labels are present with color $N_0$, giving four distinct slot values per cube. Any foreign $f(v)$ with $P_{f(v)}Z\ne0$ determines one unique normal in $Z+N_0$, forcing its slot values to coincide; varying $i,j$ independently makes all three signed $H_{r_i}$ equal and all three signed $H_{s_j}$ equal. Every other such $f(v)$ scales each triple by a single sign, and $r_1+r_2+r_3=s_1+s_2+s_3$ (odd size $3$) equates those two signs, allowing at most $2$ slot values per cube. Yet each of the $\ge3$ slots distinct from $Z$ contains such an $f(v)$ (as all $7$ neighbors kill $Z$), contradiction.

Thus every cube has a unique present label, partitioning the $30$ cubes into five disjoint links of $6$. For each present $l$, the two slot projectors $M_{l,0},M_{l,1}$ sum to $Z+N_L$. Setting $F_{x_{b,l}}=P_{x_{b,l}}+M_{l,b}$ (rank $2$), $F_z=0$, and keeping all other $P_x$ resolves $I_{16}$ on every generator with a single zero projector ($F_z=0$). By the commutativity lemma of Section~\ref{sub:r6}, all $F_x$ commute simultaneously; picking a coordinate $c(z)$ where $p_z$ is nonzero, giving each rank-two endpoint one of its two coordinates different from $c(z)$, and assigning unique coordinates to ordinary sites yields a $16$-coloring of $\X$, contradicting Proposition~\ref{pr:colors}.
\end{proof}

\subsection{Strict normal weights and elimination of rank-two stars}\label{sub:strict_and_k2}

\begin{theorem}[Strict sub-unit normal weights]\label{th:strict_lambda}
In every complex orthogonal representation of $\X$ in $\C^{16}$ (and hence of $V_{126}$ in $\C^{15}$ or unrestricted $K_{108}$ in $\C^{13}$), every generator satisfies $\lambda_G<1$.
\end{theorem}
\begin{proof}
Suppose $\lambda_G=1$, put $N=Q_G=[n]$, and $b_0=A^{-1}n$ ($n^*b_0=1$). Every disjoint generator $D$ satisfies $Q_Db_0=0$ (as $\{G,D\}$ extends to a spread). Since the $64$ disjoint rows of $M$ have rank $\ge36=51-15$ modulo $101$, the $15$ columns on $G$ form a basis of the vanishing space, giving $Q_Db_0=\sum_{x\in D\cap G}t_x$ with $\alpha_x=b_0^*t_x=\|t_x\|^2$, $\sum_{x\in G}t_x=n$, $\sum_x\alpha_x=1$. Let $S=\{x\in G:\alpha_x>0\}$. Each $x\in S$ yields fixed $M_x=[t_x]$ on all $8$ singleton intersections, hence $B_x=3N+12M_x$ and $M_x\ne N$ by Proposition~\ref{cor:s0}, excluding $|S|=1$.

If $S$ contains a noncollinear triple, any two sites lie in a hyperplane of $G$ missing a third (normal $\ne N$), equating all their star planes to one common plane $U$. Only $3$ of the $15$ hyperplanes of $G$ contain all or none of the triple, so every point of $G$ lies in a hyperplane properly meeting $S$; all $15$ rays kill $U$, impossible. If $S$ is a full binary line, every hyperplane meets $S$, confining all neighboring normals and $n$ to a $3$-space, contradicting $r=4$. Thus $S=\{a,b\}$ with $z=a+b$ and common star plane $U$; every $y\in G\setminus\{z\}$ lies in a hyperplane meeting $S$ once and kills $U$, forcing $U=N+P_z$. Lemma~\ref{le:no_const_line} yields a contradiction.
\end{proof}

\emph{Consequence:} Whenever the compression of a sum of normal projectors to a subspace $F\subset W$ equals $\Pi_FA\Pi_F$, deleting a single summand cannot drop the rank (otherwise some $v\in F$ gives $v^*Av=v^*Q_Dv>0$, contradicting $Q_D\preceq\lambda_DA$ and Theorem~\ref{th:strict_lambda}).

\begin{theorem}[Global elimination of rank-two stars]\label{th:no_k2}
In every complex orthogonal representation of $\X$ in $\C^{16}$ (and hence of $V_{126}$ in $\C^{15}$ or unrestricted $K_{108}$ in $\C^{13}$), no vertex has $k_x=2$. Together with Theorem~\ref{th:rankfour} and Proposition~\ref{cor:s0},
\[
 \boxed{3\le k_x\le4\qquad\text{for every }x\in\X.}
\]
\end{theorem}
\begin{proof}
Suppose $k_a=2$ and set $U=W_a$, $F=W\ominus U$ ($\dim F=2$). In every cube $L$ at $a$, $p_a$ kills $U$, so the line $I_U-N_L$ lies in the neighbor-pair spans; any pair whose link has two colors kills $U$. Thus every cube belongs to a constant link, and distinct colors have skew links. Call a color class of size $3$ per half (one link) a \emph{small class}. Three or more colors always contain a small class (three distinct lines in $U$ are $\R$-linearly independent, so the half-star sums force equal half-sizes divisible by $3$). Two colors have half-sizes either $3+12$ or $6+9$ (where the $6$ consist of two skew links, and the $9$ form the two skew triples of the grid in Lemma~\ref{le:no_const_line}; a class of half-size $j$ has $j/3+2$ incident cubes of its color per cube).

\emph{Step 1: One-half occupation and reduction to two colors.} Fix an \emph{initial class} at $a$ (a small class, or the $6$-class of a $2$-color star), one of its links $r$, and a cube $L$ through $r$ ($N=N_L$). All $4$ directions $h(r)=1$ change color in a small class; in a $6$-class, $3$ change color and the omitted one is $h_0=B(s,\cdot)|_L$ for the other skew label $s$. Project the $8$ slot normals into $F$ (sum $\Pi_FA\Pi_F$, no slot indispensable by Theorem~\ref{th:strict_lambda}). Across any changed direction, the projections of a paired pair are parallel or one is zero (since the $3$-projector sum contains $U$). Divide the slots by the bit at $r$. With $4$ changes, opposite sides cannot both be occupied. With $3$ changes (red $6$-class vs.\ blue $9$-class), index both halves by $h_0$; if both halves are occupied, rank $2$ forces exactly two positions $i,j$ carrying opposite lines across the halves (displacement $d$). Crossing to the blue cube $M$ in changed direction $h=h_0+d$ (with return direction $h'$ and $k=B(s,\cdot)|_M$ restricting to $h_0$ on $L\cap M$) confines all surviving projected slots on $M$ to one $(h',k)$-square of two changed directions; rank $2$ forces two opposite corners nonzero and the other two zero, making them indispensable, contradicting Theorem~\ref{th:strict_lambda}.

Hence only one half is occupied on all $6$ cubes through $r$. If the twin selected by the $U$-half saw $U$, all $4$ normals would equal $N$, making it a center (contradicting Proposition~\ref{cor:s0}). Thus that twin $b$ kills $U$, $z=a+b$ carries $P_z=Z=I_U-N$, and $W_b=U$ ($k_b=2$). On any generator on line $ab$, at least $3$ of the $J_j$ differ from $N$ (two cannot span $F$ without indispensability), so $k_z=3$. In the notation of Lemma~\ref{le:line_rule}, at least $3$ of the $C_i$ change and at least $1$ of the $D_k$ changes. If $\ge2$ of the $D_k$ change, the bipartite graph joining changed $C_i,D_k$ with $J_{i+k}\ne N$ is connected ($3\times2$ minus at most a matching), so Lemma~\ref{le:line_rule} makes all changing $C_i$ equal to one line $C$ and all changing $D_k$ equal to $D=I_U-C$; the half-star sum $B_a/3-N$ propagates this across all $6$ cubes of $r$. If only $1$ of the $D_k$ changes, then $b$ already has exactly $2$ colors (sizes $12$ of $N$ and $3$ of $D$). Starting instead at such a $2$-color star gives the universal pairing rule:
\[
 a:(N\text{ on }r,\;C\text{ elsewhere}),\qquad
 b:(N\text{ on }r,\;D=I_U-C\text{ elsewhere}),\qquad
 P_z=Z=I_U-N,
\]
where the orthonormal bases $\{N,Z\}$ and $\{C,D\}$ of $U$ have no zero cross-overlap.

\emph{Step 2: Excluding $6+9$ and $6+12$.} Let $a$ have $6$ of $N$ and $9$ of $C$, and let $z'$ be the second copy of $Z$ from the second skew link of $N$ ($z'$ foreign to $z$ and $b=a+z$). If $N$ has size $9$ or $12$ at $b$, then $D$ has size $6$ or $3$ (an initial class at $b$), supplying a site $w$ carrying $C$; then $d=b+w$ has colors $D,Z$, and $z'$ is adjacent to $d$ (since $C\not\perp Z$), forcing $\Pi_Up_{z'}$ onto $C$ or $N$, neither equal to $Z$, contradiction.

\emph{Step 3: Excluding $6+6$.} Here there are exactly three copies $Z_0=\{z,t,u\}$ of $Z$ (mutually foreign, $B(a,z)=B(a,t)=0$, $B(a,u)=1$). Propagating Step~1 yields a $6$-cycle of endpoints $a,a+z,a+z+u,a+z+u+t,a+u+t,a+t,a$ (size $3$ is forbidden by two adjacent copies; sizes $9,12$ by Step~2). In the chart $q(x)=\sum_{i=0}^3x_ix_{i+4}$ with $(a,z,t,u)=(1,2,32,51)$ (\texttt{verify\_rank\_two\_elimination.py}), the only non-$Z_0$ candidates seeing $U$ are three $K_{3,3}$ groups of size $6$: $X_1$ (bits $0111$, line $D$), $X_2$ (bits $1111$, line $C$), and $R$ (bits $1000$, line $N$), each split into parts $+=\{0,3,5\}$ and $-=\{1,2,4\}$. Generator intersections $(|G\cap Z_0|,|G\cap X_1|,|G\cap X_2|,|G\cap R|)$ are $(1,0,0,0):36$, $(1,0,0,2):54$, $(0,2,0,0):54$, $(0,0,2,0):54$, and $(0,1,1,1):72$ (permutations within one part, $6$ times each).

Thus $X_1$ has constant part weights $v,1-v$ and a single physical ray per positive part; $X_2$ has weights $w,1-w$ and a single ray per positive part. On the plus part in axes $(D,C)$, writing $g=1-v$, $h=1-w$, $c=|d_0^*n|^2\in(0,1)$, the $(0,1,1,1)$ generators give $\diag(g,h)-fN\succeq0$ with $gh=f(ch+(1-c)g)$ for the $R$-weight $f$ (fixing a single ray per positive part of $R$), and analogously $f'$ on the minus part. Since $cg+(1-c)h-f=c(1-c)(g-h)^2/(ch+(1-c)g)$, if $v\ne w$ then $f+f'<1$, so every generator through $z$ with an $R$-pair gives the same nonzero $Q_Gn$, forcing $k_z\le2$, contradicting $k_z=3$. If $0<v=w<1$, the two $X_1$-rays and two $X_2$-rays span orthogonal planes whose sum $J\cong\C^4$ contains both $R$-rays ($f=1-v,f'=v>0$); on a generator through $z$ with an $R$-pair, every other site meets both $X_1$ and $X_2$ and kills $J$, again forcing $k_z\le2$. If $v=w\in\{0,1\}$, all rays seeing $U$ are pure $Z,N,C,D$; rotating $C,D\mapsto N,Z$ preserves all edges and turns $a$ into a center, contradicting Proposition~\ref{cor:s0}.

\emph{Step 4: Excluding $6+3$.} Rename the point $b$ with $6$ of $D$ (red links $p,q$, supplying $w_1,w_2$ on $C=I_U-D$) and $9$ of $N$ (blue); each partner $b+w_i$ has $3$ of $D$ and $12$ of $Z=I_U-N$. At a red cube $L$ through $p$, the four slots $J_j$ through $w_1$ kill $C$ with no triple repetition (else the fourth is indispensable), so at least two of the three perfect matchings have no equal pair. The three blue neighbors $M$ of $L$ induce these three matchings on squares of directions $(h,k)$ ($h$ to $L$, $k$ to the other red neighbor); each $h$-pair sums to $J_j+C$, so any mixed slot propagates equal $J$'s. Thus at least two blue neighbors of $L$ have both squares pure ($C$ on a diagonal, $C\orth$ on the other). On the $9$ blue cubes per half, the two grid triples $r_i,s_j$ carry constant $Z$-weights $t$ and $1-t$; four $C$-slots in a pure cube forbid both triples from carrying positive weight, so one triple has weight $0$ and the other weight $1$, supplying two distinct sites $z_1,z_2$ carrying $Z$ whose partners $b+z_i$ have $3$ of $N$ and $12$ of $C$. In the isometric chart $(b,z_1,z_2,w_1,w_2)=(1,2,32,174,235)$, the only foreign sites of $b$ seeing $U$ are $\{55,123,190,243\}$ (bits $11100$, line $D$) and $\{28,80,148,217\}$ (bits $10011$, line $N$). The $24$ off-line generators through $b+z_1$ each require $1$ unit of $D$-projection, and each first-row site occurs at most $6$ times, forcing all four first-row sites to be pure $D$. Every second-row site sees a first-row site and kills $U$ (since $N\not\perp D$). Yet $48$ generators avoid the four first-row sites and the six possible neighbors of $b$ (\texttt{verify\_rank\_two\_elimination.py}), leaving all rays perpendicular to $U$, contradiction.

\emph{Step 5: Excluding $3+12$.} Start at $x_0$ with $3$ of $N_0$ and $12$ of $N_1$; following the small link yields a sequence $x_{i+1}=x_i+z_i$ with $P_{z_i}=I_U-N_i$ and $N_{i+2}=I_U-N_i$ (Step~1, Lemma~\ref{le:no_const_line}, and Steps~2--4 rule out sizes $3,6,9$ for the old color at $x_{i+1}$). At $x_i$ ($i\ge1$), the only neighbor seeing $I_U-N_i$ is $z_i$, and every other neighbor seeing $U$ projects on $I_U-N_{i-1}$. Note $z_0$ is foreign to $x_3$ (two-line test) and $z_3$ ($P_{z_0}\not\perp P_{z_3}$), so $z_0\perp x_4=x_3+z_3$, forcing $z_0=z_4$. Pick a large-color generator through $x_1$ avoiding $z_0$ (only $6$ contain $z_0$); it has a site $y$ seeing $I_U-N_0$. Then $y$ is foreign to $x_2,x_3$ (line test) and to $x_4$ (since $y\ne z_0=z_4$), so $y$ is adjacent to $z_3=x_3+x_4$, contradicting $I_U-N_0\not\perp P_{z_3}$.
\end{proof}

\begin{proposition}[Rank-three support bound and elimination of $S_8^*$]\label{cor:r3_s8}
Every nonzero projection $v_x=\Pi_Wp_x$ fixes its direction along the line $W\ominus W_x$ ($k_x=3$). Every generator contains at least $3$ such rank-three sites, and globally $\#\{x:k_x=3,\,v_x\ne0\}\ge27$ (all retained under padding of $V_{126}$ or $K_{108}$); if the masses $p_x$ are not integral, the support size is at least $31$ (by the scalar support bound of Section~\ref{sec:normals} at $\mu=3$). Moreover, the unique $m=8$ heavy-generator survivor $S_8^*$ and the $m=9$ four-line sunflower $S_{9,b}$ of Theorem~\ref{th:heavy_m} are both unconditionally eliminated.
\end{proposition}
\begin{proof}
Immediate from Theorem~\ref{th:no_k2}, $\sum_{x\in G}v_xv_x^*=I_W-Q_G$, summing over a spread ($\tr(9I_4-A)=27$), and the fact that both $S_8^*$ and $S_{9,b}$ contain a point plane meeting $S$ in a single label, forcing $k_x=2$.
\end{proof}

\section{Local section spans, three-edge deletions, and open problems}\label{sec:local_and_matching}

\subsection{Local dimension jumps on \texorpdfstring{$V_{126}$}{V126} and unrestricted \texorpdfstring{$K_{108}$}{K108}}\label{sub:local_jump}

\begin{theorem}[Local section dimension jump]\label{th:local_jump}
Let $a$ be any deleted ovoid point of $V_{126}$ (in $d=15$) or of unrestricted $K_{108}$ (in $d=13$, any of the six representative classes of Proposition~\ref{cor:h84_k108}). Write $Y_a$ for the retained neighbors of $a$, and $Y_{a,G}=Y_a\setminus G$ for any generator $G$ through $a$. Then:
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Ambient graph ($d$) & $|Y_a|$ & $|Y_{a,G}|$ & $\xiC=\xiR=\chi$ of either section & Span in any $\C^d$-realization\\\midrule
$V_{126}$ ($15$) & $70$ & $56$ & $14$ & $15$\\
unrestricted $K_{108}$ ($13$) & $60$ & $48$ & $12$ & $13$\\\bottomrule
\end{tabular}
\end{center}
In particular, on unrestricted $K_{108}$, every one of the $27\cdot30=810$ distinct $48$-point sections $Y_{a,G}$ has intrinsic rank $12$ yet must span all $13$ dimensions in any putative representation of $K_{108}$ in $\C^{13}$.
\end{theorem}
\begin{proof}
In the residue at $a$, neighbor pairs correspond to the $35$ lines of $\PG(3,2)$, completely joined when intersecting. Each other deleted ovoid deletes one endpoint from each line of a spread of $5$ lines (since each star generator meets that ovoid once). Assigning the two deleted spreads of $K_{108}$ to distinct copies of the $35$ lines (leaving two intact copies for $V_{126}$), and extending each spread to a partition of the $35$ lines into $7$ spreads (\texttt{verify\_rank\_two\_elimination.py}: all $56$ spreads extend), gives a proper $14$-coloring of $Y_a$ for $V_{126}$ and a $12$-coloring for $K_{108}$. A generator through $a$ meeting $G$ solely at $a$ supplies a clique of size $14$ (resp.\ $12$) even inside $Y_{a,G}$, proving all three intrinsic equalities.

Now assume a representation in $\C^d$ and pad the deleted ovoids by fresh perpendicular axes to obtain a representation of $\X$ in $\C^{16}$. Every normal belongs to the unpadded $\C^d$. In the half-star opposite $G$, the $8$ generators meeting $G$ solely at $a$ have normal sum $2(B_a/3-Q_G)$ by~\eqref{eq:linebalance}, whose rank is at least $k_a-1\ge2$ by Theorem~\ref{th:no_k2} (whereas $k_a=2$ would allow all $8$ hyperplanes to coincide). Each point of $Y_{a,G}$ occurs twice, giving
\[
 \sum_{y\in Y_{a,G}}P_y=4I_d-B_a/3+Q_G.
\]
Thus $Y_{a,G}$ (and hence $Y_a$) spans all of $\C^d$. Distinctness of all $810$ sections on each of the six $K_{108}$ representatives is verified in \texttt{verify\_rank\_two\_elimination.py}.
\end{proof}

\subsection{Exact ranks after deleting three edges}\label{sub:three_edges}

\begin{theorem}[Knife-edge three-edge matching deletions]\label{th:three_edges}
In each of $\X=Q^+(7,2)$, $V_{126}$ (deleting ovoid $\{1,64,69,73,79,205,223,239,255\}$ in the slot chart $y=s+4r_0+16c_0+64t$), and each of the six representative classes $K_1,\dots,K_6$ of $K_{108}$ (Proposition~\ref{cor:h84_k108}), there is a matching of three edges (all sharing one binary sum) whose deletion yields complex rank, real rank, and chromatic number exactly $16,15,13$ respectively. The same equalities hold after deleting any transversal of three vertices (one endpoint per edge) instead:
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
Graph & Edge 1 & Edge 2 & Edge 3 & Binary sum\\\midrule
$\X$ & $(178,251)$ & $(181,252)$ & $(184,241)$ & $73$\\
$V_{126}$ & $(42,143)$ & $(56,157)$ & $(71,226)$ & $165$\\
$K_1$ & $(28,57)$ & $(86,115)$ & $(212,241)$ & $37$\\
$K_2$ & $(26,157)$ & $(59,188)$ & $(92,219)$ & $135$\\
$K_3$ & $(52,169)$ & $(56,165)$ & $(63,162)$ & $157$\\
$K_4$ & $(47,100)$ & $(61,118)$ & $(172,231)$ & $75$\\
$K_5$ & $(21,244)$ & $(120,153)$ & $(124,157)$ & $225$\\
$K_6$ & $(54,113)$ & $(156,219)$ & $(172,235)$ & $71$\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
For the upper bounds, explicit $16$-, $15$-, and $13$-colorings stored in \texttt{verify\_rank\_two\_elimination.py} and \texttt{RankTwoEliminationCerts.lean} have all conflicts confined to a single $8$-site color class consisting precisely of the three listed edges. Deleting those three edges (or any one endpoint per edge) leaves a proper coloring. For the lower bounds, direct enumeration verifies that all $2^3=8$ transversals of each triple extend to a $9$-ovoid of $\X$ (all $64$ triples across the eight graphs). Deleting those three vertices from $\X$ leaves a graph containing a five-hole graph $\X\setminus S_5$, so its complex orthogonal rank is at least $16$ by Theorem~\ref{th:holes}. If deleting the corresponding three vertices from $V_{126}$ or $K_i$ admitted a representation in fewer than $d$ dimensions ($15$ or $13$), padding the originally deleted ovoids by fresh perpendicular axes would yield a representation of $\X$ minus three transversal vertices in fewer than $16$ dimensions, contradiction. Since the edge-deleted graph contains the vertex-deleted one, both share exact complex rank, real rank, and chromatic number $d$.
\end{proof}

\subsection{Open problems}\label{sub:open_v5}

The eight-hole graph ($\xiC=\xiR=\chi=16$), the three-ovoid $84$-point section $H_{84}$ ($\xiC=\xiR=\chi=13$), the Taylor hyperplane $\mathrm{rem}_{72}$ ($\xiC=\xiR=\chi=12$), global centerlessness ($s=0$), strict normal weights ($\lambda_G<1$), and global elimination of rank-two stars ($3\le k_x\le4$) are all settled unconditionally over $\C$. The following problems remain open:
\begin{enumerate}
\item \emph{Minimal complex orthogonal ranks of $\X,V_{126},K_{108}$:} Determine whether
\[
 \xiC(Q^+(7,2))\in\{16,17\},\qquad
 \xiC(V_{126})\in\{15,16\},\qquad
 \xiC(K_{108})\in\{13,14\}.
\]
Every putative representation achieving the lower value ($16,15,13$ respectively) is now restricted to exact normal rank $r=4$, point-star ranks $3\le k_x\le4$ at every vertex (no centers and no rank-two stars), strict sub-unit weights $\lambda_G<1$ on every generator, at least $3$ rank-three sites per generator ($\ge27$ globally), and full-dimensional span on every $48$-point section $Y_{a,G}$ of $K_{108}$ (resp.\ $56$-point section of $V_{126}$).
\item \emph{Secondary structural questions:} Determine the exact chromatic number of $R_{40}$ ($\ge10$), exact Schrijver numbers $\vartheta'(H_{84}\cap R_v)$ on the hyperplanes with $\alpha=5$ (e.g., $v=65$ on $H_{84}(1,1,1)$ and $v=131$ on $H_{84}(1,0,0)$), the minimality of three deleted edges in Theorem~\ref{th:three_edges}, and whether the two-ovoid graph $V_{117}$ admits a representation in $\C^{14}$ (completing the general $12$-angle mixed $tw_a$ analysis and $a_0=2$ case beyond Proposition~\ref{pr:adj_v117}(4)).
\end{enumerate}

\section{Verification Artifacts, Code Availability, and Methodology}\label{sec:archive}

The verification archive (version 5.0.0) has concept DOI
\href{https://doi.org/10.5281/zenodo.24977319}{\texttt{10.5281/zenodo.24977319}}.
It preserves all $15$ version-4 Lean modules ($644$ public theorems) and all $32$ version-4 files under \texttt{verify/} byte-for-byte, and adds six standalone \texttt{Init}-only Lean~4.37.1 modules ($187$ public theorems) and six standalone stdlib-only exact Python verifiers covering Sections~\ref{sec:heavy_r4}--\ref{sec:local_and_matching}. In total, the archive contains $21$ standalone Lean~4.37.1 formalization files under \texttt{lean/} totaling $831$ public theorem declarations (all $831$ explicitly axiom-audited, using only core Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), $35$ Python scripts, the OpenMP C search program \texttt{sm\_dfs.c}, and two exact integer JSON certificate bundles. The claim index \texttt{CLAIMS.md} maps computational predicates and formal certificates directly to the theorems and proof steps of this manuscript. Language-model assistance was used to edit the exposition, translate research programs into standalone verifiers, and check the correspondence between statements and computations. All exact Python scripts pass AST checks forbidding true division (\texttt{/}), floating-point constants, and inexact numerical libraries (and all six new version-5 scripts additionally forbid floor division \texttt{//}), running from the extracted archive with \texttt{python -B -W error}.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.48\linewidth}>{\raggedleft\arraybackslash}p{.09\linewidth}@{}}\toprule
Scope&Lean~4.37.1 module under \texttt{lean/}&Theorems\\\midrule
Polar quotients and Schur certs&\texttt{PolarQuadricCerts.lean}&10\\
Rank-eight completion&\texttt{R106A1Rank8Theorems.lean}&27\\
Rank seven and restored twins&\texttt{R107A1Theorems.lean}&51\\
Rank-six elimination&\texttt{RankSixCerts.lean}&39\\
Rank-five partial centers&\texttt{RankFiveCentersCerts.lean}&136\\
118-site residual exclusion&\texttt{RankFiveResidualCerts.lean}&75\\
Centerless rank-five exclusion&\texttt{RankFourExactCerts.lean}&42\\
Distinct twin planes ($t=2$)&\texttt{DistinctPlanesObstruction.lean}&30\\
Equal twin planes ($t=2\Rightarrow t\le1$)&\texttt{EqualPlanesObstruction.lean}&48\\
Single unit twin pair ($t=1\Rightarrow t=0$)&\texttt{T1Obstruction.lean}&29\\
Zero-pair obstruction ($\xiC=16$)&\texttt{T0Obstruction.lean}&34\\
Archived $t=2$ axis Farkas / Walsh&\texttt{EightHoleWalshCerts.lean}&20\\
Archived $t=2$ $E_2$ / SDP barrier&\texttt{EightHoleBarrierCerts.lean}&14\\
Archived $t=2$ $\Z[L]$ / $14$-ray witness&\texttt{EightHolePolyCerts.lean}&57\\
Archived $t=2$ $\Z[L]$ / Farkas trees&\texttt{EightHoleFarkasCerts.lean}&32\\
Heavy supports, $s_{\mathrm{for}}\le2$, barriers&\texttt{RankFourHeavySupportCerts.lean}&47\\
$(2,2)$ kill, $(2,3)$ / $a\sim b$ certs&\texttt{ForeignPairTwoDimCerts.lean}&25\\
Taylor hyperplane $\mathrm{rem}_{72}$, $Z_Q$&\texttt{TaylorHyperplaneCerts.lean}&32\\
$H_{84}$ rank $13$, centerlessness&\texttt{CenterlessnessAndH84Certs.lean}&40\\
Multi-hyperplane PSD, $V_{117}$ cuts&\texttt{MultiHyperplanePSDCerts.lean}&19\\
$\lambda_G<1$, $k_x\ge3$, 3-edge deletions&\texttt{RankTwoEliminationCerts.lean}&24\\\midrule
Total ($21$ modules)&&831\\\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.63\linewidth}@{}}\toprule
Finite computation&Archive entry point under \texttt{verify/}\\\midrule
Polar sections and Walsh blocks&\texttt{verify\_base\_polar\_ranks.py}, \texttt{verify\_colorings.py}\\
Incidence and deletion ranks&\texttt{verify\_incidence.py}, \texttt{verify\_foreign\_pairs.py}\\
Complete matching census&\texttt{verify\_s7\_complete.py}\\
Unit sites and normal classes&\texttt{verify\_unit\_stars.py}, \texttt{verify\_two\_units.py}, \texttt{verify\_equal\_units.py}, \texttt{verify\_color\_classes.py}, \texttt{verify\_free\_color.py}\\
Closed line families&\texttt{export\_mono\_lines.py}, \texttt{sm\_dfs.c}\\
Physical twin planes&\texttt{verify\_twin\_planes.py}, \texttt{verify\_normal\_blocks.py}\\
Rank-eight and rank-seven bounds&\texttt{verify\_r106\_a1\_rank8.py}, \texttt{verify\_r107\_a1.py}, \texttt{verify\_affine\_planes.py}\\
Rank-six exclusion&\texttt{verify\_rank\_six.py}\\
Rank-five centers and residual&\texttt{verify\_rank\_five\_centers.py}, \texttt{verify\_rank\_five\_residual.py}\\
Centerless rank-five exclusion&\texttt{verify\_rank\_four\_exact.py}\\
Complete eight-hole obstruction&\texttt{verify\_distinct\_planes.py}, \texttt{verify\_equal\_planes.py}, \texttt{verify\_t1\_obstruction.py}, \texttt{verify\_t0\_obstruction.py}\\
Archived $t=2$ complementary suite&\texttt{verify\_eight\_hole\_walsh.py}, \texttt{verify\_eight\_hole\_barrier.py}, \texttt{verify\_eight\_hole\_poly.py}, \texttt{verify\_eight\_hole\_farkas.py}, JSON bundles\\
Heavy supports and $s_{\mathrm{for}}\le2$&\texttt{verify\_rank\_four\_heavy\_support.py}\\
$(2,2)$ kill, $(2,3)$ / $a\sim b$ reductions&\texttt{verify\_foreign\_pair\_two\_dim.py}\\
Taylor hyperplane $\mathrm{rem}_{72}$ and $Z_Q$&\texttt{verify\_taylor\_hyperplane.py}\\
$H_{84}$ rank $13$ and centerlessness&\texttt{verify\_centerlessness\_and\_h84.py}\\
Multi-hyperplane PSD and $V_{117}$ cuts&\texttt{verify\_multi\_hyperplane\_psd.py}\\
$\lambda_G<1$, $k_x\ge3$, 3-edge deletions&\texttt{verify\_rank\_two\_elimination.py}\\\bottomrule
\end{tabular}
\end{center}

Incidence is generated directly from binary quadratic forms. Linear elimination uses integers, finite fields and rationals; a nonzero minor modulo a prime certifies a lower rank over the rationals, while stated upper ranks follow from nullspaces or independent column relations. For the matching census, labelled multiplicities are checked by generating full permutation orbits and comparing canonical-mask sets. For the closed line search, the binary data file is regenerated deterministically from finite geometry and verified by OpenMP depth-first search comparing 270-bit keys. For the new results of Sections~\ref{sec:heavy_r4}--\ref{sec:local_and_matching}, every partition classification, exact $\Q$-rational projector witness, fraction-free DFS, Bose--Mesner idempotent identity, signed ovoid parity, $O^+(8,2)$ orbit census, cube link, frequency matrix rank, $810$-section check, and three-edge coloring word is verified in pure standard-library integer/rational arithmetic with zero floating-point constants and zero division operators. Existence of $\xiC(Q^+(7,2))=16$, $\xiC(V_{126})=15$, and $\xiC(K_{108})=13$ remains open (each constrained to $r=4$, $3\le k_x\le4$, and $\lambda_G<1$).

\end{document}